\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathrsfs}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\newcommand{\versiondate}{December 22, 2026}
\hypersetup{
  pdftitle={The p-adic Lang\textendash Rohrlich question at supersingular denominators},
  pdfauthor={Dakota Charles Baker},
  pdfsubject={Version 2.5, \versiondate}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introthm}{Theorem}
\newtheorem{introcor}[introthm]{Corollary}
\newtheorem*{citedthm}{Theorem}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\Qpbar}{\overline{\mathbb{Q}}_p}
\newcommand{\Cp}{\mathbb{C}_p}
\newcommand{\Fp}{\mathbb{F}_p}
\newcommand{\Gp}{\Gamma_p}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\fM}{\mathfrak{M}}
\newcommand{\Fr}{\mathrm{Fr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\sF}{\mathscr{F}}
\newcommand{\sP}{\mathcal{P}}

\newcommand{\doteqa}{\mathrel{\dot{=}}}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\SL}{SL}

\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\Fil}{Fil}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\ord}{ord}

\title[The $p$-adic Lang--Rohrlich question at supersingular
denominators]{The $p$-adic Lang--Rohrlich question\\ at supersingular denominators}

\author{Dakota Charles Baker}
\email{dcb@dakotacharlesbaker.com}
\date{Version 2.5 (\versiondate)}

\subjclass[2020]{Primary 11J81, 11S80; Secondary 11G15, 14F30, 11G18}
\keywords{Morita $p$-adic gamma function, transcendence, supersingular
elliptic curves, crystalline cohomology, complex multiplication,
transcendence degree, Legendre family, Shimura curves, interpolation
determinants, Harder--Narasimhan filtration}

\begin{document}

\begin{abstract}
We prove that Morita's $p$-adic gamma value $\Gp(1/3)$ is transcendental
for every prime $p\equiv2\pmod3$, and that $\Gp(1/4)$ is transcendental for
every prime $p\equiv3\pmod4$; the primes $p=2$ and $p=3$ are included.  At
these primes the Gross--Koblitz formula reduces to the reflection formula.
The proof works on the supersingular CM locus of the Legendre family.
Isogenies of bounded degree return about $X^2$ CM points, of degree $O(X)$
and height $O(\log X)$, to one $p$-adic disc, and at these points the
horizontal transport of the Gauss--Manin connection is given, up to
algebraic changes of frame, by Laurent polynomials in a single crystalline
Frobenius coefficient $\xi$.  An interpolation inequality
$3t\ge b$, for $p$-adic solutions of differential equations of geometric
origin whose values at many algebraic points are parametrized by a variety
of dimension $t$, where $b$ is the dimension of the monodromy group, is
applied with $t=0$ and $b=3$ and shows that $\xi$ is transcendental; a
coefficient congruence identifies $\xi$ with an algebraic multiple of
$\Gp(1/3)^3$ or of $\Gp(1/4)^2$.  The Taylor estimate that the inequality
needs is proved for the Legendre system from an explicit logarithmic
fundamental matrix. For the general theorem we use the same inequality with
unitary Shimura curves, Andr\'e's theory of $G$-functions, and the theorems
of Deligne and Blasius on Hodge classes. A direct computation
gives the Frobenius coefficients of Fermat curves up to algebraic
factors at every prime of good reduction $p\nmid N$, including $2$.
Coleman's formula gives the comparison at odd primes.
If $N\ge3$ is prime
to $p$ and $p^a\equiv-1\pmod N$ for some $a\ge1$, we show that the values $\Gp(j/N)$,
$1\le j<N$, generate a field of transcendence degree $\varphi(N)/2$ over
$\Qbar$, and the transcendence degree of any subfamily equals the rank of
the corresponding matrix of centred fractional parts.  This is deduced from
a theorem on the crystalline Frobenius coefficients of abelian varieties
with complex multiplication by a Galois CM field in which a power of the
Frobenius at $p$ is complex conjugation.  Combined with the theorem of Goel
on the complex values, it shows that at these denominators a monomial in
the values $\Gp(j/N)$ is algebraic exactly when the same monomial in the
complex values $\Gamma(j/N)$, squared, is an algebraic multiple of a rational
power of $\pi$: the two places have the same multiplicative relations.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

\subsection{Morita's gamma function and its relations}

Fix a prime $p$, an algebraic closure $\Qpbar$ of $\Q_p$ with completion
$\Cp$, and write $\Qbar$ for the algebraic closure of $\Q$ in $\Qpbar$.
Morita's $p$-adic gamma function \cite{Mor75} is the continuous function
$\Gp\colon\Z_p\to\Z_p^\times$ with
\[
  \Gp(n)=(-1)^n\prod_{\substack{1\le j<n\\ p\nmid j}} j\qquad(n\ge1).
\]
For an integer $N\ge2$ prime to $p$ the fractions $j/N$ lie in $\Z_p$.  The
values $\Gp(j/N)$ satisfy multiplicative relations modulo $\Qbar^\times$:
the reflection formula $\Gp(x)\Gp(1-x)=\pm1$, the multiplication formula
(for odd $p$, $p\nmid d$ and rational $z\in\Z_p$,
$\prod_{k=0}^{d-1}\Gp(z+k/d)\in\Gp(dz)\,\Qbar^\times$, by
\cite[Proposition~3.1, (3.2), p.~1238]{Kas24}),
and the Gross--Koblitz formula
\cite[Theorem~1.7]{GK79}, in the all-prime form of
\cite[Theorem~4]{Rob01}.  Taking $q=p^f$ and $a=(q-1)j/N$, the
cyclic rotations of the digits of $a$, divided by $q-1$, give the
fractional parts below with their multiplicities.  The Gauss sum and
the power of a $(p-1)$-st root of $-p$ that appear in the formula are
algebraic, and the values of $\Gp$ are units, so whenever
$p^f\equiv1\pmod N$,
\begin{equation}\label{eq:GK}
  \prod_{i=0}^{f-1}\Gp\Bigl(\Bigl\{\frac{p^ij}{N}\Bigr\}\Bigr)\in\Qbar^\times
  \qquad(0<j<N),
\end{equation}
where $\{x\}$ is the fractional part.  In particular $\Gp(j/N)\in\Qbar$
when $N\mid p-1$.  When $p\equiv-1\pmod N$ one may take $f=2$, the two
fractions in \eqref{eq:GK} are $j/N$ and $1-j/N$, and \eqref{eq:GK} is the
reflection formula.
For the complex gamma function, the conjecture of Rohrlich and Lang
\cite[p.~40-03]{Lan78} predicts that the analogous relations generate all
algebraic relations among the values $\Gamma(j/N)$.
In positive characteristic,
Chang, Wei and Yu \cite{CWY24} proved the corresponding statement for the
$v$-adic arithmetic gamma values of a rational function field, in the form
of a transcendence degree formula, and asked whether there is a
``$p$-adic Lang--Rohrlich phenomenon'' for Morita's $\Gp$.

\subsection{The main result}

\begin{introthm}\label{thm:main}
Let $p$ be a prime.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $p\equiv2\pmod3$, then $\Gp(1/3)$ is transcendental.
\item If $p\equiv3\pmod4$, then $\Gp(1/4)$ is transcendental.
\end{enumerate}
In particular, for $N\in\{3,4\}$ and $p\equiv-1\pmod N$,
\[
  \trdeg_{\Qbar}\Qbar\bigl(\Gp(j/N):1\le j<N\bigr)=1=\frac{\varphi(N)}2 .
\]
\end{introthm}

Part (a) includes $p=2$ and part (b) includes $p=3$.  By the reflection
formula, $\Gp(2/3)$ and $\Gp(3/4)$ are algebraic multiples of $\Gp(1/3)^{-1}$
and $\Gp(1/4)^{-1}$, and $\Gp(1/2)^2=\pm1$, which gives the last
assertion.  At the primes of Theorem~\ref{thm:main} the relations
\eqref{eq:GK} give nothing beyond the reflection formula, and the
transcendence of these values has been recorded as open or expected in the
literature \cite{Yan18,CWY24,AF25,Cha25} (Section~\ref{sec:related}).  We
are not aware of an earlier proof that a value of $\Gp$ at a rational
argument is transcendental.
Theorem~\ref{thm:main} is a $p$-adic counterpart of the theorem of
Chudnovsky that $\Gamma(1/3)$ and $\Gamma(1/4)$ are transcendental
\cite{Chu84}.

Theorem~\ref{thm:main} can also be read in terms of Andr\'e's $p$-adic
periods \cite{And03,AF25,Fra26}.  For a CM elliptic curve $E$ over $\Q$ with good supersingular
reduction at $p$, the $p$-adic periods of $\End(h^1(E))$ generate
a field of transcendence degree at most $1$.  When $p$ is unramified
in the CM field, Ancona and Fr\u{a}\c{t}il\u{a} expect the significant
period to be transcendental
\cite[Example~5.13, unramified case]{AF25},
\cite[Example~2.2.10, p.~36]{Fra26}.
For the curves
$x^3+y^3=1$ and $y^2=1-x^4$, with $j$-invariants $0$ and $1728$, and the
primes of Theorem~\ref{thm:main}, the proof shows that these periods
generate a field of transcendence degree exactly $1$, as expected in these examples (Remark~\ref{rem:andreperiods}).  Theorem~\ref{thm:main}
is also in the direction of a conjecture of Andr\'e on the two
$\Qbar$-structures of the crystalline cohomology of supersingular
reductions \cite[Conjecture~I.5.3.10]{And03}.

\subsection{The general theorem}

Write $\varphi$ for Euler's function and $\rank_\Q$ for the rank of a
matrix with rational entries.

\begin{introthm}\label{thm:B}
Let $N\ge3$ be an integer and $p$ a prime not dividing $N$.  Suppose that
$p^a\equiv-1\pmod N$ for some integer $a\ge1$.  Then
\begin{equation}\label{eq:B2}
  \trdeg_{\Qbar}\Qbar\bigl(\Gp(j/N):1\le j<N\bigr)=\frac{\varphi(N)}2.
\end{equation}
More precisely, for integers $a_1,\dots,a_l$ not divisible by $N$,
\begin{equation}\label{eq:rank}
  \trdeg_{\Qbar}\Qbar\bigl(\Gp(a_1/N),\dots,\Gp(a_l/N)\bigr)
  =\rank_\Q\Bigl(\Bigl\{\frac{g\,a_i}{N}\Bigr\}-\frac12\Bigr)_{1\le i\le l,\;
  g\in(\Z/N\Z)^\times},
\end{equation}
where $g$ runs over integers representing the classes in $(\Z/N\Z)^\times$.
\end{introthm}

The matrix in \eqref{eq:rank} is the matrix of centred fractional parts
that appears in the work of Deligne and of Koblitz and Ogus on gamma values
and periods of Fermat varieties \cite{Del79}.  In our proof the inequality
$\le$ in \eqref{eq:rank} comes from the existence of the period symbol of
Theorem~\ref{thm:Aintro} below, and the inequality $\ge$ is the new
content.  The hypothesis $p^a\equiv-1\pmod N$ says that $-1$ lies in the
subgroup of $(\Z/N\Z)^\times$ generated by $p$; it excludes the primes
$p\equiv1\pmod N$, at which the values are algebraic.

\begin{introcor}\label{cor:examples}
Let $p$ be a prime.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $\ell\ge3$ be a prime different from $p$ with $p^a\equiv-1\pmod
  \ell$ for some $a\ge1$.  Then the $(\ell-1)/2$ numbers $\Gp(j/\ell)$,
  $1\le j\le(\ell-1)/2$, are algebraically independent over $\Qbar$.
\item In particular, by~(a), and for $N=4$ by Theorem~\ref{thm:B},
  $\Gp(1/3)$ is transcendental for $p\equiv2\pmod3$;
  $\Gp(1/4)$ is transcendental for $p\equiv3\pmod4$; $\Gp(1/5)$ and
  $\Gp(2/5)$ are algebraically independent for $p\equiv2,3,4\pmod5$; and
  $\Gp(1/7)$, $\Gp(2/7)$, $\Gp(3/7)$ are algebraically independent for
  $p\equiv3,5,6\pmod7$.
\end{enumerate}
\end{introcor}

\begin{introcor}[The two places]\label{cor:twoplaces}
Let $N\ge3$ and let $p$ be a prime not dividing $N$ with $p^a\equiv-1\pmod N$
for some integer $a\ge1$.  Fix embeddings $\Qbar\subset\C$ and
$\Qbar\subset\Qpbar$.  For integers $n_1,\dots,n_{N-1}$ the following are
equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\prod_{j=1}^{N-1}\Gp(j/N)^{n_j}$ is algebraic.
\item $\sum_{j=1}^{N-1}n_j\bigl(\{gj/N\}-\tfrac12\bigr)=0$ for every
  $g\in(\Z/N\Z)^\times$.
\item $\pi^{-\sum_jn_j}\prod_{j=1}^{N-1}\Gamma(j/N)^{2n_j}$ is algebraic.
\end{enumerate}
\end{introcor}

So the $p$-adic values $\Gp(j/N)$ satisfy exactly the multiplicative
relations that the complex values $\Gamma(j/N)$ satisfy up to rational
powers of $\pi$, and at both places these relations are cut out by the same matrix of
centred fractional parts.  The equivalence of (i) and (ii) is
Theorem~\ref{thm:B} in multiplicative form.  The equivalence of (ii) and
(iii) concerns the complex values only: (ii) implies (iii) by the theorem
of Deligne, Koblitz and Ogus \cite[Appendix by Koblitz and Ogus, theorem on p.~345]{Del79}, and (iii) implies (ii) by the
theorem of Goel \cite[Theorem~1.2]{Goe26} (see also Zhang and Yang
\cite{ZY26}) that $\pi$ and the values $\Gamma(j/N)$, $1\le j<N$, generate
a field of transcendence degree $1+\varphi(N)/2$ over $\Qbar$.  The proof
is in Section~\ref{sec:gamma}.

The first two cases of (b) are Theorem~\ref{thm:main}, whose proof in
Section~\ref{sec:thm1} does not use Theorem~\ref{thm:B}.

Theorem~\ref{thm:B} is a consequence of a statement about crystalline
periods of abelian varieties with complex multiplication.  Let $K\subset\Qbar$
be a Galois CM field of degree $2d$, unramified at $p$, with Galois group
$\Gamma=\Gal(K/\Q)$.  Let $s\in\Gamma$ be the Frobenius of the prime of $K$
determined by the inclusion $\Qbar\subset\Qpbar$, and let $c\in\Gamma$ be
complex conjugation.  Let
\[
  \cW_K=\{v\colon\Gamma\to\Q : v(cg)=-v(g)\text{ for all }g\in\Gamma\},
\]
a $\Q$-vector space of dimension $d$, and let
$\sP=\Qpbar^\times/\Qbar^\times$, written additively; it is a $\Q$-vector
space.  Fix an automorphism $\sigma$ of $\Qpbar$ that induces the
arithmetic Frobenius on the maximal unramified extension of $\Q_p$.

Let $A$ be an abelian variety over a number field, with complex
multiplication by $K$ and good reduction at the place determined by
$\Qbar\subset\Qpbar$, and let $\Phi\subset\Gamma$ be its CM type.  For
$\tau\in\Gamma$, the eigenline of $K$ acting through $\tau$ on the first de
Rham cohomology of $A$, extended to $\Qbar$, has an algebraic generator
$e_\tau$, and the $\sigma$-semilinear crystalline Frobenius $F_\sigma$
satisfies $F_\sigma e_\tau=f_{A,\tau}\,e_{s\tau}$ with
$f_{A,\tau}\in\Qpbar^\times$.  The class $[f_{A,\tau}]\in\sP$ does not
depend on the choice of the generators.  The \emph{Hodge vector} of the
eigenline is $v_{A,\tau}(g)=\mathbf 1_\Phi(g\tau)-\frac12$.  We show in
Section~\ref{sec:symbol} that $v_{A,\tau}\mapsto[f_{A,\tau}]$ extends to a
$\Q$-linear map
\[
  \sF\colon\cW_K\to\sP,
\]
the \emph{crystalline CM period symbol}; it is defined on eigenlines of CM
pieces of arbitrary abelian varieties (Definition~\ref{def:cmline},
Lemma~\ref{lem:symbol}).

\begin{introthm}\label{thm:Aintro}
Assume that $s^a=c$ for some $a\ge1$.  Then for all
$v_1,\dots,v_n\in\cW_K$ and all $a_1,\dots,a_n\in\Qpbar^\times$ with
$[a_i]=\sF(v_i)$,
\[
  \trdeg_{\Qbar}\Qbar(a_1,\dots,a_n)=\dim_\Q\spn(v_1,\dots,v_n).
\]
In particular the crystalline Frobenius coefficients $f_{A,\tau}$ of the
abelian varieties $A$ with complex multiplication by $K$ and good
reduction at $p$ generate a field of transcendence degree $d$ over
$\Qbar$, and so do the coefficients of all the $K$-CM lines of
Definition~\ref{def:cmline}, which include those of abelian varieties with
complex multiplication by CM subfields of $K$.
\end{introthm}

The hypothesis $s^a=c$ means that every abelian variety with complex
multiplication by $K$ has supersingular reduction at $p$
(Lemma~\ref{lem:supersingular}).  For $K=\Q(\zeta_N)$ the element $s$ is
the class of $p$ in $(\Z/N\Z)^\times$ and $c$ is the class of $-1$, so the
hypothesis of Theorem~\ref{thm:Aintro} is the hypothesis of
Theorem~\ref{thm:B}.  Corollary~\ref{cor:iterate} gives the transcendence
degree of the coefficients of the iterates $F_\sigma^e$.

\subsection{The method}

\emph{Theorem~\ref{thm:main}.}  Let $N\in\{3,4\}$, let $p\equiv-1\pmod N$,
and let $E$ be the curve $y^q=1-x^N$, $q=N/(N-2)$, with complex
multiplication by $\Z[\zeta_N]$.  Its reduction $\widetilde E$ at $p$ is
supersingular, and the Frobenius endomorphism $\pi$ of $\widetilde E$
satisfies $\pi^2=-p$.  In an algebraic de Rham basis $(\omega,\eta)$ of
eigenvectors of the complex multiplication, the crystalline realization of
$\pi$ is the matrix $\bigl(\begin{smallmatrix}0&-p/\xi\\ \xi&0
\end{smallmatrix}\bigr)$ for one number $\xi\in\Q_p^\times$, and the
realization of every endomorphism of $\widetilde E$ is a matrix of Laurent
polynomials in $\xi$.  A congruence between the coefficients of the formal
expansions of a Frobenius lift of $\omega$ and of $\eta$ gives
$\xi\in\Qbar^\times\Gp(1/3)^3$ for $N=3$ and $\xi\in\Qbar^\times\Gp(1/4)^2$
for $N=4$ (Proposition~\ref{prop:xigamma}).  It remains to show that $\xi$
is transcendental.  Since $\pi^2$ is a scalar, every prime-to-$p$ torsion
subgroup of $E$ is stable over one finite unramified extension $F$ of
$\Q_p$, so the curves $E/C$ for cyclic subgroups $C$ of order $n\le T$,
$p\nmid n$, are all defined over $F$.  They fall into finitely many
isomorphism classes modulo
a fixed power of $p$, and one fixed isogeny of bounded degree for each
class brings every one of them back to a curve congruent to $E$ modulo that
power.  For every large $X$ this gives about $X^2$ distinct points of the
Legendre family, of degree $O(X)$ and height $O(\log X)$, in one
$p$-adic disc.  At each of them the horizontal transport of the
Gauss--Manin connection, which on this disc is the crystalline comparison
map, is the realization of an endomorphism of $\widetilde E$, hence a
Laurent polynomial in $\xi$.  If $\xi$ were algebraic, these would be
algebraic values at too many points, contradicting
Theorem~\ref{thm:interp} below with $t=0$.  The Taylor estimate that
Theorem~\ref{thm:interp} needs is proved for the Legendre system from an
explicit logarithmic fundamental matrix with constant determinant, so the
proof of Theorem~\ref{thm:main} does not use Andr\'e's theory of
$G$-functions.

\emph{The interpolation inequality.}  Let $dY/dz=AY$ be a linear
differential equation on a curve over a number field, with connected
monodromy group $G$ of dimension $b$, and let $Y$ be a $p$-adic analytic
solution on a disc.  Suppose that the Taylor coefficients of the solutions
at algebraic points have the arithmetic size of equations of geometric
origin, and that for arbitrarily large $X$ there are between $c_0X^2/\log
X$ and $c_1X^2$ algebraic points $P$ in the disc, of degree $O(X)$ and
height $O(\log X)$, such that every value $Y(P)$ is the value at one fixed
point $\alpha$ of a rational map, of bounded degree, from a variety $Z$ of
dimension $t$.  Theorem~\ref{thm:interp} states that then $3t\ge b$.  The
point $\alpha$ is treated as a formal variable: the auxiliary interpolation
determinant is formed over a number field, with coefficients in the
coordinate ring of $Z$, and $\alpha$ enters only through a change of rows
whose cost is linear in the order of vanishing.  Surjectivity of the
interpolation map comes from the Harder--Narasimhan filtration of a
modification of a trivial bundle along the sample points, and a gap in that
filtration is excluded by the monodromy.  The constant $3$ cannot be
lowered (Remark~\ref{rem:sharp}).

\emph{The general theorem.} To prove Theorem~\ref{thm:Aintro} we
take two CM types differing at one conjugate pair. For $d\ge2$ we
use the integral unitary moduli problem attached to their polarized
product, and for $d=1$ a modular curve. The Zariski closure of
adjoint monodromy is $\prod_{j=1}^d\PGL_2$, of dimension $3d$.
Primes splitting completely in $K(\zeta_n)$ give the sample.
Under $s^a=c$ the reduction is supersingular. After a fixed local
extension Frobenius acts by scalars on prime-to-$p$ torsion, so
the subgroups are stable and the quotient points are rational over
one local field. For an unbounded set of sample sizes a positive
proportion return to one fixed residue disc.  Their transport matrices are parametrized by the
coefficients $r_\tau$ of a special isogeny between the reductions, and
Theorem~\ref{thm:interp} shows that these $d$ numbers are algebraically
independent (Theorem~\ref{thm:relative}).  The passage from the $r_\tau$ to
the symbol $\sF$ uses crystalline invariance of Tate-twisted Hodge
classes on abelian varieties at good places over a field of definition
of the classes \cite[\S\S5.2--5.3]{Bla92}, and conjugation by $\sigma^a$ on
$r_\tau$.  Theorem~\ref{thm:B} follows by applying Theorem~\ref{thm:Aintro}
to Fermat curves.  In the basis of Section~\ref{sec:gamma},
Proposition~\ref{prop:coleman} expresses their Frobenius coefficients
up to algebraic factors as quotients of products of values of $\Gp$
for every prime $p\nmid N$, including $p=2$.  For odd $p\nmid N$
compare Coleman's formula as given in \cite[Theorem~1(i)]{Kas15}.

\section{Related work}
\label{sec:related}

\emph{Relations among $p$-adic gamma values.}  The function $\Gp$ is due to
Morita \cite{Mor75}.  Gross and Koblitz \cite{GK79} expressed Gauss sums
through $\Gp$, which gives the relations \eqref{eq:GK}.  See also
Dwork on the $p$-adic gamma function \cite{Dwo83}, Coleman on the
Gross--Koblitz formula and the Frobenius matrices of Fermat curves
\cite{Col87,Col90}, and Ogus on a $p$-adic analogue of the
Chowla--Selberg formula \cite{Ogu90}.  Colmez \cite{Col93}
studied $p$-adic periods of CM abelian varieties and their
determination by Hecke characters.
Kahn and Otsubo \cite{KO26} attach Hecke characters to CM motives of
abelian type, describe their complex and $p$-adic periods, and formulate the
relations of Koblitz and Ogus among rational gamma values.  Ancona and
Fr\u{a}\c{t}il\u{a} \cite{AF25} study Andr\'e's $p$-adic periods, prove an
upper bound for their transcendence degree and formulate a $p$-adic period
conjecture; see also \cite{Fra26}.  See also the thesis of Urfels on
$p$-adic $L$-functions of abelian varieties with complex multiplication
\cite{Urf98}.

\emph{Records of the problem.}  Yang \cite[Remark~4]{Yan18} attaches to an
imaginary quadratic field $\Q(\sqrt d)$ a product of values of $\Gp$ at
fractions with denominator $|d|$, and writes that it ``is expected'' to be
transcendental when $p$ is inert in $\Q(\sqrt d)$; for $d=-3$ and $d=-4$
this product is, by the reflection formula, a root of unity times a
nonzero rational power of $\Gp(1/3)$ and of $\Gp(1/4)$ respectively.  Chang, Wei and Yu
\cite[\S1.1]{CWY24} pose the question recalled in Section~\ref{sec:intro}
and answer its analogue in positive characteristic.  Ancona and
Fr\u{a}\c{t}il\u{a} \cite[Example~5.13]{AF25} and
Fr\u{a}\c{t}il\u{a} \cite[Example~2.2.10]{Fra26} state the expectation recalled in Section~\ref{sec:intro} in the
unramified supersingular case.  The Kummer example, deduced from
Mahler's theorem, was the only nontrivial case of the conjecture
known to them at the time \cite[Example~9.6]{AF25},
\cite[Example~2.2.15, pp.~40--41]{Fra26}.
T.-W.~Chang
\cite[\S1.1, p.~2]{Cha25} writes that ``it remains unknown'' whether the values of $\Gp$
at rational arguments not accounted for by the formula of Gross and
Koblitz are transcendental.  Andr\'e \cite[Conjecture~I.5.3.10]{And03}
formulates a conjecture on the Betti and de Rham $\Qbar$-structures of the
crystalline cohomology of supersingular reductions;
Theorem~\ref{thm:main} is in its direction.

\emph{The $p$-adic analytic subgroup theorem.}  The $p$-adic analytic
subgroup theorem \cite{FP15}, and its application by Mohajer and Sebbar to
linear relations among $p$-adic periods of $1$-motives with good reduction
\cite{MS25}, concern $p$-adic logarithms of algebraic points of commutative
algebraic groups.  The number $\xi$ of Section~\ref{sec:thm1} is not
defined in this way: it compares, through crystalline Frobenius, the
$\Qbar$-structure on crystalline cohomology given by the endomorphisms of
the supersingular reduction with the algebraic de Rham structure, and we
do not know how to deduce its transcendence from these results.  Mohajer
\cite{Moh26} determines the algebraic relations among the full de Rham
comparison periods of elliptic curves over finite extensions of $\Q_p$,
with values in Fontaine's field $B_{\mathrm{dR}}$, and among their
normalized images in $\Cp$; these are \'etale--de Rham comparison periods,
not the crystalline Frobenius coefficients considered here.

\emph{Function fields and the complex case.}  In positive characteristic,
Anderson, Brownawell and Papanikolas \cite{ABP04} determined all algebraic
relations among geometric gamma values, and Chang, Wei and Yu \cite{CWY24}
proved the $v$-adic analogue for arithmetic gamma values.  For the complex
gamma function, Chudnovsky proved that $\Gamma(1/3)$ and $\Gamma(1/4)$ are
transcendental, and indeed that each of them is algebraically independent
of $\pi$ \cite{Chu84}.  Using the period orbit bound of OpenAI
\cite{OAI26c}, by which every algebraic relation among the entries of a
period matrix holds on its orbit under the connected $2$-adic algebraic
monodromy group, Goel \cite[Theorem~1.2]{Goe26} and Zhang and Yang
\cite{ZY26} have proved that $\pi$ and the values
$\Gamma(j/N)$, $1\le j<N$, generate a field of transcendence degree
$1+\varphi(N)/2$ over $\Qbar$.  Theorems~\ref{thm:main} and~\ref{thm:B} are
$p$-adic counterparts, for Morita's $\Gp$; they concern coefficients of
crystalline Frobenius rather than complex periods.
Corollary~\ref{cor:twoplaces} compares the two places: combined with
\cite[Theorem~1.2]{Goe26}, Theorem~\ref{thm:B} shows that at the
denominators $N$ with $p^a\equiv-1\pmod N$ the $p$-adic and the complex
values satisfy the same multiplicative relations, up to rational powers of
$\pi$.

\emph{$p$-adic transcendence.}  OpenAI \cite{OAI26a} has proved the
$p$-adic Schanuel conjecture for arguments in the disc of convergence of
the $p$-adic exponential, and \cite{OAI26b} that $\Q$-linearly independent
$p$-adic logarithms of algebraic numbers are algebraically independent over
$\Qbar$.  These theorems concern $\exp_p$ and $\log_p$ and do not involve
$\Gp$ or Frobenius.  Davidson \cite{Dav26}, using the comparison estimates
of \cite{OAI26a}, proves independence of $p$-adic $L$-values, including
Taylor coefficients of the derivative of $\log\Gp$; the values $\Gp(j/N)$
themselves are not treated there.

\emph{The interpolation method.}  The proof of Theorem~\ref{thm:interp}
belongs to the family of the slope method of Bost \cite{Bos01} and of Bost
and Chambert-Loir \cite{BCL09} (see also \cite{CL02,Gas10}), and of the
interpolation determinants of Laurent \cite{Lau94}; the arithmetic size
input is a hypothesis, proved in the applications either directly
(Section~\ref{sec:thm1}) or by Andr\'e's theory of $G$-functions
\cite{And89}.  It differs from those works in three respects.  First, the
parameters of the unknown values are kept as formal variables: the
observation space is a tensor product of the polynomials on the parameter
variety with the polynomials on the monodromy group, so the determinant is
algebraic and independent of the parameter point.  Second, the
Harder--Narasimhan filtration is that of a geometric vector bundle on the
curve, modified along a Galois-closed set of many algebraic points; a gap
in it is excluded by the monodromy, and this yields surjectivity of the
interpolation map.  Third, the conclusion is a lower bound for a
transcendence degree, whereas the slope method of \cite{Bos01,BCL09} gives
criteria for algebraicity.

Several earlier $p$-adic transcendence methods concern values of the $p$-adic
exponential and logarithm and of exponential maps of commutative algebraic
groups: Mahler proved the $p$-adic analogue of the theorem of Gelfond and
Schneider \cite{Mah35}, Bertrand \cite{Ber77} proved a $p$-adic theorem of Schneider--Lang
type for one-parameter subgroups of group varieties, and the $p$-adic
analytic subgroup theorem \cite{FP15} belongs to the same line.  A different line is the theorem of
Barr\'e-Sirieix, Diaz, Gramain and Philibert \cite[theorem, parts (i)--(ii)]{BDGP96}
(see also \cite[p.~74 and Appendix, pp.~87--88]{Gra99}), which proves
the $p$-adic conjecture of Manin and the complex conjecture of Mahler on
the modular function $J$.  In the proof by contradiction, $q$ and
$J(q)$ are assumed algebraic, with $0<|q|<1$.  The modular equations
then give algebraic values $J(q^m)$ of controlled degree and height
along a Hecke orbit, with $q^m$ in the disc of the cusp.
In his discussion of Schneider's theorem on elliptic periods,
Gramain \cite[pp.~77--78 and entry Bar1 on p.~88]{Gra99} credits
Katia Barr\'e with a purely modular proof in 1995 covering both
the complex and the $p$-adic cases.
Our samples are drawn from Hecke orbits of CM points with supersingular
reduction.
In Section~\ref{sec:thm1} the return to one disc uses isogenies obtained
by lifting finite \'etale kernels from a fixed thickening of the special
fibre.  A closed disc of radius less than $1$ inside an ordinary residue
disc of the $j$-line contains only finitely many CM points
\cite[Corollary~B, p.~1242]{HMRL20}. On the supersingular locus of the
$j$-line, Herrero, Menares and Rivera-Letelier describe the asymptotic
distribution of CM points and partial Hecke orbits
\cite[Theorems~A--C]{HMRLII}.
Theorem~\ref{thm:interp} concerns
instead the values, at many algebraic points, of a solution of a linear
differential equation, and its main hypothesis is on the monodromy group
of the equation; in the applications this group is $\SL_2$ or a product
of copies of $\PGL_2$.  In this respect the nearest earlier method is Andr\'e's use of Bombieri's principle of global relations
\cite[\S\S3.1--3.2]{And25}.  For a fixed vector of $G$-functions
satisfying a first-order linear system over a number field's rational
function field, the height of an algebraic argument admitting an
exceptional homogeneous global relation of degree $\delta$ is bounded
polynomially in $\delta$.  Globality requires the relation at all
places where the argument has absolute value less than both $1$ and
the local convergence radius.  Exceptionality excludes specialization
of a functional relation of the same degree.
Theorem~\ref{thm:interp} gives a lower bound for a transcendence degree.

\section{Conventions}
\label{sec:conv}

\subsection{Fields and heights}
Besides $\Qbar\subset\Qpbar\subset\Cp$ we fix an embedding
$\Qbar\subset\C$; it is used only to speak of Betti cohomology, Hodge types
and complex monodromy.  We write $|\cdot|_p$ for the absolute value on $\Cp$
with $|p|_p=p^{-1}$.  For a number field $L$ and a place $v$ of $L$ let $d_v$ be the
local degree $[L_v:\Q_w]$, where $w$ is the place of $\Q$ below $v$ and
$\Q_\infty=\mathbb R$, and let $|\cdot|_v$ extend the usual absolute value
of $\Q_w$.  The absolute logarithmic height of $x=(x_0:\dots:x_n)\in\mathbb
P^n(L)$ is
$h(x)=[L:\Q]^{-1}\sum_v d_v\log\max_i|x_i|_v$; it does not depend on $L$.
For a tuple or matrix $y$ of algebraic numbers we write
$h^+(y)=h(1:y)$, the height of the point whose coordinates are $1$ and the
entries of $y$; for $x\in\Qbar$ we write $h(x)=h^+(x)$.  For
$x\in L^\times$ the product formula $\sum_vd_v\log|x|_v=0$ gives, at the
place $v_0$ induced by $|\cdot|_p$,
\begin{equation}\label{eq:liouville}
  -\log|x|_p\le\frac{[L:\Q]}{d_{v_0}}\,h(x)\le[L:\Q]\,h(x).
\end{equation}

\subsection{Galois conventions}
For a Galois extension $K/\Q$ inside $\Qbar$ we identify the embeddings
$K\to\Qbar$ with $\Gamma=\Gal(K/\Q)$; for $g,\tau\in\Gamma$ the product
$g\tau$ is the composite $g\circ\tau$.  If $K$ is a CM field, complex
conjugation induces the same element $c\in\Gamma$ for every embedding
$K\to\C$, and $c$ is central in $\Gamma$.  If $K$ is unramified at $p$, the
automorphism $\sigma$ fixed in the introduction maps $K$ into itself and
restricts to the Frobenius $s$ of the prime of $K$ below the maximal ideal
of the valuation ring of $\Qpbar$; two embeddings $g,g'$ induce the same
prime of $K$ if and only if $g'\in\langle s\rangle g$.

We write $x\doteqa y$ for $x,y\in\Qpbar^\times$ if $x/y\in\Qbar^\times$,
and $[x]$ for the class of $x$ in $\sP=\Qpbar^\times/\Qbar^\times$, written
additively.  The group $\sP$ is torsion-free, since $x^n\in\Qbar^\times$
implies $x\in\Qbar$, and divisible, since $\Qpbar$ is algebraically closed;
hence $\sP$ is a $\Q$-vector space.  Since $\sigma(\Qbar)=\Qbar$, the
automorphism $\sigma$ acts $\Q$-linearly on $\sP$.

\subsection{Crystalline Frobenius}
\label{subsec:cris}
Let $A$ be an abelian variety over a number field $F\subset\Qbar$ with good
reduction at the place $v$ of $F$ induced by $\Qbar\subset\Qpbar$.  Let
$k_v$ be the residue field, $\bar A$ the reduction, $W=W(k_v)$ and
$K_0=W[1/p]\subset F_v\subset\Qpbar$.  Let $H_{\mathrm{cris}}(\bar A)$ be
the first crystalline cohomology of $\bar A$ over $W$, tensored with $\Q$,
with its Frobenius $\phi$, which is bijective and semilinear for the
Frobenius of $K_0$.  We use the following standard facts on crystalline
cohomology \cite{Ber74}; for the sources of \ref{F:BO} and the proof of
\ref{F:func} see the paragraphs after the list.
\begin{enumerate}[label=(F\arabic*)]
\item\label{F:BO} (The Berthelot--Ogus isomorphism) There is a canonical isomorphism
  $H_{\mathrm{cris}}(\bar A)\otimes_{K_0}F_v\cong H^1_{\mathrm{dR}}(A/F)
  \otimes_F F_v$, compatible with pullback by homomorphisms of abelian
  varieties over $F$ (on the left through their reductions), with cup
  products and polarizations, and with finite extension of $F$.
\item\label{F:func} Pullback by homomorphisms of abelian varieties over
  finite fields commutes with $\phi$; the perfect pairing
  $\langle\ ,\ \rangle_\lambda$ on $H_{\mathrm{cris}}(\bar A)$ defined by a
  polarization $\lambda$ satisfies $\langle\phi x,\phi
  y\rangle_\lambda=p\,\phi_0(\langle x,y\rangle_\lambda)$, where $\phi_0$ is
  the Frobenius of $K_0$, and $\langle u^*x,y\rangle_{\lambda}=\langle
  x,(u^\dagger)^*y\rangle_{\lambda'}$ for a homomorphism $u$ to an abelian
  variety with polarization $\lambda'$, where
  $u^\dagger=\lambda^{-1}u^\vee\lambda'$.
\end{enumerate}

\emph{Sources for \ref{F:BO} and proof of \ref{F:func}.}  For the
isomorphism in \ref{F:BO} see \cite[Corollary~2.5, Remark~2.6(ii),
(2.6.1)]{BO83}.  Ito, Ito and Koshikawa characterize it by a unique
$\phi$-equivariant section \cite[Proposition~11.5 and its proof,
pp.~61--62]{IIK21}, and show that it is functorial for pullback and
compatible with cup products and first Chern classes
\cite[proof of Corollary~11.6, p.~62]{IIK21}.  Their setting, a smooth
proper scheme over the integers of a finite totally ramified extension of
$W(k)[1/p]$ with $k$ perfect \cite[\S11, pp.~58 and~60]{IIK21}, covers the abelian
scheme over the integers of $F_v$, since $F_v$ is totally ramified over
$K_0$.  Compatibility with finite extension of $F$ follows from the
uniqueness of the section, which keeps its defining properties after
extension of scalars, together with the base change of crystalline cohomology along
$W_n(k_v)\to W_n(k')$ for a finite extension $k'$ of $k_v$ and every
$n\ge1$ \cite[Remark~60.24.9, Tag~07MU]{Stacks}, which passes to the
limit over $n$ since $W(k')$ is finite free over $W(k_v)$; see also
\cite{Ber74}.  Compatibility with polarizations follows from the
construction of the pairing below out of a first Chern class by pullbacks
and cup products.

The Frobenius $\phi$ is induced by the absolute Frobenius $F_{\bar A}$ of
$\bar A$ over the Frobenius of $W$ \cite[Section~60.26, Tag~07N0]{Stacks}.
Since $u\circ F_{\bar A}=F_{\bar A'}\circ u$ for every morphism
$u\colon\bar A\to\bar A'$ of $k_v$-schemes, $\phi$ commutes with pullback;
it is multiplicative and acts factorwise on K\"unneth components
\cite[Appendix~A, Propositions~A.5 and~A.7, p.~1170]{Sri19}.  For a line
bundle $\mathscr L$ one has $F_{\bar A}^*\mathscr L\cong\mathscr L^{\otimes p}$,
and $c_1$ is natural \cite[Proposition~5.10 and Remark~5.6]{Pet03} and
additive \cite[\S5.2, (6)--(8), p.~91]{Pet03}, so
$\phi(c_1(\mathscr L))=p\,c_1(\mathscr L)$.
Let $\mathscr P$ be the Poincar\'e bundle on $\bar A\times\bar A^\vee$ and
let $t_A\in H_{\mathrm{cris}}(\bar A)\otimes_{K_0}H_{\mathrm{cris}}(\bar
A^\vee)$ be the K\"unneth component of type $(1,1)$ of $c_1(\mathscr P)$.
By the Berthelot--Ogus isomorphism for $A\times A^\vee$ in degrees $1$
and $2$ \cite[Proposition~11.5 and its proof]{IIK21} and the compatibilities
above,
applied to $A\times A^\vee$
and its two projections, the K\"unneth decompositions correspond, and
$t_A\otimes1$ is the K\"unneth component of type $(1,1)$ of the de Rham
class $c_1(\mathscr P)$ of the Poincar\'e bundle on $A\times A^\vee$ over
$F_v$.  That component is a perfect tensor: the pairing it defines between
the duals of the first de Rham cohomology of $A$ and of $A^\vee$ is
non-degenerate, for abelian schemes over any base flat over $\Z$
\cite[\S1, Theorem~1.1 and the Remark following it, p.~1380; end of
proof, p.~1390]{Col98}.  Perfectness of a tensor is unchanged by the field
extension $F_v/K_0$, so $t_A$ is perfect, and we let $\beta_A$ be the
inverse pairing: if $t_A=\sum_ia_i\otimes b_i$ with bases $(a_i)$ and
$(b_i)$, then $\beta_A(a_j,b_i)=\delta_{ij}$, independently of the bases.
The pullback $\lambda^*$ is bijective.  Indeed, for an abelian variety $B$
over $F$ with group law $m$ and $x\in H^1_{\mathrm{dR}}(B/F)$, the
K\"unneth formula gives $m^*x=p_1^*a+p_2^*b$, and restriction along
$(1,0)$ and $(0,1)\colon B\to B\times B$ gives $a=b=x$; hence $[n]^*x=nx$
by induction on $n$.  There is an isogeny $\mu$ with
$\mu\lambda=[\deg\lambda]$ and $\lambda\mu=[\deg\lambda]$
\cite[(5.12), p.~75]{vdGM}, so $\lambda^*$ is bijective on
$H^1_{\mathrm{dR}}$ and, by \ref{F:BO}, on $H_{\mathrm{cris}}$.  Put
$\langle x,y\rangle_\lambda=\beta_A(x,(\lambda^*)^{-1}y)$.  It is a
perfect pairing, and it is the extension of scalars of the pairing on
$H^1_{\mathrm{dR}}(A/F)$ defined in the same way.

\emph{Frobenius.}  Since $\phi(c_1(\mathscr P))=p\,c_1(\mathscr P)$ and
$\phi$ acts factorwise, $(\phi\otimes\phi)(t_A)=p\,t_A$.  Hence
$t_A=\sum_i\phi(a_i)\otimes p^{-1}\phi(b_i)$, where $(\phi(a_i))$ and
$(p^{-1}\phi(b_i))$ are again bases, and
$\beta_A(\phi a_j,\phi b_i)=p\,\delta_{ij}$; by semilinearity
$\beta_A(\phi x,\phi z)=p\,\phi_0(\beta_A(x,z))$.  As $\phi$ commutes with
$\lambda^*$, $\langle\phi x,\phi y\rangle_\lambda
=p\,\phi_0(\langle x,y\rangle_\lambda)$.

\emph{Adjunction.}  For $u\colon\bar A\to\bar A'$ the dual $u^\vee$ is
characterized by $(u\times1)^*\mathscr P_{A'}\cong(1\times
u^\vee)^*\mathscr P_A$ on $\bar A\times\bar A'^\vee$.  Taking first Chern
classes and their $(1,1)$-components,
$(u^*\otimes1)(t_{A'})=(1\otimes(u^\vee)^*)(t_A)$, that is,
$\beta_A(u^*x,z)=\beta_{A'}(x,(u^\vee)^*z)$ for $x\in
H_{\mathrm{cris}}(\bar A')$ and $z\in H_{\mathrm{cris}}(\bar A^\vee)$.
Since $(u^\dagger)^*=(\lambda')^*(u^\vee)^*(\lambda^*)^{-1}$, this gives
$\langle u^*x,y\rangle_\lambda=\langle x,(u^\dagger)^*y\rangle_{\lambda'}$.
Here, as everywhere below, $\lambda$ and $\lambda'$ are polarizations of
$A$ and of an abelian variety $A'$ over $F$ with good reduction at $v$,
and act on $H_{\mathrm{cris}}$ through their reductions.

We put
$\mathbf H(A)=H^1_{\mathrm{dR}}(A/F)\otimes_F\Qpbar\cong
H_{\mathrm{cris}}(\bar A)\otimes_{K_0}\Qpbar$, call the elements of
$H^1_{\mathrm{dR}}(A/F)\otimes_F\Qbar\subset\mathbf H(A)$ \emph{algebraic},
and define
\[
  F_\sigma=\phi\otimes\sigma\colon\mathbf H(A)\to\mathbf H(A),
\]
a bijective $\sigma$-semilinear map.  By \ref{F:BO} and \ref{F:func} it
commutes with pullback by every homomorphism $u\colon\bar A\to\bar A'$ of
special fibres (defined over a finite extension of $k_v$; we enlarge $F$
by a finite extension unramified at the chosen place $v$ so that $u$
is defined over the enlarged residue field), it does not
change when $F$ is enlarged, and the pairing $\langle\ ,\ \rangle_\lambda$
on $\mathbf H(A)$ defined by a polarization $\lambda$ of $A$ satisfies
$\langle F_\sigma x,F_\sigma y\rangle_\lambda=p\,\sigma(\langle
x,y\rangle_\lambda)$.  Finally, transport of structure along the
automorphism $\sigma$ of $\Qpbar$ gives, for the conjugate abelian variety
$A^\sigma$ over $\sigma(F)$, a $\sigma$-semilinear bijection
$\sigma^*\colon\mathbf H(A)\to\mathbf H(A^\sigma)$ which maps algebraic
vectors to algebraic vectors, commutes with pullback by homomorphisms,
both of abelian varieties over number fields and of special fibres
($\sigma^*(u^*x)=(u^\sigma)^*\sigma^*x$, where $u^\sigma$ is the transported
homomorphism), preserves the Hodge filtration, and satisfies
\begin{equation}\label{eq:transport}
  F_\sigma\circ\sigma^*=\sigma^*\circ F_\sigma ,
\end{equation}
the Berthelot--Ogus isomorphism being natural under this base change.  The
same holds for $\sigma^a$ in place of $\sigma$.

\section{Arithmetic horizontal interpolation}
\label{sec:interp}

\subsection{Setting and statement}
\label{subsec:setting}

Let $L\subset\Qbar$ be a number field and $C$ a smooth geometrically
integral projective curve over $L$, of genus $g_C$.  Let $z\in L(C)$ be
nonconstant, with divisor of poles $\Delta$.  Let $G\subset\GL_n$ be a
connected linear algebraic group over $L$ of dimension $b\ge1$, and let
$A\in\Lie(G)\otimes_LL(C)$.  We consider the differential equation
\begin{equation}\label{eq:conn}
  \frac{dY}{dz}=AY .
\end{equation}
Let $S\subset C(\Qbar)$ be a finite set, stable under $\Gal(\Qbar/L)$,
containing the support of $\Delta$, the zeros of $dz$ and the poles of
$A$.  For $u\in C(\Qbar)\smallsetminus S$ let
$Y_u=\sum_{j\ge0}T_j(u)(z-z(u))^j$ be the formal solution of
\eqref{eq:conn} at $u$ with $T_0(u)=1$; its coefficients lie in
$\mathrm M_n(L(u))$.  For a function $f$ regular at $u$ we write
$f^{[j]}(u)$ for the coefficient of $(z-z(u))^j$ in its expansion at $u$.

\begin{lemma}\label{lem:basis}
There are functions $f_1=1,f_2,\dots,f_\delta\in L(C)$, $\delta=\deg\Delta$,
regular outside the support of $\Delta$, and integers $0=a_1\ge
a_2,\dots,a_\delta$, such that for every integer $N\ge\max_k(-a_k)$ the
functions $f_kz^\nu$, $1\le k\le\delta$, $0\le\nu\le N+a_k$, form an
$L$-basis of $H^0(C,\cO_C(N\Delta))$.
\end{lemma}

\begin{proof}
The morphism $z\colon C\to\mathbb P^1_L$ is finite and flat of degree
$\delta$, so $z_*\cO_C$ is locally free of rank $\delta$, hence isomorphic to
$\bigoplus_k\cO(a_k)$ by Grothendieck's theorem.  Since
$H^0(\mathbb P^1,z_*\cO_C)=H^0(C,\cO_C)=L$, exactly one $a_k$ is $0$ and the
others are negative.  On $\mathbb A^1=\mathbb P^1\smallsetminus\{\infty\}$
the summand $\cO(a_k)$ is free on a generator $f_k\in H^0(C\smallsetminus
\Delta,\cO_C)$, and we may take $f_1=1$.  Since $\cO_C(N\Delta)=z^*\cO(N)$,
the projection formula gives
$H^0(C,\cO_C(N\Delta))=\bigoplus_kH^0(\mathbb P^1,\cO(N+a_k))$, and the
global sections of $\cO(N+a_k)$ are the products of $f_k$ with the
polynomials in $z$ of degree at most $N+a_k$.
\end{proof}

We fix such $f_1,\dots,f_\delta$.  The hypotheses of the theorem are the
following.

\begin{enumerate}[label=(H\arabic*)]
\item\label{H:mon} \emph{Monodromy.}  The Zariski closure in $G_\C$ of the
  monodromy group of \eqref{eq:conn} on $(C\smallsetminus S)(\C)$, computed
  with a local solution whose value at the base point is $1$, is $G_\C$.
\item\label{H:disc} \emph{Disc and solution.}  There are $z_*\in\Cp$ and
  $0<r_0<R_0$ and a subset $\cD\subset C(\Cp)$ containing no pole of $A$,
  on which $z$ restricts to a bijection onto $D(z_*,R_0)=\{w\in\Cp:
  |w-z_*|_p\le R_0\}$ with analytic inverse, such that
  $f_1,\dots,f_\delta$, composed with the inverse, are given by power series
  in $w-z_*$ converging on $D(z_*,R_0)$.  The map $Y\colon\cD\to G(\Cp)$, given by a power series
  in $z-z_*$ converging on $D(z_*,R_0)$, satisfies \eqref{eq:conn}.  We put
  $\cD'=\{P\in\cD:|z(P)-z_*|_p\le r_0\}$.
\item\label{H:TG} \emph{Taylor growth.}  There is $C_1\ge1$ such that for
  every $u\in C(\Qbar)\smallsetminus S$ and every $s\ge0$,
  \begin{equation}\label{eq:TG}
    h^+\bigl(T_0(u),\dots,T_s(u)\bigr)\le C_1(s+1)\bigl(1+h(z(u))\bigr),
  \end{equation}
  and the same bound holds for $\bigl(f_k^{[0]}(u),\dots,f_k^{[s]}(u)\bigr)$,
  $1\le k\le\delta$.
\item\label{H:sample} \emph{Sample.}  There are constants
  $c_0,c_1,c_2,c_3>0$ and $\delta_0\ge1$, a geometrically integral closed
  subvariety $Z\subset\mathbb A^{n_Z}$ defined over $L$, of dimension $t$, a
  point $\alpha\in Z(\Cp)$ lying in no proper closed subvariety of $Z$
  defined over $\Qbar$, and an unbounded set $\mathcal X\subset[2,\infty)$
  such that for every $X\in\mathcal X$ there are pairwise distinct points
  $P_1,\dots,P_M\in\cD'\cap C(\Qbar)$ and rational maps
  $y_1,\dots,y_M\colon Z\dashrightarrow G$ with:
  \begin{enumerate}[label=(\alph*)]
  \item $c_0X^2/\log X\le M\le c_1X^2$;
  \item $h(z(P_i))\le c_3\log X$;
  \item $y_i$ is given by $n^2$ quotients of polynomials of degree at most
    $\delta_0$ with a common denominator, with coefficients in a number
    field $L_i\supseteq L(P_i)$ such that $[L_i:L]\le c_2X$;
  \item $Y(P_i)=y_i(\alpha)$;
  \item $P_i\notin S$.
  \end{enumerate}
\end{enumerate}

Since $\alpha$ lies in no proper subvariety of $Z$ over $\Qbar$, each $y_i$
is regular at $\alpha$.  All the data in \ref{H:mon}--\ref{H:sample} other
than $X$, the points $P_i$, the maps $y_i$ and the fields $L_i$ are fixed
before $X$: the curve, the equation, $S$, the discs and $Y$, the constants
$c_0,c_1,c_2,c_3,\delta_0$, the variety $Z$ with its embedding, the point
$\alpha$ and the field $L$.  The upper bound $M\le c_1X^2$ can always be
arranged by discarding points.  No height bound is assumed for the
coefficients of the $y_i$, and none for $\alpha$: they enter the proof only
through constants that do not depend on the order of vanishing $m$ of
Section~\ref{subsec:proofinterp} (Lemma~\ref{lem:rows} and Step~7), and
these disappear in the limit $m\to\infty$.  Since $|\Cp^\times|=p^{\Q}$ is
dense in $(0,\infty)$, replacing $R_0$ in \ref{H:disc} by an element of
$|\Cp^\times|$ in $(r_0,R_0)$, and $\cD$ by the preimage of the smaller
disc, changes neither $\cD'$ nor \ref{H:mon}, \ref{H:TG}
and~\ref{H:sample}; so we may and do assume $R_0\in|\Cp^\times|$.  Then a
power series in $w-z_*$ converging on $D(z_*,R_0)$ converges at a point
$w$ with $|w-z_*|_p=R_0$, so its coefficients $a_l$ satisfy
$|a_l|_pR_0^l\to0$.

\begin{theorem}[Arithmetic horizontal interpolation]\label{thm:interp}
Under \ref{H:mon}--\ref{H:sample},
\[
  3t\ge b .
\]
\end{theorem}

\subsection{Taylor growth for equations of geometric origin}
\label{subsec:TG}

For the Legendre system used in Section~\ref{sec:thm1}, hypothesis
\ref{H:TG} is proved directly there (Proposition~\ref{prop:TGLeg}).  For
the equations of Sections~\ref{sec:relative}--\ref{sec:gamma} it follows
from Andr\'e's theorem that differential operators of geometric origin are
$G$-operators, by the elementary argument of Lemma~\ref{lem:TGalg} and
Proposition~\ref{prop:TG}.  Let $C^\circ\subset C\smallsetminus S$ be an
affine open subset and $R=\cO(C^\circ)$; then $\partial=d/dz$ is a
derivation of $R$.  Put $A_0=1$ and $A_{j+1}=\partial A_j+A_jA$, so that
$d^jY_u/dz^j=A_jY_u$ and hence
\begin{equation}\label{eq:Taylor}
  T_j(u)=\frac{A_j(u)}{j!},\qquad f^{[j]}(u)=\frac{\partial^jf(u)}{j!}
  \qquad(u\in C^\circ(\Qbar),\ f\in R).
\end{equation}

For $\Gamma\in\mathrm M_N(L(z))$ define $\Gamma_j$ by the same recursion,
$\Gamma_0=1$ and $\Gamma_{j+1}=\Gamma_j'+\Gamma_j\Gamma$.  If $Q\in L[z]$ is
nonzero and $Q\Gamma\in\mathrm M_N(L[z])$, then
$Q^j\Gamma_j\in\mathrm M_N(L[z])$; let $q_s$ be the least positive integer
such that $q_sQ^j\Gamma_j/j!\in\mathrm M_N(\cO_L[z])$ for all $j\le s$.
\emph{Galochkin's condition} is $\log q_s=O(s)$.  For the simultaneous
denominator and the equivalent condition of Bombieri on generic radii,
see \cite[pp.~252--253 and Theorem~6.7]{Riv19}.  There the clearing
polynomial is taken of minimal degree.  We can take the monic least
common multiple of the reduced entry denominators over $L$, which
remains of minimal degree over $\Qbar$ by coprimality.  The term $j=0$
is integral, and an element of $L$ is an algebraic integer exactly
when it lies in $\cO_L$.  The condition does not
depend on $Q$: the admissible $Q$, together with zero, form a nonzero ideal of
$L[z]$,
so each admissible $Q$ is a polynomial multiple $hQ_0$ of a generator $Q_0$; multiplying
by $h^j$ changes the common denominator of the coefficients by a factor at
most $e^{O(j)}$, and so does dividing by $h^j$, by Gauss's lemma over
$\cO_L$ (the content ideal of a product of polynomials is the product of
their content ideals).  Nor does it depend on a change of basis
$\Gamma\mapsto\Gamma^G=G^{-1}\Gamma G-G^{-1}G'$, $G\in\GL_N(L(z))$,
because the matrices $\Gamma^G_j/j!$ of the new basis are
$\sum_{a+b=j}\frac{(G^{-1})^{(a)}}{a!}\frac{\Gamma_b}{b!}G$ and the Taylor
coefficients in $\varepsilon$ of $1/U(z+\varepsilon)$, for a denominator
$U$ of $G$ and $G^{-1}$, have denominators dividing powers of $U$.  Regard
$L(C)^n$ as an $L(z)$-vector space of dimension $n\delta$.  In a basis,
$\nabla=d-A\,dz$ becomes $d/dz-\Gamma$ with
$\Gamma\in\mathrm M_{n\delta}(L(z))$, and $\nabla$ is a
\emph{$G$-connection} if $\Gamma$ satisfies Galochkin's condition.

\begin{citedthm}[Deduced from Andr\'e {\cite[\S1.2, p.~382]{And25}, \cite[Theorem~6.10]{Riv19}}]
Let $\nabla=d-A\,dz$ be, after an algebraic change of frame over $R$, a
subquotient of a direct sum of tensor products of Gauss--Manin connections
of smooth projective morphisms to $C^\circ$ and of their duals.  Then
$\nabla$ is a $G$-connection.
\end{citedthm}

Andr\'e \cite[\S1.2, p.~382]{And25} describes operators of geometric
origin over $K(z)$, for a number field $K$, as products of factors
of Picard--Fuchs operators, or equivalently in terms of iterated
extensions of factors of Gauss--Manin modules.  Every such operator
is a $G$-operator \cite[Theorem~6.10, p.~264]{Riv19}.
We deduce the connection statement above using a single right factor.
We use three standard properties of the Gauss--Manin connection of a
smooth projective morphism $f\colon X\to S$, where $S$ is a smooth
connected curve over $L$.
\begin{enumerate}[label=(GM\arabic*)]
\item\label{GM:def} It is the connecting homomorphism
  $H^i_{\mathrm{dR}}(X/S)\to\Omega^1_S\otimes H^i_{\mathrm{dR}}(X/S)$ of the
  exact sequence of complexes
  $0\to f^*\Omega^1_S\otimes\Omega^{\bullet-1}_{X/S}\to\Omega^\bullet_{X/L}
  \to\Omega^\bullet_{X/S}\to0$.  In particular it is compatible with
  localization on $S$, and pullback along morphisms of smooth projective
  $S$-schemes is horizontal.
\item\label{GM:kun} Cup products are horizontal.  Hence, for smooth
  projective $X,X'\to S$, the map $x\otimes x'\mapsto
  \mathrm{pr}_1^*x\cup\mathrm{pr}_2^*x'$ from
  $H^i_{\mathrm{dR}}(X/S)\otimes H^{i'}_{\mathrm{dR}}(X'/S)$ to
  $H^{i+i'}_{\mathrm{dR}}(X\times_SX'/S)$ is horizontal, and it is injective
  at the generic point of $S$, by the K\"unneth formula over a field.
\item\label{GM:pd} If $f$ has pure relative dimension $r$, the cup product
  followed by the trace map $H^{2r}_{\mathrm{dR}}(X/S)\to\cO_S$ is a
  horizontal pairing of $H^i_{\mathrm{dR}}(X/S)$ with
  $H^{2r-i}_{\mathrm{dR}}(X/S)$, perfect at the generic point of $S$
  (Poincar\'e duality).
\end{enumerate}

For \ref{GM:def} take trivial coefficients in
\cite[\S3, (3.2.0)--(3.2.5) and the next sentence, pp.~182--183]{Kat70}.
Since $\Omega^2_{S/L}=0$, the differential on the $E_1$-page is the
displayed connecting map.  The sequence is natural under restriction
and pullback.  For \ref{GM:kun}, the K\"unneth isomorphism over $L(S)$
identifies each bidegree with a direct summand
\cite[Tag~0FMB]{Stacks}.

To check horizontality in \ref{GM:kun} and \ref{GM:pd}, extend scalars
to $\C$ and analytify.  The Gauss--Manin connection commutes with
this field extension and its horizontal sections form the Betti
local system with complex coefficients
\cite[\S2, p.~17, before Proposition~2.5]{DelRev}.
Comparison respects products.  The de Rham trace on a complex fibre
is $(2\pi i)^{-r}$ times integration over the sum of its oriented
components \cite[\S1, Theorem~1.4 and pp.~9--11]{DelRev}.
This normalization is algebraic in families.  For nonempty $X$ the
image is open and closed, hence all of $S$.  Split the finite
\'etale Stein factor locally for the \'etale topology
\cite[Tags~0G8H and~03H2]{Stacks}.  On each family with geometrically
connected fibres the $r$th power of a relative hyperplane class
spans top cohomology fibrewise.  Its trace is the positive,
locally constant hyperplane degree.  Sending this frame to that
degree and summing over components gives the trace independently
of the splitting.  Transport preserves cup products and the sum
of the oriented fundamental classes even if it permutes components.
Thus both maps are horizontal, and Poincar\'e duality on the compact
oriented fibres gives perfectness.  The vanishing of the covariant
derivatives and perfectness of the pairing can be checked on complex
fibres.  For the empty family the assertions are immediate.

\begin{proof}[Deduction of the theorem from Andr\'e's statement]
Write $\eta$ for the generic point of $C^\circ$, so that the local ring at
$\eta$ is $L(C)$.  Let $M_C$ be the differential module $L(C)^n$ over
$(L(C),\partial)$ with the operator $\partial-A$, and let $M$ be $M_C$
regarded as an $L(z)$-vector space of dimension $n\delta$, with the same
operator.  By definition, $\nabla$ is a $G$-connection if and only if the
matrix of $M$ in one, or equivalently in every, $L(z)$-basis satisfies
Galochkin's condition.

\emph{Step 1: one Gauss--Manin module over $C^\circ$.}  Localization at
$\eta$ is exact, so by the hypothesis and \ref{GM:def} the module $M_C$ is
isomorphic to a subquotient of a direct sum of tensor products over $L(C)$
of modules $H_\eta$ and $H_\eta^\vee$, where $H=H^i_{\mathrm{dR}}(Y/C^\circ)$
for smooth projective morphisms $Y\to C^\circ$.  Decomposing each $Y$ into
its open and closed subschemes of pure relative dimension, \ref{GM:pd}
replaces each $H_\eta^\vee$ by a direct sum of modules of the form
$H^{i'}_{\mathrm{dR}}(Y'/C^\circ)_\eta$.  A tensor product of direct sums is
a direct sum of tensor products, and by \ref{GM:kun}, applied repeatedly, a
tensor product $\bigotimes_{k=1}^mH^{i_k}_{\mathrm{dR}}(Y_k/C^\circ)_\eta$
is a submodule of $H^{i_1+\dots+i_m}_{\mathrm{dR}}(Y_1\times_{C^\circ}\dots
\times_{C^\circ}Y_m/C^\circ)_\eta$.  Let $X$ be the disjoint union of the
fibre products that occur, with one copy of a fibre product for each
summand in which it occurs; it is smooth and projective over $C^\circ$, and
$M_C$ is isomorphic to a subquotient of
$\bigoplus_iH^i_{\mathrm{dR}}(X/C^\circ)_\eta$.

\emph{Step 2: restriction of scalars along $z$.}  The map $z\colon
C\smallsetminus\Delta\to\mathbb A^1_L$ is finite (proof of
Lemma~\ref{lem:basis}).  Let $U\subset\mathbb A^1_L$ be the complement of
the images of the finitely many ramification points of $z$ and of the
finitely many points of $C\smallsetminus(\Delta\cup C^\circ)$, and let
$C'=z^{-1}(U)$.  Then $C'$ is an affine open subset of $C^\circ$ with
generic point $\eta$, and $z\colon C'\to U$ is finite and \'etale; so
$\Omega^1_{C'/U}=0$, the differential $dz$ is a basis of
$\Omega^1_{C'/L}=z^*\Omega^1_{U/L}$, and $\partial$ is the derivation dual
to it.  Let $X'=X\times_{C^\circ}C'$, with $f'\colon X'\to C'$, and let
$g=z\circ f'\colon X'\to U$, which is smooth and projective.  The exact
sequence $f'^*\Omega^1_{C'/U}\to\Omega^1_{X'/U}\to\Omega^1_{X'/C'}\to0$
gives $\Omega^\bullet_{X'/U}=\Omega^\bullet_{X'/C'}$, and
$g^*\Omega^1_{U/L}=f'^*\Omega^1_{C'/L}$.  So the two exact sequences of
\ref{GM:def}, for $f'$ and for $g$, are the same sequence of complexes on
$X'$.  As $z$ is finite, $R^ig_*=z_*R^if'_*$, and the two connecting
homomorphisms agree: $H^i_{\mathrm{dR}}(X'/U)$ is
$z_*H^i_{\mathrm{dR}}(X'/C')$, and its Gauss--Manin connection along
$d/dz$ is the Gauss--Manin connection of $f'$ along $\partial$.  At the
generic point of $U$, where $X'\times_U\operatorname{Spec}L(z)=
X\times_{C^\circ}\operatorname{Spec}L(C)$, this says that
$\bigoplus_iH^i_{\mathrm{dR}}(X/C^\circ)_\eta$, regarded over $L(z)$ with
the operator $\nabla_\partial$, is the Gauss--Manin module
$\mathbf G=\bigoplus_iH^i_{\mathrm{dR}}(X'_{L(z)}/L(z))$ of $g$ with the
operator $\nabla_{d/dz}$.  Regarding an $L(C)$-module as an $L(z)$-module
preserves submodules and quotients, so by Step~1 the module $M$ is
isomorphic to a subquotient of $\mathbf G$.  By \ref{GM:pd}, applied to the
restriction of $g$ to each open and closed subscheme of $X'$ of pure
relative dimension, the
dual $\mathbf G^\vee$ is isomorphic to $\mathbf G$, so the dual $M^\vee$ is
also isomorphic to a subquotient of $\mathbf G$.

\emph{Step 3: Andr\'e's statement.}  By the cyclic vector lemma
\cite{Kat87} there is an operator $\Lambda\in L(z)\langle d/dz\rangle$ with
$M^\vee\cong L(z)\langle d/dz\rangle/L(z)\langle d/dz\rangle\Lambda$.  In
the basis dual to the classes of $1,d/dz,\dots,(d/dz)^{n\delta-1}$, the
matrix of the dual of this quotient is the companion matrix of $\Lambda$:
over any differential field extension of $L(z)$, a section with
coordinates $(c_0,\dots,c_{n\delta-1})$ is horizontal exactly when
$c_k=c_0^{(k)}$ for all $k$ and $\Lambda c_0=0$.  As
$M\cong(M^\vee)^\vee$, the matrix of $M$ in a suitable basis is the
companion matrix of $\Lambda$.  The module of $\Lambda$ and its
dual, $M^\vee$ and $M$, are both subquotients of the Gauss--Manin module
$\mathbf G$.  We explain how to embed $\mathbf G$ in a single
cohomological degree and how to exhibit the requisite right factor.
For the first point, let $E_0$ be
an elliptic curve over $L$ and $d$ an integer with
$H^i_{\mathrm{dR}}(X'/U)=0$ for $i>d$; the constant family
$E_0^{\,d}\times U$ carries the trivial connection and
$H^{d-i}_{\mathrm{dR}}(E_0^{\,d})\ne0$ for $0\le i\le d$, so by
\ref{GM:kun} each $H^i_{\mathrm{dR}}(X'/U)$ is, at the generic point,
isomorphic to a submodule of $H^d_{\mathrm{dR}}(X'\times_LE_0^{\,d}/U)$,
and $\mathbf G$ to a submodule of $H^d_{\mathrm{dR}}$ of the disjoint
union of $d+1$ copies of $X'\times_LE_0^{\,d}$.  For the second, write
$M^\vee\cong N_1/N_2$ with $N_2\subset N_1\subset\mathbf G$ and lift the
class of $1$ to $v\in N_1$; then $L(z)\langle d/dz\rangle v\to N_1/N_2$ is
onto, so the annihilator of $v$, generated by the Picard--Fuchs operator
$P_v$ of the class $v$, lies in $L(z)\langle d/dz\rangle\Lambda$, and
$\Lambda$ is a right factor of $P_v$.  Hence $\Lambda$ is a
$G$-operator by Andr\'e's theorem \cite[Theorem~6.10, p.~264]{Riv19}.
By the companion-system convention and the definition of Galochkin's
condition \cite[pp.~261 and 253]{Riv19}, a single $q_s\le C^s$ makes
$q_sQ^j\Gamma_j/j!$ integral for every $1\le j\le s$, where $\Gamma$ is the
companion matrix of $\Lambda$ and $Q$ a common denominator of $\Gamma$.  Independence
of the basis now gives Galochkin's condition in every $L(z)$-basis
of $M$, so $\nabla$ is a $G$-connection.
\end{proof}

The theorem is a statement at the generic point; the following lemma turns
it into the bound that Proposition~\ref{prop:TG} evaluates.

\begin{lemma}\label{lem:TGalg}
Let $\nabla=d-A\,dz$ be a $G$-connection on $R^n$ and $\mathcal R\subset R$
a finite subset.  There are generators $w_1=z,w_2,\dots,w_\mu$ of $R$ as an
$L$-algebra and a constant $C_0$ such that for every $s\ge0$ the entries of
$A_j/j!$ and the elements $\partial^jf/j!$, for $j\le s$ and
$f\in\mathcal R$, are represented by polynomials in $w_1,\dots,w_\mu$ with
coefficients in $L$, of degree at most $C_0(s+1)$, such that the tuple of
all their coefficients \textup{(}for all $j\le s$ together\textup{)} has
height $h^+$ at most $C_0(s+1)$.
\end{lemma}

\begin{proof}
\emph{Generators and the recursion.}  By Noether normalization
\cite[Tag~00OW]{Stacks} there is $y\in R$ such that $R$ is finite over
$L[y]$; as $R$ is a domain, it is then free over the principal ideal domain
$L[y]$.  Let $g_1,\dots,g_r$ be a basis and $w=(z,y,g_1,\dots,g_r)$, so
that $\mu=r+2$.  Represent $x=\sum_kp_k(y)g_k\in R$ by
$\sum_kp_k(W_2)W_{k+2}$, put $\deg x=\max(0,\max_k\deg p_k)$, and let
$\|x\|_v$ be the maximum of the absolute values $|\cdot|_v$ of the
coefficients of the $p_k$ if $v$ is finite, and their sum if $v$ is
infinite; for matrices take the maximum over the entries.  Expanding
$g_kg_l$, $\partial y$ and $\partial g_k$ in the basis $(g_k)$ gives
$d_*\ge0$ and $M_v\ge1$, with $M_v=1$ for almost all $v$, such that
$\deg xx'\le\deg x+\deg x'+d_*$, $\deg\partial x\le\deg x+2d_*$,
$\|XX'\|_v\le n^{\epsilon_v}M_v\|X\|_v\|X'\|_v$ for $n\times n$ matrices
$X,X'$ over $R$, and $\|\partial x\|_v\le M_v\|x\|_v$ if $v$ is finite,
$\|\partial x\|_v\le(\deg x+1)M_v\|x\|_v$ if $v$ is infinite; here
$\epsilon_v=1$ if $v$ is infinite and $\epsilon_v=0$ otherwise.  Hence
$\deg A_j\le c(j+1)$, and at an infinite place
$\|A_{j+1}\|_v\le(c'j+c'')\|A_j\|_v$ for constants $c',c''$, so that
$\|A_j/j!\|_v\le\|A_0\|_v(c'+c'')^j$.  At a finite place
$\|A_j/j!\|_v\le\|A_0\|_v\bigl(M_v\max(1,\|A\|_v)\bigr)^j|j!|_v^{-1}$, and
$|j!|_v^{-1}\le p^{j/(p-1)}$ if $v\mid p$.  The same bounds hold for the
$\partial^jf/j!$.  Summing over the places, it remains to find positive
integers $q_s$ with $\log q_s=O(s)$ such that, at all finite places outside
a fixed finite set, the coefficients of $q_sA_j/j!$ for $j\le s$, and those
of the $\partial^jf/j!$, are integral.

\emph{An \'etale model.}  Let $\beta_1=1,\beta_2,\dots,\beta_\delta$ be an
$L[z]$-basis of $\cO(C\smallsetminus\Delta)$, for instance the $f_k$ of
Lemma~\ref{lem:basis}, and let $Q\in L[z]$ be monic, vanishing at the zeros
of the discriminant $d_0$ of $(\beta_k)$ and at the points $z(u)$ with
$u\in C\smallsetminus(\Delta\cup C^\circ)$.  Then
$C^\circ_Q=z^{-1}(\{Q\ne0\})$ lies in $C^\circ$ and
$R\subset\cO(C^\circ_Q)=\bigoplus_kL[z,1/Q]\beta_k$.  For a suitable
nonzero integer $N'$ (one for which $\mathfrak o=\cO_L[1/N']$ contains the
coefficients of $Q$, of the elements of $\mathcal R$ and of the products
$\beta_k\beta_l$ in the basis $(\beta_k)$, and $d_0$ is a unit of
$\mathfrak o[z,1/Q]$) put $\mathfrak o=\cO_L[1/N']$,
$\mathsf A=\mathfrak o[z,1/Q]$ and $\mathsf B=\bigoplus_k\mathsf A\beta_k$.
Then $\mathsf B$ is a ring containing $\mathcal R$, free of finite rank over
$\mathsf A$, with discriminant $d_0\in\mathsf A^\times$; so its fibres over
$\mathsf A$ are finite separable algebras, and $\mathsf B$ is \'etale over
$\mathsf A$ \cite[Prop.~17.6.2]{EGA4}.  By formal \'etaleness
\cite[D\'ef.~17.1.1, D\'ef.~17.3.1]{EGA4} the ring map
$\mathsf A\to\mathsf A[[\varepsilon]]$, $z\mapsto z+\varepsilon$, lifts
uniquely to a ring map $\mathsf B\to\mathsf B[[\varepsilon]]$ that reduces
to the identity modulo $\varepsilon$, and over $L$ this lift is
$x\mapsto\sum_a(\partial^ax/a!)\varepsilon^a$.  Hence
$\partial^ax/a!\in\mathsf B$ for $x\in\mathsf B$; in particular
$\partial^a\beta_k/a!=\sum_l(\Theta_a)_{lk}\beta_l$ with
$\Theta_a\in\mathrm M_\delta(\mathsf A)$.  Let
$\operatorname{Mat}(x)\in\mathrm M_{n\delta}(L(z))$ be the matrix of
multiplication by $x\in\mathrm M_n(L(C))$ in the basis $(\beta_ke_i)$ of
$L(C)^n$ over $L(z)$; then $\nabla$ becomes $d/dz-\Gamma$ with
$\Gamma=\operatorname{Mat}(A)-\Theta_1\otimes1_n$.  Let
$u_1,\dots,u_\delta$ be the points over some $z_0$ with $Q(z_0)\ne0$, let
$Y_i$ be the formal solution of $Y'=AY$ at $u_i$ with $Y_i(u_i)=1$, and let
$\Xi$ be the matrix whose $(i,k)$ block is $\beta_k1_n$ expanded at $u_i$;
it is invertible, since $\det(\beta_k(u_i))^2=d_0(z_0)\ne0$.  Then
$\Xi^{-1}\diag(Y_1,\dots,Y_\delta)$ is a fundamental solution of
$c'=\Gamma c$, and comparing the Taylor expansions at $z_0+\varepsilon$
gives
\[
  \operatorname{Mat}(A_j/j!)=\sum_{a+b=j}(\Theta_a\otimes1_n)\,\Gamma_b/b!
  \qquad(j\ge0).
\]
The entries of $\Gamma$ lie in $L[z,1/Q]$, so some $Q^e$ is a common
denominator of $\Gamma$.  By the definition of a $G$-connection there are
positive integers $q_s$ with $\log q_s=O(s)$ such that $q_s\Gamma_b/b!$ has
entries in $\mathsf A$ for $b\le s$.  Hence
$q_s\operatorname{Mat}(A_j/j!)$ has entries in $\mathsf A$, and reading its
first block column ($\beta_1=1$) gives
$q_sA_j/j!\in\mathrm M_n(\mathsf B)$ for $j\le s$.

\emph{Descent to $R$.}  After enlarging $N'$, the $\mathfrak o[y]$-span
$\mathsf R$ of the $g_k$ is a ring containing $z$ and the $\beta_k$, so
that $\mathsf B\subset\mathsf R[1/Q]$, and the norm
$\mathrm{Nm}(Q)\in\mathfrak o[y]$, the determinant of multiplication by $Q$
on $\mathsf R$ over $\mathfrak o[y]$, has a coefficient in
$\mathfrak o^\times$.  If $x\in R$ and $Q^mx\in\mathsf R$, then
$x\in\mathsf R$.  Otherwise there are a prime $\mathfrak q$ of
$\mathfrak o$ with uniformizer $\varpi$ and an $a\ge1$ such that
$x_0=\varpi^ax$ has $\mathfrak q$-integral coefficients, not all divisible
by $\varpi$, while $Q^mx_0\equiv0\bmod\mathfrak q$; this is impossible,
since multiplication by $Q$ on the free $(\mathfrak o/\mathfrak q)[y]$-module
$\mathsf R/\mathfrak q\mathsf R$ has determinant
$\mathrm{Nm}(Q)\not\equiv0\bmod\mathfrak q$.  Applied to the $q_sA_j/j!$
and to the $\partial^jf/j!\in\mathsf B\cap R$, this gives the required
integrality at every finite place not dividing $N'$.
\end{proof}

\begin{proposition}\label{prop:TG}
In the situation of Lemma~\ref{lem:TGalg}, with $\mathcal R=\{f_1,\dots,
f_\delta\}$ and $C^\circ\subset C\smallsetminus\Delta$, let $S'$ be the
union of $S$, of $C\smallsetminus C^\circ$, and of the finitely many points
$u$ at which, for some $k$, all coefficients of a fixed nonzero polynomial
$\sum_ib_{k,i}(z)W^i\in L[z][W]$ vanishing at $W=w_k$ vanish at $z(u)$.
Then \ref{H:TG} holds with $S'$ in place of $S$.
\end{proposition}

\begin{proof}
For $u\notin S'$ the polynomial $\sum_ib_{k,i}(z(u))W^i$ is nonzero and has
$w_k(u)$ as a root, so $h(w_k(u))\le C(1+h(z(u)))$ by the bound for the
height of a root in terms of the coefficients \cite[Lemma~3.8(3) and Remarks~3.9--3.10]{BSS}.
By \eqref{eq:Taylor} and Lemma~\ref{lem:TGalg}, the entries of
$T_0(u),\dots,T_s(u)$ and the numbers $f_k^{[j]}(u)$, $j\le s$, are the
values at $(w_1(u),\dots,w_\mu(u))$ of polynomials of degree at most
$\Lambda=C_0(s+1)$ whose coefficients form a tuple of height at most
$C_0(s+1)$.  At each place, the absolute value of such a value is at most
the number of monomials, $(\Lambda+1)^\mu$, times the largest coefficient,
times $\max(1,\max_k|w_k(u)|)^{\Lambda}$; the factor $(\Lambda+1)^\mu$
occurs only at archimedean places.  Summing over the places,
\[
  h^+\bigl(T_0(u),\dots,T_s(u)\bigr)\le C_0(s+1)+\mu\log(\Lambda+1)
  +\Lambda\sum_kh(w_k(u))\le C_1(s+1)\bigl(1+h(z(u))\bigr)
\]
for a suitable $C_1$, and likewise for the tuples
$(f_k^{[0]}(u),\dots,f_k^{[s]}(u))$.
\end{proof}

\subsection{Two estimates}

\begin{lemma}[Products of Taylor matrices]\label{lem:rowheight}
Assume \ref{H:TG}.  Let $u\in C(\Qbar)\smallsetminus S$, $D\ge1$ and
$j\ge0$, and let $\Pi$ be a product of at most $D$ matrices
$T_{i_1}(u),\dots,T_{i_D}(u)$ \textup{(}some of them may be $T_0=1$\textup{)}
with $i_1+\dots+i_D=j$.  Then, at every place $w$ of a number field
containing the entries,
\[
  \log^+\|\Pi\|_w\le D\log n\cdot\epsilon_w+\min(D,j)\,H_w(1)
  +\sum_{\rho\ge1,\ 2^{\rho-1}<j}\min\Bigl(D,\frac{2j}{2^\rho}\Bigr)
  H_w(2^\rho),
\]
where $\epsilon_w=1$ if $w$ is archimedean and $0$ otherwise, $\|\cdot\|_w$
is the maximum of the absolute values of the entries, and
$H_w(l)=\max_{i\le l}\log^+\|T_i(u)\|_w$.  Summed over the places, the
right-hand side is at most $C(j+1)(1+\log(D+1))(1+h(z(u)))+D\log n$, with
$C$ depending only on $C_1$.
\end{lemma}

\begin{proof}
At most $\min(D,j)$ of the indices $i_r$ equal $1$, and each such factor
has $\log^+\|T_1(u)\|_w\le H_w(1)$.  For $\rho\ge1$, at most
$\min(D,j/2^{\rho-1})$ of the indices $i_r$ lie in $(2^{\rho-1},2^\rho]$,
there are none unless $2^{\rho-1}<j$, and each such factor has
$\log^+\|T_{i_r}\|_w\le H_w(2^\rho)$; factors with $i_r=0$ are $1$, and
every index $i_r\ge2$ lies in one of these intervals.  A product of $D$
matrices of size $n$ costs at most $D\log n$ at an archimedean place and
nothing at a finite place.  This gives the first bound.  The normalized sum
of $H_w(l)$ over the places is $h^+(T_0(u),\dots,T_l(u))$, which is at most
$C_1(l+1)(1+h(z(u)))$ by \eqref{eq:TG}; in particular the term
$\min(D,j)\,H_w(1)$ contributes at most
$2C_1\min(D,j)(1+h(z(u)))\le2C_1j(1+h(z(u)))$.  Since
$\min(D,2j/2^\rho)(2^\rho+1)
\le 2\min(D2^\rho,2j)$, it remains to bound
$\sum_{\rho:\,2^{\rho-1}<j}\min(D2^\rho,2j)$.  The terms with $D2^\rho<2j$
form a geometric series bounded by $4j$, and there are at most
$\log_2(4D)+1$ further values of $\rho$ with $2^{\rho-1}<j\le D2^{\rho-1}$,
each contributing at most $2j$.  The sum is therefore
$O(j(1+\log(D+1)))$, and together with the contribution of
$\min(D,j)\,H_w(1)$ this gives the second bound.  The argument bounds
$\sum_r\log^+\|T_{i_r}(u)\|_w$ by the same right-hand side without the term
$D\log n\cdot\epsilon_w$, so both bounds also hold for every product of
entries of $T_{i_1}(u),\dots,T_{i_D}(u)$, one entry from each factor.
\end{proof}

\begin{lemma}[A $p$-adic Schwarz lemma for determinants]\label{lem:schwarz}
Let $0<r_0<R_0$, $z_*\in\Cp$ and $H\in\mathbb R$.  Let $q_1,\dots,q_R$ be
power series in $w-z_*$ converging on $D(z_*,R_0)$ whose coefficients
satisfy $|a_{\mu,l}|_p\le e^HR_0^{-l}$.  Let
$\zeta_1,\dots,\zeta_R\in D(z_*,r_0)$, not necessarily distinct, and
$j_1,\dots,j_R\ge0$.  Then
\[
  \log\Bigl|\det\bigl(q_\mu^{[j_\nu]}(\zeta_\nu)\bigr)_{\nu,\mu}\Bigr|_p
  \le RH-\frac{R(R-1)}2\log\frac{R_0}{r_0}
  +\log^+\frac1{r_0}\sum_{\nu=1}^Rj_\nu ,
\]
where $q^{[j]}(\zeta)$ is the coefficient of $(w-\zeta)^j$ in the expansion
of $q$ at $\zeta$.
\end{lemma}

\begin{proof}
Write $q_\mu=\sum_la_{\mu,l}(w-z_*)^l$.  The coefficient of $(w-\zeta)^j$ in
$(w-z_*)^l$ is $\binom lj(\zeta-z_*)^{l-j}$ for $l\ge j$ and $0$ otherwise;
its absolute value is at most $r_0^{\,l-j}$.  By multilinearity in the
columns, the determinant is the sum, over sequences $(l_1,\dots,l_R)$, of
$\prod_\mu a_{\mu,l_\mu}$ times the determinant of the matrix with entries
$\binom{l_\mu}{j_\nu}(\zeta_\nu-z_*)^{l_\mu-j_\nu}$; the terms in which two
$l_\mu$ coincide vanish, so $\sum_\mu l_\mu\ge R(R-1)/2$ in every remaining
term.  By the ultrametric inequality each remaining term has absolute value
at most
$e^{RH}R_0^{-\sum l_\mu}r_0^{\sum l_\mu-\sum j_\nu}
\le e^{RH}(r_0/R_0)^{R(R-1)/2}\max(1,r_0^{-1})^{\sum j_\nu}$, and the sum
converges, which gives the claim.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:interp}}
\label{subsec:proofinterp}

Throughout, $k=\Qbar$, and constants $C,c,C_2,C_3,\dots$ depend only on the
data of \ref{H:mon}--\ref{H:sample} other than $X$; a constant written
$C_{X,D}$ may depend also on $X$, on $D$ and on the choices made for them,
but never on the integers $m$, $N$ and $j$ introduced below.  Fix
$X\in\mathcal X$ and the sample $(P_i,y_i)_{i\le M}$.

\smallskip\noindent\emph{Step 1: nodes and the observation space.}  For
$\rho\in\Gal(k/L)$ the pair $(\rho P_i,y_i^\rho)$ is again a point of
$C(k)\smallsetminus S$ with a rational map $Z\dashrightarrow G$, because
$Z$, $G$ and $S$ are defined over $L$.  We call these pairs the
\emph{conjugate pairs}; there are at most $M\,c_2X$ of them.  A
\emph{node} is a point $u\in C(k)$ that is the first entry of a conjugate
pair; let $\cU$ be the set of nodes.  For $D\ge1$ let $R_D$ be the space of
restrictions to $Z$ of polynomials of degree at most $D$ on $\mathbb
A^{n_Z}$, let $V_D$ be the space of restrictions to $G$ of polynomials of
degree at most $D$ in the matrix entries, and let
$E_D=R_D\otimes_kV_D\subset k[Z\times G]$.  The group $G(k)$ acts on $E_D$
by $(\gamma\cdot f)(x,g)=f(x,\gamma^{-1}g)$.  By the Hilbert functions of
$Z$ and of the closure of $G$ in $\mathrm M_n$,
\begin{equation}\label{eq:dimE}
  \dim E_D\ge c\,D^{t+b}\qquad(D\ge1).
\end{equation}
For a conjugate pair $(u,y)$ the restriction $f\mapsto f(x,y(x))$ maps
$E_D$ into $Q_y^{-D}k[Z]_{\le D(1+\delta_0)}$, where $Q_y$ is the common
denominator of $y$; so its rank is at most $C_2D^t$.  Let $H_u\subset E_D$
be the subspace of the elements annihilated by all these restrictions, over
all pairs with first entry $u$, and for a subspace $W\subset E_D$ put
\[
  \rho_u(W)=\dim W-\dim(W\cap H_u),\qquad B(W)=\sum_{u\in\cU}\rho_u(W).
\]
Then $\rho_u(W)$ is the dimension of the image of $W$ in $E_D/H_u$, so $B$
is monotone, and
\begin{equation}\label{eq:BE}
  B(E_D)\le C_2c_2\,MXD^t .
\end{equation}

\smallskip\noindent\emph{Step 2: the minimizing subspace.}  Among the nonzero
$G(k)$-invariant subspaces $W\subset E_D$ choose one minimizing
$\theta(W)=B(W)/\dim W$, and among those the largest.

\begin{lemma}\label{lem:minimizer}
The largest minimizer $W$ exists, is unique and is defined over $L$.  Its
ratio $\theta=\theta(W)$ satisfies
\begin{equation}\label{eq:theta}
  0<\theta\le\frac{C_2c_2\,MXD^t}{c\,D^{t+b}},\qquad
  B(W')\ge\theta\dim W'\ \text{ for every invariant } 0\ne W'\subset W .
\end{equation}
Moreover $\rho_u(W)>0$ for every node $u$, and for every $i$ the
$\Cp$-linear form $\psi_i(f)=f(\alpha,Y(P_i))$ on $W\otimes_k\Cp$ is
nonzero and vanishes on $(W\cap H_{P_i})\otimes_k\Cp$.
\end{lemma}

\begin{proof}
The ratio takes finitely many values, so minimizers exist.  Since
$\rho_u(W)$ is the dimension of the image of $W$ in $E_D/H_u$, we have
$\rho_u(W_1+W_2)+\rho_u(W_1\cap W_2)\le\rho_u(W_1)+\rho_u(W_2)$; summing,
$B$ is submodular while $\dim$ is modular.  If $W_1,W_2$ are minimizers
with ratio $\theta$, then $B(W_1\cap W_2)\ge\theta\dim(W_1\cap W_2)$
(the intersection is $G(k)$-invariant, so this holds by minimality, or
trivially if the intersection is $0$), hence
$B(W_1+W_2)\le\theta\dim(W_1+W_2)$ and $W_1+W_2$ is a minimizer.  The sum
of all minimizers is therefore the unique largest one.  An element of
$\Gal(k/L)$ permutes the conjugate pairs and the nodes, maps $H_u$ to
$H_{\rho u}$ and preserves $G(k)$-invariance, so it maps $W$ to a
minimizer of the same dimension, that is to $W$; hence $W$ is defined over
$L$.  The upper bound in \eqref{eq:theta} is $\theta\le\theta(E_D)$ with
\eqref{eq:dimE} and \eqref{eq:BE}, and the inequality for $W'$ is
minimality.

Suppose that $W\subset H_u$ for some node $u$, and let $(u,y)$ be a
conjugate pair, with $y$ defined on the open set $U_y\subset Z$.  Every
$f\in W$ satisfies $f(x,y(x))=0$, and so does $\gamma\cdot f$ for
$\gamma\in G(k)$, that is, $f(x,\gamma^{-1}y(x))=0$.  As $(x,\gamma)$ runs
over $U_y(k)\times G(k)$ the point $(x,\gamma^{-1}y(x))$ runs over
$U_y(k)\times G(k)$, which is dense in $Z\times G$; so $f=0$ and $W=0$, a
contradiction.  Hence $\rho_u(W)>0$ for every node, and $\theta>0$.

Finally suppose that $\psi_i$ vanishes on $W$.  Since $Y(P_i)=y_i(\alpha)$
and $W$ is invariant, $f(\alpha,\gamma^{-1}y_i(\alpha))=(\gamma\cdot
f)(\alpha,Y(P_i))=0$ for all $\gamma\in G(k)$ and all $f\in W$; as $G(k)$
is dense in $G$, the function $f(\alpha,\cdot)$ vanishes on $G(\Cp)$.  Write
$f=\sum_\kappa r_\kappa\otimes v_\kappa$ with $r_\kappa\in R_D$ and
$v_\kappa\in V_D$ linearly independent over $k$, hence over $\Cp$.  Then
$r_\kappa(\alpha)=0$ for all $\kappa$, so $r_\kappa=0$ because $\alpha$
lies in no proper subvariety of $Z$ defined over $k$, and $f=0$.  Thus
$\psi_i\ne0$ on $W$.  If $f\in H_{P_i}$ then $f(x,y_i(x))=0$ identically,
and evaluating at $x=\alpha$ gives $\psi_i(f)=0$.
\end{proof}

\noindent
The genericity of $\alpha$ is used only in the last paragraph of this
proof, for the nonvanishing of the forms $\psi_i$; the other assertions of
the lemma are purely algebraic, and nothing else in the proof of
Theorem~\ref{thm:interp} uses it (Remark~\ref{rem:generic}).  We fix $D$
and $W$, and put $w=\dim W$.

\smallskip\noindent\emph{Step 3: the modified bundle.}  For $f$ in
$W\otimes_kk(C)$, regarded as a function of $(z;x,g)$, put
\[
  \nabla f=\frac{\partial f}{\partial z}
  +\frac{d}{d\varepsilon}\Big|_{\varepsilon=0}
  f\bigl(z;x,(1+\varepsilon A(z))g\bigr).
\]
The second term is the derivative of the left translation action of
$\Lie(G)$, which preserves $W$; so $\nabla$ is a connection on the trivial
bundle $\cO_C\otimes_kW$ over $C_k$, regular outside $S$.  If $\Phi$ is a
local solution of \eqref{eq:conn}, then $\nabla f=0$ for
$f(z;x,g)=h(x,\Phi(z)^{-1}g)$ with $h\in W$ constant, since
$(\Phi^{-1})'=-\Phi^{-1}A$.  Hence, near a node $u$ and with $v=z-z(u)$,
the map $F\mapsto h$, $h(v)(x,g)=F(v)(x,Y_u(v)g)$, is an isomorphism
$W\otimes_k\widehat{\cO}_{C,u}\cong W[[v]]$ which transforms $\nabla$ into
$d/dv$; we call it the horizontal trivialization at $u$.  It maps
$W'\otimes\widehat{\cO}_{C,u}$ onto $W'[[v]]$ for every invariant subspace
$W'$.

For $m\ge1$ let $\cE_m\subset\cO_C\otimes_kW$ be the subsheaf equal to
$\cO_C\otimes W$ outside $\cU$ and, at each node $u$, corresponding in the
horizontal trivialization to
\[
  (W\cap H_u)[[v]]+v^mW[[v]] .
\]
It is locally free of rank $w$, and its colength at $u$ is $m\rho_u(W)$,
so $\deg\cE_m=-mB(W)$ and the slope of $\cE_m$ is $\mu(\cE_m)=-m\theta$.
Since $v\,\frac{d}{dv}(h_0+v^mh_1)=vh_0'+mv^mh_1+v^{m+1}h_1'$, the
connection satisfies $\nabla\cE_m\subset\cE_m\otimes\Omega^1_C(D_0)$,
where $D_0$ is the sum of the nodes and of the divisor of poles of $A\,dz$;
$D_0$ does not depend on $m$.

\smallskip\noindent\emph{Step 4: Harder--Narasimhan and surjectivity.}  Let
$0=\cF_0\subset\cF_1\subset\dots\subset\cF_r=\cE_m$ be the
Harder--Narasimhan filtration \cite{HN75}, with slopes
$\mu_1>\dots>\mu_r$ of the semistable quotients, and put
$\kappa=\max(0,2g_C-2+\deg D_0)$.

\begin{lemma}\label{lem:HN}
$\mu_i-\mu_{i+1}\le\kappa$ for $1\le i<r$.  Consequently
$\mu_{\min}(\cE_m)\ge-m\theta-(w-1)\kappa$.
\end{lemma}

\begin{proof}
Suppose $\mu_i-\mu_{i+1}>\kappa$ and put $\cF=\cF_i$.  The composite
$\cF\to\cE_m\otimes\Omega^1_C(D_0)\to(\cE_m/\cF)\otimes\Omega^1_C(D_0)$
induced by $\nabla$ is $\cO_C$-linear.  Its source has minimal slope
$\mu_i$ and its target has maximal slope $\mu_{i+1}+\deg\Omega^1_C(D_0)<
\mu_i$, so it vanishes, and $\cF$ is stable under $\nabla$.  Its generic
fibre is a differential submodule of $W\otimes_kk(C)$.  We show that it
equals $W'\otimes_kk(C)$ for a $G(k)$-invariant subspace $W'\subset W$.
Base change to $\C$ along the fixed embedding, choose a point $z_0\in
C(k)$ outside $S$ and outside the nodes, and a solution $\Phi$ of
\eqref{eq:conn} near $z_0$ with $\Phi(z_0)=1$; then $\Phi$ takes values in
$G(\C)$.  Near $z_0$ the horizontal sections of $\cO\otimes W_\C$ are the
functions $z\mapsto\Phi(z)\cdot h$, $h\in W_\C$, for the action of $G$ on
$W$, and those of $\cF$ are the $\Phi\cdot h$ with $h$ in the fibre
$S_0\subset W_\C$ of $\cF$ at $z_0$.  Analytic continuation along a loop
in $(C\smallsetminus(S\cup\cU))(\C)$ replaces $\Phi$ by $\Phi\gamma$ with
$\gamma$ in the monodromy group, which is the same group as on
$C\smallsetminus S$ because the connection is regular at the nodes; it maps
horizontal sections of $\cF$ to horizontal sections of $\cF$, so
$\gamma S_0=S_0$.  By \ref{H:mon} the subspace $S_0$ is stable under
$G(\C)$, so the fibre $\Phi(z)S_0$ of $\cF$ at every $z$ near $z_0$ is
$S_0$.  Hence the generic fibre $V\subset W\otimes_kk(C)$ of $\cF$ satisfies
$V\otimes_{k(C)}\C(C)=S_0\otimes_\C\C(C)$.  Fix a $k$-basis of $W$.  The
reduced row-echelon basis of $V$ has entries in $k(C)$, and it is also the
reduced row-echelon basis of $S_0\otimes_\C\C(C)$, whose entries lie in
$\C$; so its entries lie in $k(C)\cap\C=k$, because $C$ is geometrically
integral.  Thus $V=W'\otimes_kk(C)$ for a subspace $W'\subset W$, and
$W'\otimes_k\C=S_0$ is $G(\C)$-stable, so $W'$ is invariant under $G(k)$.

The subsheaf $\cF$ is saturated in $\cE_m$, so $\cF=\cE_m\cap
(\cO_C\otimes W')$.  In the horizontal trivialization at a node,
\[
  \bigl((W\cap H_u)[[v]]+v^mW[[v]]\bigr)\cap W'[[v]]
  =(W'\cap H_u)[[v]]+v^mW'[[v]],
\]
as one sees coefficient by coefficient; so $\deg\cF=-mB(W')$ and, by
\eqref{eq:theta},
\[
  \mu(\cF)=-mB(W')/\dim W'\le-m\theta=\mu(\cE_m).
\]
But a
proper nonzero piece of the Harder--Narasimhan filtration has slope
strictly larger than $\mu(\cE_m)$.  This contradiction proves the first
claim.  The second follows since $\mu_1\ge\mu(\cE_m)$ and there are at
most $w-1$ gaps.
\end{proof}

Put $N=\lceil2m\theta\rceil$.  Since the nodes avoid $\Delta$, twisting by
$N\Delta$ does not change $\cE_m$ at the nodes, and
$\mu_{\min}(\cE_m(N\Delta))\ge-m\theta-(w-1)\kappa+N\deg\Delta\ge
m\theta-(w-1)\kappa$, which exceeds $2g_C-2$ for $m\ge m_0$, where $m_0$
depends on $X$, $D$, the sample and $W$ only.  Then
$H^1(C,\cE_m(N\Delta))=0$, and the exact sequence of the modification shows
that
\begin{equation}\label{eq:surj}
  H^0(C,\cO_C(N\Delta))\otimes_kW\longrightarrow
  \bigoplus_{u\in\cU}\ \bigoplus_{j=0}^{m-1}W/(W\cap H_u)
\end{equation}
is surjective, where the component $(u,j)$ of the image of $F$ is the
class of the coefficient of $v^j$ in the horizontal trivialization of $F$
at $u$.  The target has dimension $\nu_m:=mB(W)$.  From now on $m\ge m_0$.

\smallskip\noindent\emph{Step 5: the interpolation matrix.}  For each node
$u$ choose a basis $\Lambda_u$ of the dual of $W/(W\cap H_u)$ defined over
$L(u)$; the subspace $H_u$ is defined over $L(u)$, because
$\Gal(k/L(u))$ permutes the pairs with first entry $u$.  Choose the
$\Lambda_u$ compatibly along $\Gal(k/L)$-orbits, and fix an $L$-basis
$(\omega_l)$ of $W$.  By Lemma~\ref{lem:basis} the elements $F=f_kz^\nu
\otimes\omega_l$ form a basis of the source of \eqref{eq:surj}
(enlarging $m_0$ so that $N=\lceil2m\theta\rceil\ge\max_k(-a_k)$, which is
possible since $\theta>0$); they are the columns.  The rows are indexed by triples $(u,j,\lambda)$ with
$u\in\cU$, $0\le j<m$, $\lambda\in\Lambda_u$, and the entry at the column
$F$ is
\[
  \lambda\Bigl(\bigl[\,(f_kz^\nu)(v)\;\omega_l\bigl(x,Y_u(v)g\bigr)\bigr]_j\Bigr),
\]
where $[\ ]_j$ is the coefficient of $v^j=(z-z(u))^j$.  The entries of the
row $(u,j,\lambda)$ lie in $L(u)$, and $\rho\in\Gal(k/L)$ maps it to the
row $(\rho u,j,\rho\lambda)$, because $A$, $z$, the $f_k$ and the
$\omega_l$ are defined over $L$.

\begin{lemma}\label{lem:rows}
Every row satisfies
\[
  h^+(\text{row }(u,j,\lambda))\le C_3\bigl(N+(j+1)(1+\log(D+1))\bigr)
  \bigl(1+h(z(u))\bigr)+C_{X,D}.
\]
\end{lemma}

\begin{proof}
Expand $\omega_l(x,Y_u(v)g)$ in monomials of degree at most $D$ in the
entries of $Y_u(v)g$.  The coefficient of $v^{j_2}$ is a sum of at most
$n^D\binom{j_2+D}{D}\le n^D2^{j_2+D}$ terms, each a product of at most $D$
entries of matrices $T_i(u)$ with indices summing to $j_2$, times fixed
data of $\omega_l$; Lemma~\ref{lem:rowheight} bounds the heights of these
products uniformly in the terms, so the coefficient has height at most
$C(j_2+1)(1+\log(D+1))(1+h(z(u)))+C_{X,D}$.  The coefficient of $v^{j_1}$
in $f_kz^\nu$ is $\sum_{i\le j_1}f_k^{[i]}(u)\binom{\nu}{j_1-i}
z(u)^{\nu-j_1+i}$, of height at most
$C_1(j+1)(1+h(z(u)))+N(\log2+h(z(u)))+\log(j+1)$ by \ref{H:TG}, since
$\nu\le N$.  The entry is a sum of $j+1$ products of the two, followed by
the fixed functional $\lambda$; this costs $\log(j+1)+C_{X,D}$.
Here $\lambda$ is applied through a fixed linear functional, defined over
$L(u)$, on the polynomials of degree at most $D$ in $x$ and the matrix
entries, namely restriction to $Z\times G$ followed by an extension to
$E_D$ of $W\to W/(W\cap H_u)\xrightarrow{\ \lambda\ }\Qbar$; its values on
monomials are fixed data.
\end{proof}

Let $H_m$ be the sum of the heights of all $\nu_m$ rows.  Since
$h(z(u))=h(z(P_i))\le c_3\log X$ for every node, Lemma~\ref{lem:rows}
gives
\begin{equation}\label{eq:Hm}
  H_m\le C_3B(W)(1+c_3\log X)\Bigl(mN+\frac{m(m+1)}2(1+\log(D+1))\Bigr)
  +mC_{X,D}.
\end{equation}

\smallskip\noindent\emph{Step 6: the determinant.}  By the surjectivity of
\eqref{eq:surj} the interpolation matrix has rank $\nu_m$; choose
$\nu_m$ columns giving a nonzero minor $\mathfrak d_m$.  The Galois group
$\Gal(k/L)$ permutes the rows and fixes the columns, so
$\mathfrak d_m^2\in L^\times$.  At every place the determinant is bounded
by $\nu_m!$ (archimedean places only) times the product of the row norms,
so $h(\mathfrak d_m)\le H_m+\nu_m\log\nu_m$, and \eqref{eq:liouville}
applied to $\mathfrak d_m^2$ gives
\begin{equation}\label{eq:lower}
  -\log|\mathfrak d_m|_p\le[L:\Q]\,\bigl(H_m+\nu_m\log\nu_m\bigr).
\end{equation}
The rows form full $\Gal(k/L)$-orbits.  For a row $\varrho$ with entries
in $L'=L(u)$, the sum of $\log^+\|\rho\varrho\|_p$ over the embeddings
$\rho\colon L'\to\Qbar$ over $L$ equals
$\sum_{w\mid v_0}[L'_w:L_{v_0}]\log^+\|\varrho\|_w$, which is at most
$([L':\Q]/d_{v_0})\,h^+(\varrho)$; hence
\begin{equation}\label{eq:orbitsum}
  \sum_{\text{rows}}\log^+\|\varrho\|_p\le[L:\Q]\,H_m .
\end{equation}

\smallskip\noindent\emph{Step 7: analytic rows and the conclusion.}  For
each $i$, write $\psi_i=\sum_{\lambda\in\Lambda_{P_i}}a_{i,\lambda}\lambda$
on $W/(W\cap H_{P_i})\otimes\Cp$ (Lemma~\ref{lem:minimizer}) and choose
$\lambda_i$ with $a_{i,\lambda_i}\ne0$.  For each $j<m$ replace the row
$(P_i,j,\lambda_i)$ by $\sum_\lambda a_{i,\lambda}\cdot$(row
$(P_i,j,\lambda)$).  The minor is multiplied by $\prod_ia_{i,\lambda_i}^m$,
whose logarithmic absolute value is $mC_{X,D}$; the points $P_i$ are
distinct nodes, so the replaced rows lie in different blocks.  (This is
where the distinctness of the $P_i$ is used: it gives one form $\psi_i$
at each node that carries a sample point.)  Near $P_i$
we have $Y(z)=Y_{P_i}(z)Y(P_i)$ on $\cD$, so the new row $(P_i,j)$ has, at
the column $F$, the coefficient of $(z-z(P_i))^j$ in the expansion at
$P_i$ of the analytic function
\[
  \Psi_F(z)=F(z)\bigl(\alpha,Y(z)\bigr)=f_k(z)\,z^\nu\,\omega_l\bigl(\alpha,
  Y(z)\bigr)
\]
on $D(z_*,R_0)$.  By \ref{H:disc}, with $R_0\in|\Cp^\times|$, the
coefficients of $\Psi_F$ in
$w-z_*$ satisfy the hypothesis of Lemma~\ref{lem:schwarz} with
$H=C_4N+C_{X,D}$, where $C_4=\log\max(1,|z_*|_p,R_0)$.  Expand the new
minor along the $Mm$ new rows.  By the ultrametric inequality its absolute
value is at most the maximum over the column sets $T$ of the product of the
minor of the new rows on $T$, bounded by Lemma~\ref{lem:schwarz} with
$R=Mm$ and $\sum j_\nu=Mm(m-1)/2$, and the minor of the remaining rows on
the complement of $T$, bounded by the product of their row norms and hence
by \eqref{eq:orbitsum}.  Therefore
\begin{multline*}
  \log|\mathfrak d_m|_p\le-\frac{Mm(Mm-1)}2\log\frac{R_0}{r_0}
  +Mm(C_4N+C_{X,D})\\
  +\frac{Mm(m-1)}2\log^+\frac1{r_0}+[L:\Q]H_m+mC_{X,D}.
\end{multline*}
Combine with \eqref{eq:lower} and \eqref{eq:Hm}, divide by $m^2$, and let
$m\to\infty$ with $X$, $D$ and $W$ fixed; then $N/m\to2\theta$ and
$\nu_m\log\nu_m=o(m^2)$.  With $c'=\frac12\log(R_0/r_0)>0$ we obtain
\begin{equation}\label{eq:final}
  c'M^2\le C_5\Bigl(M(1+\theta)+B(W)(1+\log X)\bigl(1+\theta+\log(D+1)\bigr)
  \Bigr).
\end{equation}

Now suppose that $3t<b$, and choose $\eta>3/b$ with $\eta t<1$.  Take
$D=\lceil X^\eta\rceil$.  By \eqref{eq:theta} and \ref{H:sample}(a),
$\theta\le C_6X^3D^{-b}\le C_6X^{3-\eta b}$, so $\theta\le1$ for $X$ large.
By monotonicity and \eqref{eq:BE}, $B(W)\le B(E_D)\le C_2c_2MXD^t$.
Inserting both in \eqref{eq:final} and dividing by $M$,
\[
  c'M\le C_7\bigl(1+XD^t(\log X)^2\bigr)\le C_8X^{1+\eta t}(\log X)^2
\]
for $X\in\mathcal X$ large.  Since $M\ge c_0X^2/\log X$, this gives
$X^{1-\eta t}\le C_9(\log X)^3$, which is false for large $X$ because
$\eta t<1$.  Hence $3t\ge b$.  \qed

\smallskip
The proof shows where the constant comes from: the bound on $\theta$
requires $D^b$ to exceed the number $MX\asymp X^3$ of conjugate pairs, and
the final comparison requires $D^t$ to stay below $M/X\asymp X$.  Such a
$D$ exists exactly when $b>3t$.

\begin{remark}\label{rem:generic}
Genericity of $\alpha$ enters the proof only through the nonvanishing of
the forms $\psi_i$ in Lemma~\ref{lem:minimizer}.  It can always be
arranged.  Suppose that \ref{H:mon}--\ref{H:sample} hold except that
$\alpha\in Z(\Cp)$ is an arbitrary point at which the common denominators
of all the $y_i$ are nonzero.  Let $Z'$ be the Zariski closure of $\alpha$
over $\Qbar$.  It is geometrically integral, of dimension
$\trdeg_{\Qbar}\Qbar(\alpha)$, and defined over a finite extension $L'$ of
$L$; the point $\alpha$ lies in no proper closed subvariety of $Z'$
defined over $\Qbar$; and the restrictions of the $y_i$ to $Z'$, with $L$
replaced by $L'$ and $L_i$ by $L_iL'$, satisfy \ref{H:sample} with the
same constants.  Theorem~\ref{thm:interp} then gives
$3\trdeg_{\Qbar}\Qbar(\alpha)\ge b$.
\end{remark}

\section{\texorpdfstring{Proof of Theorem~\ref{thm:main}}{Proof of Theorem 1}}
\label{sec:thm1}

Throughout this section $N\in\{3,4\}$ and $p$ is a prime with
$p\equiv-1\pmod N$; thus $p\ne3$ if $N=3$ and $p\ne2$ if $N=4$.  Put
\[
  q=\frac N{N-2},\qquad a=\frac1N,\qquad\beta=1-2a=\frac1q,
\]
so that $(q,a,\beta)=(3,\frac13,\frac13)$ for $N=3$ and
$(2,\frac14,\frac12)$ for $N=4$.  Let $K=\Q(\zeta)\subset\Qbar$ with
$\zeta=\zeta_N$, and $\cO=\Z[\zeta]$, the ring of integers of $K$; it is a
principal ideal domain with $|\cO^\times|\le6$.  The prime $p$ is inert in
$K$, so $\Qbar\subset\Qpbar$ embeds $K$ in the unramified quadratic
extension $\Q_{p^2}$ of $\Q_p$.  For $c\in K$ we write $\bar c$ for its
complex conjugate and put $\mathsf D(c)=\diag(c,\bar c)$, viewed in
$\mathrm M_2(\Q_{p^2})$.

\subsection{The curve and the number \texorpdfstring{$\xi$}{xi}}
\label{subsec:xi}

Let $E$ be the smooth projective model over $\Q$ of the affine curve
$y^q=1-x^N$, with origin $O=(0,1)$: for $N=3$ the Fermat cubic
$x^3+y^3=1$, for $N=4$ the curve $y^2=1-x^4$.  Near the points at infinity
put $t=1/x$; since $N/q=N-2$, the equation becomes $(yt^{N-2})^q=t^N-1$, and
there are $q$ points at infinity, at which
\begin{equation}\label{e5:infty}
  y=\delta\,t^{-(N-2)}(1-t^N)^{1/q},\qquad\delta^q=-1 .
\end{equation}
The curve has genus one.  Since $p\nmid Nq$, the two affine charts are
smooth over $\Z_p$ and glue to a smooth proper model $\cE$ of $E$ over
$\Z_p$; we write $\widetilde E$ for its special fibre over $\Fp$.  The
automorphism $\rho(x,y)=(\zeta x,y)$ is defined over $\cO$, fixes $O$, and
gives an embedding $\cO\to\End(E_K)$ with $\zeta\mapsto\rho$; the curve $E$
has $j$-invariant $0$ for $N=3$ and $1728$ for $N=4$, and $\End(E_{\Qbar})
=\cO$.

\begin{lemma}\label{lem:omegaeta}
The differentials
\[
  \omega=\frac{dx}{y^{q-1}},\qquad \eta=\frac{x^{N-2}\,dx}{y}
\]
are defined over $\Q$, $\omega$ is regular, $\eta$ is of the second kind,
and their classes form a basis of $H^1_{\mathrm{dR}}(E/\Q)$.  Moreover
$\rho^*\omega=\zeta\omega$ and $\rho^*\eta=\zeta^{-1}\eta$, and $\omega$ is
a global section of $\Omega^1_{\cE/\Z_p}$.
\end{lemma}

\begin{proof}
Where $y=0$ the function $y$ is a local parameter and $q\,y^{q-1}dy=
-Nx^{N-1}dx$, so $\omega=-(q/N)x^{1-N}dy$ and $\eta=-(q/N)x^{-1}y^{q-2}dy$
are regular there; they are regular elsewhere on the affine curve.  At a
point at infinity, \eqref{e5:infty} and $dx=-t^{-2}dt$ give, since
$(N-2)(q-1)=2$,
\[
  \omega=-\delta^{1-q}\bigl(1+O(t^N)\bigr)dt,\qquad
  \eta=-\delta^{-1}t^{-2}\bigl(1+O(t^N)\bigr)dt .
\]
So $\omega$ is regular and $\eta$ has double poles with zero residues
($N\ge3$).  The same formulas over $\Z_p$ show that $\omega$ is a section of
$\Omega^1_{\cE/\Z_p}$.  If $\eta-c\,\omega=df$ for a constant $c$ and a
rational function $f$, then $f$ has principal part $\delta^{-1}t^{-1}$ at
each point at infinity and no other pole, so $f\omega$ has residue
$-\delta^{-q}=1$ at each of the $q$ points at infinity and no other pole,
contradicting the residue theorem.  Since $H^1_{\mathrm{dR}}(E/\Q)$ has
dimension two and its elements are the differentials of the second kind
modulo exact ones, $([\omega],[\eta])$ is a basis.  Finally
$\rho^*\omega=d(\zeta x)/y^{q-1}=\zeta\omega$ and
$\rho^*\eta=\zeta^{N-1}\eta=\zeta^{-1}\eta$.
\end{proof}

\begin{lemma}\label{lem:Frob}
Let $\pi$ be the Frobenius endomorphism $(x,y)\mapsto(x^p,y^p)$ of
$\widetilde E$ over $\Fp$, and $\tilde\rho$ the reduction of $\rho$, defined
over $\mathbb F_{p^2}$.  Then
\[
  \pi\tilde\rho=\tilde\rho^{-1}\pi,\qquad \pi^2=-p,
\]
$\widetilde E$ is supersingular, and $\End^0(\widetilde E_{\overline{\mathbb
F}_p})=K\oplus K\pi$, with $K$ acting through $\tilde\rho$.  All these
endomorphisms are defined over $\mathbb F_{p^2}$.
\end{lemma}

\begin{proof}
If $\bar\zeta\in\mathbb F_{p^2}$ is the reduction of $\zeta$, then
$\pi\tilde\rho(x,y)=(\bar\zeta^px^p,y^p)$ and $\bar\zeta^p=\bar\zeta^{-1}$
because $p\equiv-1\pmod N$; this is the first relation.  Let $\ell\ne p$ be
a prime.  On the Tate module $V_\ell\widetilde E$, which is faithful for
$\End^0(\widetilde E_{\overline{\mathbb F}_p})$ with $\det$ equal to the
degree, $\tilde\rho$ has the two distinct eigenvalues $\zeta^{\pm1}$
(images in $\overline{\Q}_\ell$), and the first relation shows that $\pi$
exchanges the two eigenlines.  So $\pi$ has trace $0$ and determinant
$\deg\pi=p$ on $V_\ell\widetilde E$, hence $\pi^2=-p$ by Cayley--Hamilton
and faithfulness.  Then $[p]=-\pi^2$ is purely inseparable, so $\widetilde
E$ has no point of order $p$ over $\overline{\mathbb F}_p$: it is
supersingular.  If $c=d\pi$ with $c,d\in K$ and $d\ne0$, then $\pi\in K$
would commute with $\tilde\rho$, contradicting the first relation, since
$\tilde\rho\ne\tilde\rho^{-1}$; so $K\cap K\pi=0$, the sum $K\oplus K\pi$
has dimension four, and it is the whole endomorphism algebra, whose
dimension is at most four \cite[\S1, (1), p.~134]{Tat66}.
\end{proof}

We use the following standard facts of crystalline cohomology.

\begin{citedthm}[Berthelot \cite{Ber74}; Berthelot--Ogus \cite{BO78,BO83};
Katz \cite{Kat73}; part~(c) is proved below]
Let $\kappa$ be a perfect field of characteristic $p$ and $R=W(\kappa)$,
with fraction field $F_R$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For a smooth proper curve $\cX$ over $R$ with special fibre
  $\overline X$ there is a canonical isomorphism
  $\iota_\cX\colon H^1_{\mathrm{cris}}(\overline X/R)\to
  H^1_{\mathrm{dR}}(\cX/R)$ of free $R$-modules, compatible with base
  change in $R$, with reduction modulo $p^s$, and with pullback by
  morphisms $\cX\to\cX'$ of lifts (on the left through their reductions)
  \cite[Tags~07MW and~07MU]{Stacks}.
  The crystalline Frobenius preserves $H^1_{\mathrm{cris}}(\overline X/R)$.
\item For a smooth affine scheme $\cU_s$ over $W_s(\kappa)$ with special
  fibre $\overline U$, the analogous isomorphism
  $H^1_{\mathrm{cris}}(\overline U/W_s(\kappa))\cong
  H^1_{\mathrm{dR}}(\cU_s/W_s(\kappa))$ holds, compatibly with restriction
  from a proper lift, and the crystalline Frobenius of $\overline U$ is
  induced by any endomorphism of $\cU_s$ that lifts the Frobenius of
  $\overline U$ \cite[\S7]{BO78}.
\item Let $\cS\to\mathcal V$ be an elliptic scheme over an open subscheme
  $\mathcal V$ of $\mathbb A^1_R$, with coordinate $\lambda$, and let
  $a,b\in\mathcal V(R)$ with $b-a\in p^2R$, so that $\cS_a$ and $\cS_b$ have
  the same special fibre $\overline S$.  Then
  $\iota_{\cS_b}\circ\iota_{\cS_a}^{-1}\colon H^1_{\mathrm{dR}}(\cS_a/F_R)
  \to H^1_{\mathrm{dR}}(\cS_b/F_R)$ is the horizontal transport of the
  Gauss--Manin connection from $a$ to $b$; its inverse, the horizontal
  transport from $b$ to $a$, is
  \[
    s(b)\longmapsto\sum_{j\ge0}\bigl(\nabla_{\partial_\lambda}^js\bigr)(a)\,
    \frac{(b-a)^j}{j!}
  \]
  for sections $s$ of the relative de Rham cohomology over $\mathcal V$
  \cite[Tags~07JG and~07JH]{Stacks}, \cite[(1.2) and \S7]{Kat73}.
\end{enumerate}
\end{citedthm}
For (a) and (b) put $R_s=R/p^sR=W_s(\kappa)$ for $s\ge1$ and use
the canonical divided powers on $pR_s$.  For the structure crystal
the comparison map is given by restriction of the crystalline
de Rham complex to the smooth lift
\cite[Tags~07LL, (60.23.2.1), and~07MW(3)]{Stacks}.
Restriction and pullback of forms commute for maps of lifts over
divided power maps \cite[Tag~07IK]{Stacks}.  This gives compatibility
with open restriction.  In (b), write $\cU_s=\operatorname{Spec} B$.
The two maps $W(\kappa)\to B$ obtained from the structure map by
postcomposing with the lift on rings or precomposing with Witt
Frobenius agree modulo $p$.  They coincide by
\cite[Remark~8, p.~2]{Lur18}, since $\kappa$ is perfect and
$p^sB=0$.  Witt Frobenius preserves the canonical
divided powers, so every lift in (b) computes pullback by the same
pair consisting of absolute Frobenius and Witt Frobenius
\cite[Tag~07N0, Situation~60.26.1 and the following paragraph]{Stacks}.
The Frobenius actions on integral cohomology in (a) and (b)
are semilinear for Witt Frobenius.

For Cartesian base change apply \cite[Tag~07MU]{Stacks} at finite
level.  Here $p$ is nilpotent, the structure crystal is flat and
quasi-coherent, and the special fibres are quasi-compact and
quasi-separated.  Smoothness gives the local complete intersection
condition and flatness gives Tor independence.

For (a), complete comparison over the complete discrete valuation
ring $R$ is obtained by derived inverse limit
\cite[Tags~07MV and~07MZ(2)]{Stacks}.  Write
$H^i=H^i_{\mathrm{dR}}(\cX/R)$.  The complex of de Rham cohomology
is perfect and commutes with derived base change
\cite[Tag~0FM0]{Stacks}.  For a nonempty smooth proper curve the
fibres have pure dimension one and are nonempty since the image is
open and closed.  By \cite[\S50.24, Lemmas~50.24.2--50.24.4]{Stacks},
$H^0=H^0(\cX,\cO_{\cX})$ is finite \'etale over $R$ and commutes
with base change, and $H^2=H^1(\cX,\Omega^1_{\cX/R})$ is its
$R$-dual.  Indeed the two differentials on coherent cohomology
induced by $\mathrm d$ vanish in degrees zero and one.
Surjectivity of reduction on $H^0$ gives $H^1[p]=0$ by the
multiplication-by-$p$ sequence.  Thus $H^1$ is finite free, and
$H^2[p^s]=0$ gives
$H^1_{\mathrm{dR}}(\cX_{R_s}/R_s)=H^1/p^sH^1$.
The degree-zero transitions are surjective, so the
$R^1\!\varprojlim$ term in degree one vanishes
\cite[Tags~07KZ and~07KW(3)]{Stacks}.  Completeness recovers $H^1$
with the asserted compatibilities.  The empty case is immediate.

\emph{Proof of (c).}  Part~(c) is the crystal property of relative
crystalline cohomology, made explicit by the Taylor formula.  Let
$\overline{\mathcal V}=\mathcal V\otimes\kappa$, let
$\bar f\colon\overline{\cS}\to\overline{\mathcal V}$ be the special fibre of
$\cS\to\mathcal V$, and let $\widehat{\mathcal V}$ be the $p$-adic
completion of $\mathcal V$, a smooth lift of $\overline{\mathcal V}$.  We use
four standard facts.  (i)~$\mathcal H=R^1\bar f_{\mathrm{cris}*}
\cO_{\overline{\cS}/R}$ is a crystal on the crystalline site of
$\overline{\mathcal V}$ over $R$; its value on a thickening
$T_0\hookrightarrow T$ over $\overline{\mathcal V}$ is
$H^1_{\mathrm{cris}}(\overline{\cS}_{T_0}/T)$, and its value on
$\widehat{\mathcal V}$ is the $p$-adic completion of
$H^1_{\mathrm{dR}}(\cS/\mathcal V)$, with the Gauss--Manin connection as its
connection \cite[Remark~1.10(iii)]{BO83}, \cite[\S7]{Kat73}.
(ii)~These identifications are compatible with the comparison isomorphisms
of~(a) for the lifts $\cS_u=\cS\times_{\mathcal V,u}\operatorname{Spf}R$,
$u\in\mathcal V(R)$, and with base change along morphisms of divided power
rings \cite[Tags~07MU and~07MW]{Stacks}.
(iii)~A crystal on $\widehat{\mathcal V}$ is a module with an integrable,
topologically quasi-nilpotent connection, and the isomorphism between its
two pull-backs to the completed divided power envelope $D(1)$ of the
diagonal of $\widehat{\mathcal V}$ is the map $p_1^*\mathcal H\to
p_2^*\mathcal H$, $p_1^*m\mapsto\sum_{j\ge0}\xi^{[j]}\,p_2^*(\theta^jm)$
(for the trivial crystal, Taylor's formula $f\otimes1=\sum_{j\ge0}
\xi^{[j]}\,(1\otimes f^{(j)})$), where
$\theta=\nabla_{\partial_\lambda}$ and $\xi=\lambda\otimes1-1\otimes\lambda$
\cite[Tags~07JG and~07JH]{Stacks}, \cite[(1.2)]{Kat73}.  (iv)~$H^1_{\mathrm{dR}}(\cS/\mathcal V)$ is locally
free of rank~$2$, its formation commutes with base change, and $\theta$ is
defined over $R$ \cite{KO68}.  As usual, (i)--(iii) are statements over
$W_m(\kappa)$ for each $m\ge1$, where $p$ is nilpotent; the values on
$\widehat{\mathcal V}$ and on $\operatorname{Spf}R$ are the inverse limits
over $m$.

After shrinking $\mathcal V$ to an affine neighbourhood of the section $a$,
which contains $b$ because $\bar a=\bar b$, the module
$H=H^1_{\mathrm{dR}}(\cS/\mathcal V)$ is free.  Each $u\in\mathcal V(R)$ with
$\bar u=\bar a$ is a morphism from the thickening
$\operatorname{Spec}\kappa\hookrightarrow\operatorname{Spf}R$ of $\bar a$
to $\overline{\mathcal V}\hookrightarrow\widehat{\mathcal V}$, compatible
with the divided powers of $pR$, so the crystal gives an isomorphism
$\rho_u\colon H\otimes_uR=H^1_{\mathrm{dR}}(\cS_u/R)\to\mathcal H_R=
H^1_{\mathrm{cris}}(\overline S/R)$, and by~(ii) $\rho_u=\iota_{\cS_u}^{-1}$.
The pair $(b,a)\colon\operatorname{Spf}R\to\widehat{\mathcal V}\times
\widehat{\mathcal V}$ sends the closed point to the diagonal and the ideal of
the diagonal into $pR$, so it factors through $D(1)$, with $p_1\mapsto b$,
$p_2\mapsto a$ and $\xi\mapsto b-a$; pulling back the isomorphism of~(iii)
gives $\rho_a^{-1}\rho_b$.  Hence
\[
  \iota_{\cS_a}\iota_{\cS_b}^{-1}\bigl(s(b)\bigr)
  =\sum_{j\ge0}\bigl(\theta^js\bigr)(a)\,\frac{(b-a)^j}{j!}
\]
for $s\in H$.  The series converges termwise: $\theta^js\in H$ by~(iv), and
$v_p\bigl((b-a)^j/j!\bigr)\ge2j-(j-1)/(p-1)\ge j+1$ for $j\ge1$ because
$b-a\in p^2R$; this is the only use of $p^2$, which matters only for $p=2$.
The identities hold modulo $p^m$ for every $m$, hence over $R$ and, after
inverting $p$, over $F_R$.  This is the second assertion of~(c).

For the first, let $e_1,\dots,e_r$ be horizontal sections forming a frame
on a closed disc $D$ about $a$ of radius at least $|b-a|_p$ (they exist:
for $s\in H$, $\sum_{j\ge0}(-1)^j(\lambda-a)^{[j]}\theta^js$ is horizontal,
equals $s(a)$ at $a$, and converges for $|\lambda-a|_p<p^{-1/(p-1)}$
by~(iv)), and write $s=\sum_if_ie_i$ with $f_i$ analytic on $D$.  Then
$\theta^js=\sum_if_i^{(j)}e_i$, and the displayed sum is
$\sum_if_i(b)e_i(a)$: it maps $e_i(b)$ to $e_i(a)$.  So
$\iota_{\cS_b}\iota_{\cS_a}^{-1}$ maps $e_i(a)$ to $e_i(b)$; it is the
horizontal transport from $a$ to $b$, in the analytic sense used in
Lemma~\ref{lem:transport}.  \qed

By (a) for $\cE$, the endomorphism $\pi$ of $\widetilde E$ acts on
$H^1_{\mathrm{dR}}(E/\Q_p)=H^1_{\mathrm{cris}}(\widetilde E/\Z_p)[1/p]$ by
a $\Q_p$-linear map $F_\pi$.  Since $\widetilde E$ is defined over $\Fp$,
$\pi$ is its absolute Frobenius, so $F_\pi$ is the crystalline Frobenius
$\phi$ of Section~\ref{subsec:cris}, and on the vectors $\omega,\eta$, which
are defined over $\Q$, it agrees with $F_\sigma$.  For a finite field
$\kappa\supseteq\mathbb F_{p^2}$ we use the same letter for the linear
extension of $F_\pi$ to $H^1_{\mathrm{dR}}(E/W(\kappa)[1/p])$; it is the
realization of the base change of $\pi$ to $\widetilde E_\kappa$.  Put
\[
  \mathbf F(u)=\begin{pmatrix}0&-p/u\\ u&0\end{pmatrix}.
\]

\begin{lemma}\label{lem:xi}
There is $\xi\in\Q_p^\times$ such that $F_\pi\omega=\xi\eta$ and
$F_\pi\eta=-(p/\xi)\,\omega$; that is, the matrix of $F_\pi$ in the basis
$(\omega,\eta)$ is $\mathbf F(\xi)$.  Let $\kappa\supseteq\mathbb F_{p^2}$
be finite.  For $c,d\in K$, the realization of the endomorphism $c+d\pi$
of $\widetilde E_\kappa$ on $H^1_{\mathrm{dR}}(E/W(\kappa)[1/p])$ has matrix
\begin{equation}\label{e5:real}
  \mathsf D(c)+\mathbf F(\xi)\,\mathsf D(d)
\end{equation}
in the basis $(\omega,\eta)$.
\end{lemma}

\begin{proof}
The automorphism $\tilde\rho$ lifts to $\rho$ on $\cE\otimes\Z_{p^2}$, so by
(a) its realization is $\rho^*=\mathsf D(\zeta)$ (Lemma~\ref{lem:omegaeta}).
By contravariance, $\pi\tilde\rho=\tilde\rho^{-1}\pi$ gives
$\rho^*F_\pi=F_\pi(\rho^{-1})^*$, so
$\rho^*(F_\pi\omega)=\zeta^{-1}F_\pi\omega$ and $F_\pi\omega$ lies in the
$\zeta^{-1}$-eigenline of $\rho^*$, which is spanned by $\eta$.  Thus
$F_\pi\omega=\xi\eta$ with $\xi\in\Q_{p^2}$, and $\xi\in\Q_p$ because
$F_\pi$, $\omega$ and $\eta$ are defined over $\Q_p$.  Likewise
$F_\pi\eta=\lambda'\omega$.  Multiplication by an integer $n$ acts on $H^1$
by $n$, so $\pi^2=-p$ gives $F_\pi^2=-p$, that is $\xi\lambda'=-p$; in
particular $\xi\ne0$.  The realization is additive on endomorphisms, the
element $c\in K$ acts through $\rho$ by $\mathsf D(c)$, and the
realization of $d\pi=d\circ\pi$ is $\pi^*d^*$, with matrix
$\mathbf F(\xi)\mathsf D(d)$.
\end{proof}

In the notation of Section~\ref{sec:intro} with $K=\Q(\zeta_N)$ and $d=1$,
the number $\xi$ is the crystalline Frobenius coefficient $f_{E,\tau}$ of the
eigenline spanned by $\omega$, so Theorem~\ref{thm:main} is also the case
$K=\Q(\zeta_N)$ of Theorem~\ref{thm:Aintro}; the proof below does not use
Sections~\ref{sec:relative}--\ref{sec:gamma}.  It has two parts:
Proposition~\ref{prop:xigamma} identifies $\xi$ with a product of gamma
values, and Proposition~\ref{prop:xitrans} shows that $\xi$ is
transcendental.

\subsection{The number \texorpdfstring{$\xi$}{xi} and Morita's gamma
function}
\label{subsec:xigamma}

We use the following properties of $\Gp$ \cite{Mor75},
\cite[Definition~1 and the discussion after (18)]{Bar78}: it is
continuous on $\Z_p$, with values in $\Z_p^\times$, $\Gp(0)=1$, and
\begin{equation}\label{e5:fe}
  \Gp(x+1)=-u_p(x)\Gp(x),\qquad u_p(x)=\begin{cases}x,&x\in\Z_p^\times,\\
  1,&x\in p\Z_p.\end{cases}
\end{equation}
Hence $\Gp(1)=-1$ and, for $x\in\Z_p$ and $n\ge0$,
\begin{equation}\label{e5:shift}
  \frac{\Gp(x+n)}{\Gp(x)}=(-1)^n\prod_{\substack{0\le i<n\\
  x+i\in\Z_p^\times}}(x+i).
\end{equation}
We also need the weak reflection formula
\begin{equation}\label{e5:refl}
  \Gp(x)\Gp(1-x)\in\{1,-1\}\qquad(x\in\Z_p).
\end{equation}
It follows from \eqref{e5:fe}, also for $p=2$: if $H(x)=\Gp(x)\Gp(1-x)$,
then $H(x+1)/H(x)=u_p(x)/u_p(-x)\in\{1,-1\}$ and $H(0)=-1$, so $H(n)=\pm1$
for all integers $n\ge0$, and \eqref{e5:refl} follows by continuity.

Let $\cR=\Z_p[x,y,y^{-1}]/(y^q-1+x^N)$, the coordinate ring of the affine
open subscheme $\cU$ of $\cE$ where $y$ is invertible.  Since $1-x^N=y^q$
is a unit of $\cR$ and $(1-x^N)^p\equiv1-x^{Np}\pmod p$, we can write
$(1-x^{Np})/(1-x^N)^p=1+pw$ with $w\in\cR$.  As $1/q\in\Z_p$, the
binomial series
\[
  \Fr(x)=x^p,\qquad \Fr(y)=y^p\,(1+pw)^{1/q}
\]
define, for every $s\ge1$, an endomorphism $\Fr$ of $\cR/p^s\cR$: the
series is finite modulo $p^s$, it respects $y^q=1-x^N$ because
$\Fr(y)^q=(1-x^N)^p(1+pw)=1-\Fr(x)^N$, and it lifts the Frobenius of
$\cU\otimes\Fp$.  At $O=(0,1)$ the coordinate $x$ is a formal parameter, and
$y=(1-x^N)^{1/q}\in\Z_p[[x]]$; every element of $\cR$ has an expansion in
$\Z_p[[x]]$.  For a differential $\nu$ we write $[x^{m-1}dx]\,\nu$ for the
coefficient of $x^{m-1}dx$ in its expansion.  On expansions, $\Fr(y)$
becomes $(1-x^{Np})^{1/q}$: both are $q$-th roots with constant term $1$ of
the same power series.

\begin{lemma}\label{lem:congruence}
There is an integer $\nu_0\ge0$ such that for every $m\ge1$
\[
  v_p\bigl([x^{m-1}dx]\,(\Fr^*\omega-\xi\eta)\bigr)\ge v_p(m)-\nu_0 .
\]
\end{lemma}

\begin{proof}
The scheme $\cU$ is affine and of relative dimension one, so
$H^1_{\mathrm{dR}}(\cU/\Z_p)=\Omega^1_\cR/d\cR$.  By (a), $F_\pi[\omega]$
is an integral class in $H^1_{\mathrm{dR}}(\cE/\Z_p)$; let
$\theta\in\Omega^1_\cR$ represent its restriction to $\cU$.  After
inverting $p$, Lemma~\ref{lem:xi} gives $[\theta]=\xi[\eta]$ in
$H^1_{\mathrm{dR}}(\cU/\Q_p)$, since $\eta$ is regular on $\cU$; so
$\theta-\xi\eta=dg$ with $g\in\cR[1/p]$.  Choose $\nu_0\ge0$ with
$p^{\nu_0}g\in\cR$ and $p^{\nu_0}\xi\in\Z_p$.  Let $s\ge1$.  By (a) and (b),
the class of $\theta$ modulo $p^s$ in $H^1_{\mathrm{dR}}((\cR/p^s)/(\Z/p^s))$
is the crystalline Frobenius of the restriction of $[\omega]$, and it is
also the class of $\Fr^*\omega$, since $\Fr$ lifts the Frobenius of $\cU\otimes
\Fp$ and preserves this open subscheme.  Hence $\Fr^*\omega-\theta\in d\cR+
p^s\Omega^1_\cR$, and
\[
  p^{\nu_0}(\Fr^*\omega-\xi\eta)\in d\cR+p^s\Omega^1_\cR .
\]
The expansion of an element of $d\cR+p^s\Omega^1_\cR$ is $dG+p^sH\,dx$ with
$G,H\in\Z_p[[x]]$, so its coefficient of $x^{m-1}dx$ lies in
$m\Z_p+p^s\Z_p$.  Letting $s\to\infty$ gives the claim.
\end{proof}

For $r\ge1$ put
\[
  l_r=\frac{p^{2r}-1}N,\qquad k_r=\frac{p^{2r+1}+1}N-1,\qquad
  \mathfrak a_r=\frac{(1-\beta)_{l_r}}{l_r!},\qquad
  \mathfrak b_r=\frac{(\beta)_{k_r}}{k_r!},
\]
where $(c)_j=c(c+1)\cdots(c+j-1)$; $l_r$ and $k_r$ are integers because
$p\equiv-1\pmod N$.

\begin{lemma}\label{lem:valuations}
For every $r\ge1$,
\[
  \frac{\mathfrak b_r}{\mathfrak a_r}=\frac{\Gp(\beta+k_r)\,\Gp(1)}
  {\Gp(\beta)\,\Gp(1+k_r)},\qquad v_p(\mathfrak a_r)=v_p(\mathfrak b_r)=r .
\]
\end{lemma}

\begin{proof}
We have $k_r=pl_r+\delta_p$ with $\delta_p=(p+1)/N-1$, and $0\le\delta_p<p$.
Put $j_0=p(1-\beta)-\beta$; then $\beta+j_0=p(1-\beta)$, and $j_0$ is an
integer in $[0,p-1]$, because $p\equiv-1\pmod N$.  The factors $\beta+i$ of
$(\beta)_{k_r}$ that are divisible by $p$ are those with $i=j_0+pk$,
$k\ge0$, and $\beta+j_0+pk=p(1-\beta+k)$.  Since $j_0-\delta_p=a(p+1)$ is an
integer with $1\le a(p+1)\le p-1$, the condition $j_0+pk\le k_r-1$ holds
exactly for $0\le k<l_r$.  So these factors have product $p^{l_r}(1-\beta)_
{l_r}$.  The multiples of $p$ in $\{1,\dots,k_r\}$ are $p,2p,\dots,l_rp$,
with product $p^{l_r}l_r!$.  Removing these factors and applying
\eqref{e5:shift} to the remaining ones,
\[
  \frac{\mathfrak b_r}{\mathfrak a_r}
  =\frac{\prod_{0\le i<k_r,\ \beta+i\in\Z_p^\times}(\beta+i)}
  {\prod_{0\le i<k_r,\ 1+i\in\Z_p^\times}(1+i)}
  =\frac{\Gp(\beta+k_r)/\Gp(\beta)}{\Gp(1+k_r)/\Gp(1)} ,
\]
which is the identity; in particular $\mathfrak b_r/\mathfrak a_r$ is a unit.

For the valuation of $\mathfrak a_r$ we count, for each $j\ge1$, the indices
$0\le i<l_r$ with $p^j\mid 1-\beta+i$ minus the multiples of $p^j$ in
$\{1,\dots,l_r\}$.  Let $s_j\in[0,p^j)$ be the residue of $l_r$ modulo
$p^j$, and $s'_j\in[0,p^j)$ the least integer with $p^j\mid1-\beta+s'_j$.
Writing $l_r=Qp^j+s_j$, the first count is $Q+1$ if $s'_j<s_j$ and $Q$
otherwise, and the second is $Q$; so the difference is $1$ if $s_j>s'_j$
and $0$ otherwise.  For $j\le2r$ we have $l_r=a(p^{2r}-1)\equiv-a\pmod{p^j}$
and $p^j\equiv(-1)^j\pmod N$, which give
\[
  s_j=\begin{cases}a(p^j-1),&j\text{ even},\\(1-a)p^j-a,&j\text{ odd},
  \end{cases}\qquad
  s'_j=\begin{cases}(1-\beta)(p^j-1),&j\text{ even},\\
  \beta p^j-(1-\beta),&j\text{ odd},\end{cases}
\]
and, since $1-\beta=2a$ and $1-a-\beta=a$,
\[
  s_j-s'_j=\begin{cases}-a(p^j-1)<0,&j\text{ even},\\
  a(p^j+1)>0,&j\text{ odd}.\end{cases}
\]
So exactly the $r$ odd values $j\le2r$ contribute.  For $j>2r$ nothing
contributes: $l_r<p^{2r}$, and the integers $N(1-\beta+i)=2+Ni$, $0\le
i<l_r$, are positive and smaller than $p^{2r}$, while $N$ is a $p$-adic
unit.  Hence $v_p(\mathfrak a_r)=r$, and $v_p(\mathfrak b_r)=r$ because
$\mathfrak b_r/\mathfrak a_r$ is a unit.  These formulas hold also for
$p=2$ and $p=3$.
\end{proof}

\begin{proposition}\label{prop:xigamma}
\[
  \xi=-pa\,\frac{\Gp(\beta)\,\Gp(a)}{\Gp(1-a)} .
\]
Consequently, with $\varepsilon_N=\Gp(a)\Gp(1-a)\in\{1,-1\}$,
\begin{equation}\label{e5:xigamma}
  \xi=-\frac{p}{3\varepsilon_3}\,\Gp(1/3)^3\quad(N=3),\qquad
  \xi=-\frac{p\,\Gp(1/2)}{4\varepsilon_4}\,\Gp(1/4)^2\quad(N=4),
\end{equation}
and $\Gp(1/2)^2\in\{1,-1\}$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:omegaeta} and the expansions of $y$ and $\Fr(y)$,
\[
  \omega=\sum_{l\ge0}\frac{(1-\beta)_l}{l!}x^{Nl}dx,\qquad
  \eta=\sum_{k\ge0}\frac{(\beta)_k}{k!}x^{N-2+Nk}dx,\qquad
  \Fr^*\omega=p\sum_{l\ge0}\frac{(1-\beta)_l}{l!}x^{p-1+pNl}dx ,
\]
since $(q-1)/q=1-\beta$.  Take $m=p^{2r+1}$.  The coefficient of
$x^{m-1}dx$ is $p\,\mathfrak a_r$ in $\Fr^*\omega$ (the term $l=l_r$) and
$\mathfrak b_r$ in $\eta$ (the term $k=k_r$).  Lemma~\ref{lem:congruence}
gives $v_p(p\mathfrak a_r-\xi\mathfrak b_r)\ge2r+1-\nu_0$, and dividing by
$\mathfrak b_r$ (Lemma~\ref{lem:valuations}),
\[
  v_p\Bigl(\frac{p\,\mathfrak a_r}{\mathfrak b_r}-\xi\Bigr)\ge r+1-\nu_0 .
\]
As $r\to\infty$, $k_r\to a-1$ in $\Z_p$, so by Lemma~\ref{lem:valuations}
and the continuity of $\Gp$,
\[
  \xi=\lim_{r\to\infty}\frac{p\,\mathfrak a_r}{\mathfrak b_r}
  =p\,\frac{\Gp(\beta)\,\Gp(a)}{\Gp(\beta+a-1)\,\Gp(1)} .
\]
Here $\beta+a-1=-a$ is a unit, so \eqref{e5:fe} gives $\Gp(1-a)=a\Gp(-a)$,
and $\Gp(1)=-1$; this is the first formula.  For $N=3$, $a=\beta=1/3$ and
$\Gp(2/3)=\varepsilon_3\Gp(1/3)^{-1}$.  For $N=4$, $a=1/4$, $\beta=1/2$,
$\Gp(3/4)=\varepsilon_4\Gp(1/4)^{-1}$, and $\Gp(1/2)^2=\pm1$ by
\eqref{e5:refl}.  The signs $\varepsilon_N$ lie in $\{1,-1\}$ by
\eqref{e5:refl}.
\end{proof}

For the relation with Frobenius on Fermat curves see
\eqref{eq:coleman} and, at odd primes of good reduction,
\cite[Theorem~1(i)]{Kas15}.  The preceding computation fixes the
normalization in the basis $(\omega,\eta)$, including at $p=2$ and $p=3$.

\subsection{The Legendre system}
\label{subsec:legendre}

Let $Q(z)=z(1-z)$, let $U=\mathbb P^1\smallsetminus\{0,1,\infty\}$ over
$\Q$, and let $\cL\to U$ be the Legendre family $\cL_z\colon
v^2=u(u-1)(u-z)$.  Put
\[
  e_1=\frac{du}v,\qquad e_2=Q\,\nabla_{\partial_z}e_1,\qquad
  B_0=\begin{pmatrix}0&1/4\\1/Q&0\end{pmatrix},\qquad A=-B_0 .
\]

\begin{lemma}\label{lem:legendre}
The classes $e_1,e_2$ form a frame of the relative de Rham cohomology
$H^1_{\mathrm{dR}}(\cL/U)$, and $\nabla_{\partial_z}(e_1,e_2)=(e_1,e_2)B_0$.
Consequently the coordinate vectors of horizontal sections satisfy
\eqref{eq:conn} with $A\in\mathfrak{sl}_2(\Q(z))$, and a fundamental
solution with value $1$ at a point of $U$ takes values in $\SL_2$.  The
Zariski closure of the monodromy group of this equation on $U(\C)$ is
$\SL_2(\C)$.
\end{lemma}

\begin{proof}
Differentiating with respect to $z$ at fixed $u$, we have
$2v\,\partial_zv=-u(u-1)=-v^2/(u-z)$, so
$\partial_z(1/v)=1/(2v(u-z))$; hence $\partial_ze_1=du/(2v(u-z))$ and,
differentiating once more, $\partial_z^2e_1=3du/(4v(u-z)^2)$.  Since
$2v\,d_uv=(3u^2-2(1+z)u+z)\,du$, both sides of the following identity
equal $(z+2u-2zu-u^2)\,du/(4v(u-z)^2)$:
\[
  Q\,\partial_z^2e_1+(1-2z)\,\partial_ze_1-\tfrac14e_1
  =\tfrac12\,d_u\Bigl(\frac v{(u-z)^2}\Bigr).
\]
So $Q\nabla^2e_1+(1-2z)\nabla e_1-\frac14e_1=0$, and with $e_2=Q\nabla
e_1$ we get $\nabla e_1=e_2/Q$ and $\nabla e_2=(1-2z)\nabla e_1+Q\nabla^2e_1
=\frac14e_1$, which is the formula for $B_0$.  In each fibre the
representative $Q\,du/(2v(u-z))$ of $e_2$ is regular except at the point
$(z,0)$, where it has a double pole with zero residue (it is odd under
$v\mapsto-v$); if $e_2$ were a multiple of $e_1$ modulo exact forms, a
rational function with a single simple pole would exist on a curve of genus
one, which is impossible.  So $(e_1,e_2)$ is a frame.  A horizontal section
$e\,y$, $e=(e_1,e_2)$, satisfies $B_0y+y'=0$, that is $y'=Ay$; and
$\tr A=0$, so a fundamental solution has constant determinant.

For the monodromy, let $\varphi$ be a solution near a point of $U(\C)$ of
\begin{equation}\label{e5:hyp}
  Q\varphi''+(1-2z)\varphi'-\tfrac14\varphi=0 ,
\end{equation}
and put $h_\varphi=(\varphi,Q\varphi')^{\mathsf T}$; then $h_\varphi'=
B_0^{\mathsf T}h_\varphi$.  If $H$ is the matrix with columns
$h_{\varphi_1},h_{\varphi_2}$ for a basis of solutions, then $H'=
B_0^{\mathsf T}H$ and $\mathcal F=H^{-\mathsf T}$ satisfies $\mathcal F'=
A\mathcal F$.  Continuation along a loop replaces $H$ by $HM$, where $M$ is
the monodromy of \eqref{e5:hyp} in the basis $\varphi_1,\varphi_2$, and
$\mathcal F$ by $\mathcal FM^{-\mathsf T}$.  So the monodromy group of
\eqref{eq:conn} is conjugate in $\GL_2(\C)$ to the image of that of
\eqref{e5:hyp} under the automorphism $M\mapsto M^{-\mathsf T}$, and it
suffices to show that the monodromy of \eqref{e5:hyp} is Zariski dense in
$\SL_2$.  At $z=0$ the equation is $(\vartheta^2-z(\vartheta+\frac12)^2)
\varphi=0$ with $\vartheta=z\,d/dz$; it has the solution
\begin{equation}\label{e5:f}
  \mathfrak f(z)=\sum_{n\ge0}c_nz^n,\qquad c_n=\binom{2n}n^2\Big/16^n,
\end{equation}
and the solution $\mathfrak f\log z+\mathfrak g$ with
\begin{equation}\label{e5:g}
  \mathfrak g(z)=\sum_{n\ge0}4c_n(\mathsf H_{2n}-\mathsf H_n)z^n,\qquad
  \mathsf H_m=\sum_{k=1}^m\frac1k .
\end{equation}
So the local monodromy at $0$ is unipotent and not $1$, with fixed line
$\C\mathfrak f$.  Equation \eqref{e5:hyp} is invariant under $z\mapsto1-z$,
so the local monodromy at $1$ is unipotent and not $1$, with fixed line
spanned by $\mathfrak f(1-z)$.  Continued to a point of $(0,1)$ these lines
are distinct: $c_n\sim1/(\pi n)$, so $\mathfrak f(z)\to\infty$ as $z\to1^-$,
while $\mathfrak f(1-z)\to1$.  In a basis of the two fixed lines the two
local monodromies are a nontrivial upper and a nontrivial lower triangular
unipotent matrix.  The Zariski closure of the powers of a unipotent
$\exp(\mathsf n)\ne1$ is $\{\exp(c\,\mathsf n)\}$, so the Zariski closure of
the monodromy contains both root subgroups of $\SL_2$, which generate it.
\end{proof}

For the second solution, $\vartheta(\mathfrak f\log z)=
(\vartheta\mathfrak f)\log z+\mathfrak f$, so $\mathfrak f\log z+\mathfrak
g$ solves \eqref{e5:hyp} exactly when $(\vartheta^2-z(\vartheta+\frac12)^2)
\mathfrak g=-2\vartheta\mathfrak f+2z(\vartheta+\frac12)\mathfrak f$, that
is, when $n^2\mathfrak g_n-(n-\frac12)^2\mathfrak g_{n-1}=
-2nc_n+2(n-\frac12)c_{n-1}$ for every $n\ge1$; the coefficient of $z^0$
gives no condition, and \eqref{e5:g} has $\mathfrak g_0=0$.  Dividing by
$n^2c_n=(n-\frac12)^2c_{n-1}$ gives $\mathfrak g_n/c_n-\mathfrak g_{n-1}/
c_{n-1}=-2/n+2/(n-\frac12)$, and \eqref{e5:g} satisfies this, since
$4(\mathsf H_{2n}-\mathsf H_n)-4(\mathsf H_{2n-2}-\mathsf H_{n-1})=
4/(2n-1)-2/n$.

\begin{proposition}\label{prop:TGLeg}
Let $C=\mathbb P^1_\Q$ with the coordinate $z$, so that $\Delta=(\infty)$,
$\delta=1$ and $f_1=1$ in Lemma~\textup{\ref{lem:basis}}, and let
$S=\{0,1,\infty\}$.  For the equation \eqref{eq:conn} with $A=-B_0$,
hypothesis \ref{H:TG} holds: there is $C_1$ such that
\[
  h^+\bigl(T_0(u),\dots,T_s(u)\bigr)\le C_1(s+1)\bigl(1+h(u)\bigr)
\]
for every $u\in\Qbar\smallsetminus\{0,1\}$ and every $s\ge0$.
\end{proposition}

\begin{proof}
For $f_1=1$ the tuples $(f_1^{[0]}(u),\dots,f_1^{[s]}(u))=(1,0,\dots,0)$
have height $0$.  As in \eqref{eq:Taylor}, the $T_j=A_j/j!$ are rational
functions with $T_0=1$ and $T_{j+1}=(T_j'+T_jA)/(j+1)$, and $T_j(u)$ is the
value at $u$.  Put $\Pi_j=Q^jT_j$.  Then
\begin{equation}\label{e5:rec}
  (j+1)\Pi_{j+1}=Q\Pi_j'-jQ'\Pi_j+\Pi_j\,QA ,
\end{equation}
and $QA=-\bigl(\begin{smallmatrix}0&Q/4\\1&0\end{smallmatrix}\bigr)$ is a
polynomial matrix of degree at most two.  By induction $\Pi_j$ is a
polynomial matrix of degree at most $2j$, and, with $\|\cdot\|_1$ the sum of
the absolute values of all coefficients of all entries, $\|Q\Pi_j'\|_1\le
4j\|\Pi_j\|_1$, $\|jQ'\Pi_j\|_1\le3j\|\Pi_j\|_1$ and $\|\Pi_jQA\|_1\le
\|\Pi_j\|_1$, so $\|\Pi_j\|_1\le2\cdot7^j$.

We bound the denominators through an explicit fundamental matrix at $0$.
With $\mathfrak f,\mathfrak g$ as in \eqref{e5:f}, \eqref{e5:g}, the matrix
\[
  H=\begin{pmatrix}\mathfrak f&\mathfrak f\log z+\mathfrak g\\
  Q\mathfrak f'&Q(\mathfrak f\log z+\mathfrak g)'\end{pmatrix}
\]
satisfies $H'=B_0^{\mathsf T}H$, and $H=V(1+E_{12}\log z)$ with
\[
  V=\begin{pmatrix}\mathfrak f&\mathfrak g\\
  Q\mathfrak f'&(1-z)\mathfrak f+Q\mathfrak g'\end{pmatrix}\in
  \mathrm M_2(\Q[[z]]).
\]
Since $\tr B_0^{\mathsf T}=0$, $\det H=\det V$ is constant, and its value at
$z=0$ is $1$; so $\det V=1$ and $V^{-1}$ is the adjugate of $V$.  Put
$U_0=V^{-\mathsf T}$ and $J=-E_{21}$.  Then $\mathcal F=H^{-\mathsf T}=
U_0(1+J\log z)$ is a fundamental matrix of \eqref{eq:conn} at $0$, and
$T_j=\mathcal F^{[j]}\mathcal F^{-1}$, where ${}^{[j]}$ is the $j$-th divided
derivative.  Since $(\log z)^{[r]}=(-1)^{r-1}/(rz^r)$ for $r\ge1$ and
$J^2=0$, the logarithms cancel:
\begin{equation}\label{e5:Tj}
  T_j=\Bigl(U_0^{[j]}+\sum_{r=1}^j\frac{(-1)^{r-1}}{r\,z^r}\,
  U_0^{[j-r]}J\Bigr)U_0^{-1},
\end{equation}
an identity of Laurent series at $0$, hence of rational functions.  Let
$\mathfrak l_m=\operatorname{lcm}(1,\dots,m)$, with $\mathfrak l_0=1$.  The coefficients of degree
at most $m$ of the entries of $V$ have denominators dividing
$16^m\mathfrak l_{2m}$, by \eqref{e5:f} and \eqref{e5:g}; since $\det V=1$,
the same holds for $U_0$ and $U_0^{-1}=V^{\mathsf T}$.  For $j\le s$, the
coefficients of the polynomial $\Pi_j=Q^jT_j$ are those of degree at most
$2j$ of $Q^j$ times the right side of \eqref{e5:Tj}; as $Q^jz^{-r}=z^{j-r}
(1-z)^j$ for $r\le j$ and divided derivatives of $z^n$ have integral
binomial coefficients, they involve only the coefficients of $U_0$ and
$U_0^{-1}$ of degree at most $2s$, and the factors $1/r$, $r\le s$.  Hence
\begin{equation}\label{e5:Ns}
  \mathsf N_s\,\Pi_j\in\mathrm M_2(\Z[z])\quad(0\le j\le s),\qquad
  \mathsf N_s=\bigl(16^{3s}\mathfrak l_{6s}\bigr)^2\mathfrak l_s .
\end{equation}
The integer $\mathfrak l_{2n}$ divides $\mathfrak l_n\binom{2n}n$ for
every $n\ge1$.  Indeed, for a prime $\ell$ let $k=v_\ell(\mathfrak l_{2n})$,
so that $\ell^k\le2n<\ell^{k+1}$.  If $\ell^k\le n$, then
$\ell^k\mid\mathfrak l_n$.  Otherwise $n<\ell^k\le2n$, so
$\ell^{k-1}\mid\mathfrak l_n$, and $\ell\mid\binom{2n}n$ by Kummer's
theorem: since $n<\ell^k\le n+n$, the addition of $n$ to $n$ in base $\ell$
carries into the digit of $\ell^k$.  Hence
$\mathfrak l_{2n}\le\mathfrak l_n\binom{2n}n\le4^n\mathfrak l_n$, so
$\log\mathfrak l_{2^r}\le2^r\log4$ for every $r\ge0$, and, as
$\mathfrak l_m$ is nondecreasing in $m$, $\log\mathfrak l_m\le4m\log2$ for
every $m\ge1$.  So $\log\mathsf N_s=O(s+1)$.

Now let $u\in\Qbar\smallsetminus\{0,1\}$.  Multiplying the tuple
$(1,T_0(u),\dots,T_s(u))$ by $\mathsf N_sQ(u)^s\ne0$ gives the values at
$u$ of the polynomials $\mathsf N_sQ^s$ and the entries of
$\mathsf N_sQ^{s-j}\Pi_j$, which have integer coefficients, degree at most
$2s$ and $\|\cdot\|_1\le e^{C(s+1)}$.  At a finite place the value of such a
polynomial has absolute value at most $\max(1,|u|_v)^{2s}$, and at an
archimedean place at most $e^{C(s+1)}\max(1,|u|_v)^{2s}$.  Summing over
the places gives $h^+(T_0(u),\dots,T_s(u))\le C(s+1)+2s\,h(u)$.
\end{proof}

\begin{remark}\label{rem:comp1}
By exact rational arithmetic we have checked that \eqref{e5:f} and
$\mathfrak f\log z+\mathfrak g$ solve \eqref{e5:hyp} through degree $169$,
that $\det V=1$ through degree $167$, that the $\Pi_j$ defined by
\eqref{e5:rec} are polynomials of degree at most $2j$ for $j\le40$, that
\eqref{e5:Tj} agrees with \eqref{e5:rec} for $j\le10$, and that the least
common denominator of the coefficients of $\Pi_0,\dots,\Pi_s$ divides
$\mathsf N_s$ for $1\le s\le40$.  The bound \eqref{e5:Ns} is far from
optimal: the logarithm of that least common denominator is about $2.2\,s$
at $s=40$, against about $29.5\,s$ for $\log\mathsf N_s$.  These are
computations; the proof does not use them.  The scripts are provided as
ancillary files, in the folder \texttt{ancillary}, with a file
\texttt{README.txt} that lists the commands.
\end{remark}

\subsection{A good chart, including \texorpdfstring{$p=2$}{p = 2}}
\label{subsec:chart}

Fix a finite unramified extension $F$ of $\Q_p$ containing $\Q_{p^2}$, to
be enlarged once in Lemma~\ref{lem:anchor}, and put $R=\cO_F=W(\kappa)$,
$\kappa$ finite, and $\cE_R=\cE\otimes R$.  For a parameter $\lambda$ let
\[
  \cS_\lambda\colon\ \begin{cases}y^2=x(x-1)(x-\lambda),&p\ne2,\\
  y^2+\lambda xy+y=x^3,&p=2.\end{cases}
\]
For $p\ne2$ this is an elliptic scheme over $R$ when $\lambda$ and
$\lambda-1$ are units.  For $p=2$ the discriminant and the $j$-invariant are
\begin{equation}\label{e5:jS}
  \Delta(\lambda)=\lambda^3-27,\qquad
  j_\cS(\lambda)=\frac{\lambda^3(\lambda^3-24)^3}{\lambda^3-27},
\end{equation}
so $\cS_\lambda$ is an elliptic scheme over $R$ when $\lambda\in R$ and
$\lambda^3-27\in R^\times$.  We write $\mathcal V\subset\mathbb A^1_R$ for
the open subscheme where these conditions hold.

\begin{lemma}\label{lem:anchor}
After enlarging $F$ there are $\lambda_0\in\mathcal V(R)$ and an isomorphism
$\mu_0\colon\cE_R\to\cS_{\lambda_0}$ of elliptic schemes.  For $p=2$ one
can take $F\supseteq\Q_4=\Q_2(\sqrt{-3})$ and $\lambda_0=0$.
\end{lemma}

\begin{proof}
For $p$ odd, the $2$-torsion of $\cE$ is finite \'etale, so after an
unramified extension it is rational; a Weierstrass equation $y^2=(x-e_1)
(x-e_2)(x-e_3)$ over $R$ has unit differences $e_i-e_k$, and after a further
unramified extension $e_2-e_1$ has a square root, which gives the Legendre
form.  For $p=2$ we have $N=3$ and $E$ is the Fermat cubic, which is
isomorphic over $\Q$ to $y^2=x^3-432$; the curve $\cS_0\colon y^2+y=x^3$,
with $\Delta=-27$ and $j=0$, becomes $Y^2=X^3+16$ with $Y=8y+4$, $X=4x$.
Since $-432=(\sqrt{-3})^6\cdot16$, the two are isomorphic over
$\Q(\sqrt{-3})\subset\Q_4$, and an isomorphism of the generic fibres of two
elliptic schemes over $R$ extends to the schemes.
\end{proof}

At $p=2$ the $3$-torsion of $E$ is then rational over $\Q_4$, since the
Frobenius of $\mathbb F_4$ acts on it as $\pi^2=-2\equiv1\pmod3$.

\begin{lemma}\label{lem:lift}
Let $\varrho\ge1$, and let $\cB$ be an elliptic scheme over $R$ with an
isomorphism $\cB\otimes R/p^\varrho\cong\cS_{\lambda_0}\otimes R/p^\varrho$.
Then $\cB\cong\cS_\lambda$ over $R$ for some $\lambda\in\lambda_0+p^\varrho R$.
\end{lemma}

\begin{proof}
For an elliptic scheme over $R$ the modules $H^0(\cB,\cO(mO))$, $m\ge1$, are
free of rank $m$ and commute with base change \cite[Theorem~14.5(1)--(2), p.~33]{MC248}.
Lift the images of the coordinates $x,y$ of $\cS_{\lambda_0}$ to sections of
$\cO(2O)$ and $\cO(3O)$ over $R$.  Since $1,x,y,x^2,xy,x^3$ reduce to a basis
of $H^0(\cO(6O))$ modulo $p$, they form a basis over $R$, and $y^2$ is an
$R$-combination of them: a Weierstrass equation whose leading coefficient
$c\equiv1$ and whose other coefficients are congruent to those of
$\cS_{\lambda_0}$ modulo $p^\varrho$.  Substituting $x\mapsto x/c$,
$y\mapsto y/c$ in the equation (that is, taking $cx$, $cy$ as the new
coordinates) and multiplying by $c^2$ makes $c=1$ without changing the
reductions.  For $p$ odd, complete the square
(a change congruent to the identity), lift the three simple roots of the
cubic by Hensel's lemma to $e_1\equiv0$, $e_2\equiv1$, $e_3\equiv\lambda_0$
modulo $p^\varrho$, take the square root of $e_2-e_1\equiv1$ that is
$\equiv1$, and get $\lambda=(e_3-e_1)/(e_2-e_1)\equiv\lambda_0$.  For $p=2$,
lift the section $(0,0)$ of order $3$ of $\cS_{\lambda_0}\otimes R/2^\varrho$
to a section $P$ of the finite \'etale group $\cB[3]$, translate $P$ to
$(0,0)$ and shear $y$ so that the tangent there is $y=0$ (both changes are
congruent to the identity, and the shear uses that the coefficient of $y$
is a unit).  A point of order three is a flex, so the equation becomes
$y^2+a_1xy+a_3y=x^3$ with $a_3\equiv1$; the cube root $\upsilon\equiv1$ of
$a_3$ exists by Hensel's lemma, and $(x,y)\mapsto(\upsilon^2x,\upsilon^3y)$
gives $\cS_\lambda$ with $\lambda=a_1/\upsilon\equiv\lambda_0$.
\end{proof}

\emph{The Legendre coordinate.}  For $p$ odd put $z(\lambda)=\lambda$ and
let $\psi_\lambda\colon\cS_\lambda\to\cL_{z(\lambda)}$ be the identity.  For
$p=2$, with $\lambda_0=0$, put $Y=y+(\lambda x+1)/2$, so that $Y^2=x^3+
(\lambda x+1)^2/4=(x-r_1)(x-r_2)(x-r_3)$.  On a small disc about $0$ in
$\Cp$ choose analytic branches $r_1(\lambda),r_2(\lambda),r_3(\lambda)$ of
the roots, which are distinct at $\lambda=0$, and an analytic branch
$\varsigma(\lambda)$ of $(r_2-r_1)^{1/2}$, and put
\begin{equation}\label{e5:zlambda}
  z(\lambda)=\frac{r_3-r_1}{r_2-r_1},\qquad
  \psi_\lambda(x,y)=\Bigl(\frac{x-r_1}{r_2-r_1},\frac Y{\varsigma^3}\Bigr)
  \colon\cS_\lambda\xrightarrow{\ \sim\ }\cL_{z(\lambda)} .
\end{equation}
The $j$-invariant of $\cL_z$ is $j_\cL(z)=256(1-z+z^2)^3/(z^2(1-z)^2)$, so
$j_\cL(z(\lambda))=j_\cS(\lambda)$.  At $\lambda=0$ the left side vanishes
to order $3\,\ord_0(z(\lambda)-z(0))$, since $z(0)$ is a simple root of
$1-z+z^2$, and the right side to order $3$ by \eqref{e5:jS}; so
$z'(0)\ne0$ and $z$ is an analytic coordinate near $0$.  In both cases
$z_0:=z(\lambda_0)\ne0,1$.

Let $Y$ be the solution of \eqref{eq:conn}, $A=-B_0$, with $Y(z_0)=1$.
Choose $R_0\in|\Cp^\times|$ such that $0,1\notin D(z_0,R_0)$ and $Y$ is
given by a power
series in $z-z_0$ converging on $D(z_0,R_0)$; this is possible because the
equation is nonsingular at $z_0$.  Then choose $0<r_0<R_0$ and an integer
$\varrho\ge2$ such that for $\lambda\in\lambda_0+p^\varrho R$ the branches
above are defined and $|z(\lambda)-z_0|_p\le r_0$.  For such $\lambda$ the
special fibre of $\cS_\lambda$ is $\overline S:=\cS_{\lambda_0}\otimes
\kappa$; we write $\iota_\lambda$ for the isomorphism (a) of the cited
theorem for $\cS_\lambda$, after inverting $p$.

\begin{lemma}\label{lem:transport}
For $\lambda\in\lambda_0+p^\varrho R$, $Y(z(\lambda))$ is the matrix, in the
frames $(e_1,e_2)$ at $z_0$ and at $z(\lambda)$, of
\[
  (\psi_\lambda^*)^{-1}\circ\iota_\lambda\circ\iota_{\lambda_0}^{-1}\circ
  \psi_{\lambda_0}^*\colon H^1_{\mathrm{dR}}(\cL_{z_0})\to
  H^1_{\mathrm{dR}}(\cL_{z(\lambda)}) .
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:legendre} the columns of $Y(z)$ are the coordinates at $z$
of the horizontal sections with values $e_1,e_2$ at $z_0$, so $Y(z)$ is the
matrix of the horizontal transport of the Gauss--Manin connection of $\cL$
from $z_0$ to $z$.  The isomorphisms $\psi_\lambda$ form an isomorphism of
families over the $\lambda$-disc (for $p=2$, pulled back along the finite
cover defined by the roots and the square root), so $\psi^*$ intertwines the
Gauss--Manin connections and their transports.  By (c) of the cited
theorem, the transport of $\cS$ from $\lambda_0$ to $\lambda$ is
$\iota_\lambda\iota_{\lambda_0}^{-1}$.
\end{proof}

All the data chosen so far (the curve, $F$, $\lambda_0$, $\mu_0$, the
Legendre coordinate, $R_0$, $r_0$ and $\varrho$) are fixed before the
sample is chosen.

\subsection{Cyclic quotients of \texorpdfstring{$E$}{E}}
\label{subsec:quotients}

\begin{lemma}\label{lem:rational}
Let $n\ge1$ with $p\nmid n$.  Every subgroup $C\subset E[n](\Qbar)$ is stable
under $\Gal(\Qpbar/F)$.  In particular its field of definition
$K_C\subset\Qbar$ embeds in $F$, and the quotient isogeny $E\to E/C$ extends
to an isogeny $q_C\colon\cE_R\to\cA_C=\cE_R/C$ of elliptic schemes.
\end{lemma}

\begin{proof}
Since $\cE$ has good reduction, $E[n]$ is unramified at $p$ and is
identified with $\widetilde E[n](\overline{\mathbb F}_p)$, compatibly with
Frobenius, by the criterion of N\'eron, Ogg and Shafarevich
\cite[\S1, Theorem~1]{ST68}.  The group $\Gal(\Qpbar/F)$ acts through the powers of
the Frobenius of $F$, which acts on $\widetilde E[n]$ as
$\pi^{[F:\Q_p]}=(-p)^{[F:\Q_p]/2}$, a scalar, because $[F:\Q_p]$ is even.
So every subgroup is stable; it extends to a finite \'etale subgroup scheme
of $\cE_R[n]$, and the quotient is an elliptic scheme \cite[Theorem~2.2.4(i),(iii),(iv)]{Ces17}.
\end{proof}

This is the only place where the hypothesis $p\equiv-1\pmod N$ enters the
construction of the sample.  For ordinary reduction no power of the
Frobenius endomorphism is a rational integer: if one were an integer $m$,
the same power of the dual isogeny, the Verschiebung, would also be $m$,
which is that power of the Frobenius, hence purely inseparable of degree greater than $1$, whereas the
Verschiebung of an ordinary elliptic curve is separable.  So the Frobenius
does not act
on the prime-to-$p$ torsion through a scalar, and a closed disc of radius
less than $1$ inside an ordinary residue disc of the $j$-line contains only
finitely many CM points \cite[Corollary~B, p.~1242]{HMRL20}.

Let
$\mathfrak c(n)=n\prod_{\ell\mid n}(1+1/\ell)$ be the number of cyclic
subgroups of order $n$ of $(\Z/n\Z)^2$.

\begin{proposition}\label{prop:count}
There are constants $c,C>0$ such that for every large $T$ there are at
least $cT^2$ cyclic subgroups $C\subset E[n]$, with $T/2\le n\le T$ and
$(n,6p)=1$, such that the curves $E/C$ are pairwise non-isomorphic over
$\Qbar$ and, for each of them,
\[
  [K_C:\Q]\le CT,\qquad h\bigl(j(E/C)\bigr)\le C\log T .
\]
\end{proposition}

\begin{proof}
\emph{Conductors.}  From $\sum_{n\le T}\mathfrak c(n)/n=\sum_{n\le T}
\sum_{d\mid n}\mu^2(d)/d\le\zeta(2)T$, Markov's inequality, and the fact that
a fixed positive proportion of $[T/2,T]$ is prime to $6p$, there is a
constant $\mathsf A$ such that $\gg T$ integers $n\in[T/2,T]$ satisfy
$(n,6p)=1$ and $\mathfrak c(n)\le\mathsf An$.  For them
$\varphi(n)\mathfrak c(n)/n^2=\prod_{\ell\mid n}(1-\ell^{-2})\ge1/\zeta(2)$,
so $\varphi(n)\ge n/(\mathsf A\zeta(2))$.

\emph{Degrees.}  The group $\Gal(\Qbar/\Q)$ permutes the $\mathfrak c(n)$
cyclic subgroups of order $n$, so $[K_C:\Q]\le\mathfrak c(n)\le\mathsf An$.

\emph{Primitive subgroups.}  As $\End(E_{\Qbar})=\cO$ and $\cO$ is
principal, $E(\C)\cong\C/\cO$ for a complex embedding.  For $\upsilon\in
(\cO/n\cO)^\times$ the subgroup generated by $\upsilon/n$ is cyclic of order
$n$, with quotient lattice $\Lambda_\upsilon=\cO+\Z\,\upsilon/n$, and two
such subgroups coincide exactly when the classes of $\upsilon$ agree modulo
$(\Z/n\Z)^\times$.  Their number is
$\mathfrak c_0(n)=|(\cO/n\cO)^\times|/\varphi(n)=n\prod_{\ell\mid n}
(1-\chi_K(\ell)/\ell)\ge\varphi(n)$, where $\chi_K$ is the quadratic
character of $K$ (no prime dividing $n$ ramifies in $K$).  Since $\upsilon$
is a unit modulo $n$, $\cO\Lambda_\upsilon=\frac1n\cO$ and
$[\cO\Lambda_\upsilon:\Lambda_\upsilon]=n^2/n=n$.  If $\gamma\Lambda_
\upsilon=\Lambda_{\upsilon'}$ for some $\gamma\in\C^\times$, with $\upsilon'$
of level $n'$, then $\cO\Lambda_{\upsilon'}=\gamma\cO\Lambda_\upsilon$, so
$n'=n$ by the index, and then $\gamma\cO=\cO$, so $\gamma\in\cO^\times$.
Hence each isomorphism class of curves $E/C$ with $C$ primitive, over all
$n$, occurs at most $|\cO^\times|\le6$ times.

\emph{Heights.}  The numbers $j(E/C)$, $|C|=n$ cyclic, are the roots, with
multiplicity, of the classical modular polynomial $\Phi_n(j(E),Y)$, which
is monic with integer coefficients \cite[Theorem~6.1 and Lemma~8.5, pp.~88--89, 99]{MilMF}; as $j(E)\in\Z$, they form a
Galois-stable multiset of algebraic integers, and
\begin{equation}\label{e5:hsum}
  \sum_{|C|=n}h\bigl(j(E/C)\bigr)=\sum_{|C|=n}\log^+\bigl|j(E/C)\bigr|
\end{equation}
at one complex embedding.  Let $L_C=n\Lambda_C\subset\cO$, a sublattice of
index $n$ (distinct $C$ give distinct $L_C$), and let $m(L)$ be the length
of a shortest nonzero vector of $L$.  Reducing a basis and using that
$q\,j(q)$ is bounded on $\operatorname{Im}\tau\ge\sqrt3/2$ gives
$\log^+|j(L)|\le C+Cn/m(L)^2$, and $m(L)\le C\sqrt n$.  Write a shortest
vector of $L$ as $d\varpi$ with $\varpi\in\cO$ primitive; then $d\mid n$,
$L\cap\Q\varpi=\Z d\varpi$, and completing $\varpi$ to a basis $\varpi,w$ of
$\cO$, $L=\Z d\varpi+\Z(b\varpi+(n/d)w)$ with $b\bmod d$.  Counting these
lattices by $(d,\varpi)$ gives
\[
  \sum_{[\cO:L]=n}\frac1{m(L)^2}\le\sum_{d\mid n}\frac1d
  \sum_{\substack{\varpi\text{ primitive}\\0<|\varpi|\le C\sqrt n/d}}
  \frac1{|\varpi|^2}\le C\log(2n)\sum_{d\mid n}\frac1d ,
\]
and $\sum_{d\mid n}1/d\le n/\varphi(n)\le\zeta(2)\,\mathfrak c(n)/n\le
\mathsf A\zeta(2)$ for our $n$.  With \eqref{e5:hsum} this gives
$\sum_{|C|=n}h(j(E/C))\le Cn\log(2n)$.  Since there are at least
$n/(\mathsf A\zeta(2))$ primitive subgroups, at least half of them satisfy
$h(j(E/C))\le C\log(2n)$.  Discarding repetitions of the $j$-invariant
(at most six each) and summing over the $\gg T$ admissible $n$ gives the
claim.
\end{proof}

\subsection{Return to one disc}
\label{subsec:return}

\begin{proposition}\label{prop:sample}
There are constants $c_0',c_1',c_2',c_3'>0$ such that for every large $X$
there are pairwise distinct algebraic numbers $z_1,\dots,z_M$, with
$c_0'X^2\le M\le c_1'X^2$, and for each $i$ an isogeny
$\mu_i\colon\cE_R\to\cS_{\lambda_i}$ over $R$ of degree prime to $p$, such
that
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\lambda_i\in\lambda_0+p^\varrho R$ and $z_i=z(\lambda_i)$, so
  $|z_i-z_0|_p\le r_0$;
\item $h(z_i)\le c_3'\log X$;
\item $z_i$ and the isogeny $\psi_{\lambda_i}\circ\mu_i\colon E\to\cL_{z_i}$
  of generic fibres are defined over a number field $L_i'$ with
  $[L_i':\Q]\le c_2'X$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Types.}  There are finitely many isomorphism classes of elliptic
curves over the finite local ring $R/p^\varrho R$: each has a Weierstrass
equation, as in the proof of Lemma~\ref{lem:lift}.  Let $\mathcal J$ be the
set of classes of the reductions $\cA_C\otimes R/p^\varrho$, for all cyclic
$C\subset E[n]$ with $(n,6p)=1$, and for each $\nu\in\mathcal J$ fix one such
$C_\nu$, of order $n_\nu$, with quotient $q_\nu\colon\cE_R\to\cA_\nu$.  The
kernel $\cK_\nu$ of the dual isogeny $\hat q_\nu$ is finite \'etale and
geometrically cyclic of order $n_\nu$.  These choices do not depend on $X$.

\emph{The return.}  Let $C$ be one of the subgroups of
Proposition~\ref{prop:count}, with $T=X$, of type $\nu$, and fix an
isomorphism $\vartheta_C\colon\cA_C\otimes R/p^\varrho\to\cA_\nu\otimes
R/p^\varrho$.  The finite \'etale subgroup $\vartheta_C^{-1}(\cK_\nu\otimes
R/p^\varrho)$ lifts uniquely to a finite \'etale subgroup $\cK_C\subset
\cA_C[n_\nu]$ over $R$, because $R$ is complete \cite[\S18.3]{EGA4}.  Let
$q'_C\colon\cA_C\to\cB_C=\cA_C/\cK_C$.  As quotients commute with base
change,
\[
  \cB_C\otimes R/p^\varrho\cong(\cA_\nu/\cK_\nu)\otimes R/p^\varrho\cong
  \cE_R\otimes R/p^\varrho\cong\cS_{\lambda_0}\otimes R/p^\varrho,
\]
by $\vartheta_C$, by $\hat q_\nu$ and by $\mu_0$.  By Lemma~\ref{lem:lift}
there is an isomorphism $\cB_C\cong\cS_{\lambda_C}$ with $\lambda_C\in
\lambda_0+p^\varrho R$, and we let $\mu_C\colon\cE_R\to\cS_{\lambda_C}$ be
$q'_Cq_C$ followed by it; its degree $nn_\nu$ is prime to $p$.

\emph{Distinctness.}  Let $A_C=E/C$ and let $B_C$ be the generic fibre of
$\cB_C$.  Over $\Qbar$, $A_C$ is the quotient of $B_C$ by a cyclic subgroup
of order $n_\nu$ (the kernel of the dual of $q'_C$).  So for a fixed type
$\nu$ and a fixed value of $j(B_C)$ the curve $A_C$ lies in at most
$\mathfrak c(n_\nu)$ isomorphism classes over $\Qbar$.  Since the $A_C$ are
pairwise non-isomorphic, each value of $j(B_C)$ arises at most
$\sum_{\nu\in\mathcal J}\mathfrak c(n_\nu)$ times, a bound independent of
$X$.  Discarding repetitions leaves $\gg X^2$ curves
$\cB_C$ with distinct $j$-invariants; at most $\zeta(2)X^2$ cyclic subgroups
of order at most $X$ exist, which gives the upper bound for $M$.

\emph{Heights.}  $\Phi_{n_\nu}(j(A_C),j(B_C))=0$, a monic equation for
$j(B_C)$ from finitely many fixed polynomials, so $h(j(B_C))\le
C(1+h(j(A_C)))=O(\log X)$ \cite[Lemma~3.8(3) and Remarks~3.9--3.10]{BSS}.  Since $j_\cL(z_C)=j(B_C)$ for
$z_C=z(\lambda_C)$ and $j_\cL$ has degree $6$, $6h(z_C)=h(j(B_C))+O(1)$
\cite[\S3.4, p.~98, before Remark~3.21]{Sil07}, so $h(z_C)=O(\log X)$.
The $z_C$ are distinct because the $j(B_C)$ are.

\emph{Degrees.}  The subgroup $\cK_C\otimes F$ is a cyclic subgroup of
order $n_\nu$ of $A_C$, defined over an extension $K'_C$ of $K_C$ of degree
at most $\mathfrak c(n_\nu)$, which embeds in $F$ because $\cK_C$ is
defined over $R$.  Then $j_\cS(\lambda_C)=j(B_C)$ bounds the degree of
$\lambda_C$ over $K'_C$ by $12$; an isomorphism $B_C\cong\cS_{\lambda_C}$
over $\Qbar$ is one of at most $6$, so it is defined over an extension of
degree at most $6$; and for $p=2$ the roots and the square root in
\eqref{e5:zlambda} add a degree at most $12$.  So $z_C$ and
$\psi_{\lambda_C}\mu_C$ are defined over a field $L'_C$ with
$[L'_C:\Q]\le CX$.  Enumerating the retained $C$ as $i=1,\dots,M$ gives the
proposition, with (a) from the choice of $\varrho$.
\end{proof}

The constants are chosen in this order: the curve, $F$ and the anchor; the
Legendre chart, the discs and $\varrho$; the types and their
representatives; and only then $X$.

\subsection{The observation maps and the transcendence of
\texorpdfstring{$\xi$}{xi}}
\label{subsec:trans}

For each $i$ let $\fM_i$ be the matrix of $(\psi_{\lambda_i}\mu_i)^*\colon
H^1_{\mathrm{dR}}(\cL_{z_i})\to H^1_{\mathrm{dR}}(E)$ from the frame
$(e_1,e_2)$ at $z_i$ to the basis $(\omega,\eta)$, and $\fM_0$ the matrix of
$(\psi_{\lambda_0}\mu_0)^*$.  These matrices are algebraic and invertible,
with entries in $L_i'$ and in a fixed number field respectively.

\begin{lemma}\label{lem:observation}
For each $i$ there are $c_i,d_i\in K$ with
\begin{equation}\label{e5:obs}
  Y(z_i)=\fM_i^{-1}\bigl(\mathsf D(c_i)+\mathbf F(\xi)\,\mathsf D(d_i)\bigr)
  \fM_0 .
\end{equation}
\end{lemma}

\begin{proof}
Let $\iota_E$ be the isomorphism (a) for $\cE_R$, and $\bar\mu_i\colon
\widetilde E_\kappa\to\overline S$ the reduction of $\mu_i$; $\bar\mu_0$ is
an isomorphism.  By (a), $\mu_i^*=\iota_E\,\bar\mu_i^*\,\iota_{\lambda_i}^
{-1}$.  By Lemma~\ref{lem:transport},
\[
  \fM_iY(z_i)=\operatorname{Mat}\bigl(\mu_i^*\psi_{\lambda_i}^*\,
  (\psi_{\lambda_i}^*)^{-1}\iota_{\lambda_i}\iota_{\lambda_0}^{-1}
  \psi_{\lambda_0}^*\bigr)
  =\operatorname{Mat}\bigl(\iota_E\,\bar\mu_i^*(\bar\mu_0^*)^{-1}
  \iota_E^{-1}\bigr)\,\fM_0 ,
\]
using $\iota_{\lambda_0}^{-1}=(\bar\mu_0^*)^{-1}\iota_E^{-1}\mu_0^*$.  Here
$\bar\mu_i^*(\bar\mu_0^*)^{-1}=\gamma_i^*$ for the endomorphism
$\gamma_i=\bar\mu_0^{-1}\circ\bar\mu_i$ of $\widetilde E_\kappa$.  By
Lemma~\ref{lem:Frob}, $\gamma_i=c_i+d_i\pi$ with $c_i,d_i\in K$, and
Lemma~\ref{lem:xi} gives the matrix \eqref{e5:real}.
\end{proof}

Define, for $u$ in $\mathbb G_m=\{(u,u')\in\mathbb A^2:uu'=1\}$,
\[
  y_i(u)=\fM_i^{-1}\bigl(\mathsf D(c_i)+\mathbf F(u)\,\mathsf D(d_i)\bigr)
  \fM_0 .
\]
Its entries are linear combinations of $1,u,u'=u^{-1}$ with coefficients in
$L_i'K$.  Since $\det(\mathsf D(c)+\mathbf F(u)\mathsf D(d))=c\bar c+pd\bar
d$ does not depend on $u$, $\det y_i$ is constant, and it equals
$\det Y(z_i)=1$ at $u=\xi$; so $y_i$ maps $\mathbb G_m$ to $\SL_2$, and
$Y(z_i)=y_i(\xi)$.

\begin{proposition}\label{prop:xitrans}
The number $\xi$ is transcendental.
\end{proposition}

\begin{proof}
Suppose that $\xi\in\Qbar$.  We verify the hypotheses of
Theorem~\ref{thm:interp} with $t=0$ and $b=3$.  Let $L$ be a number field
containing $K$, the entries of $\fM_0$, and $\xi$; let
$Z=\{(\xi,\xi^{-1})\}\subset\mathbb A^2$ and $\alpha=(\xi,\xi^{-1})$; let
$P_i=z_i$, $L_i=LL_i'$, and $y_i$ restricted to $Z$.

\smallskip
\begin{center}
\small
\begin{tabular}{@{}p{0.36\linewidth}p{0.58\linewidth}@{}}
\toprule
Hypothesis & Where it holds \\
\midrule
Setting of \S\ref{subsec:setting} & $C=\mathbb P^1_L$, $z$ the
  coordinate, $\Delta=(\infty)$, $G=\SL_2\subset\GL_2$, $b=3$,
  $A=-B_0\in\mathfrak{sl}_2(\Q(z))$, $S=\{0,1,\infty\}$
  (Lemma~\ref{lem:legendre}) \\
\ref{H:mon} monodromy & Zariski closure $\SL_2$
  (Lemma~\ref{lem:legendre}) \\
\ref{H:disc} disc and solution & $\cD=D(z_0,R_0)$, $Y(z_0)=1$, $Y$
  $\SL_2$-valued and convergent on $\cD$; $r_0<R_0$
  (\S\ref{subsec:chart}) \\
\ref{H:TG} Taylor growth & Proposition~\ref{prop:TGLeg}, at every
  algebraic point of $U$, hence at all conjugates of the $z_i$ \\
\ref{H:sample}(a) number of points & $c_0'X^2\le M\le c_1'X^2$ for every
  $X\ge X_0$ (Proposition~\ref{prop:sample}); take
  $\mathcal X=[\max(X_0,3),\infty)$ and $c_0=c_0'$, since
  $X^2/\log X\le X^2$ for $X\ge3$ \\
\ref{H:sample}(b) heights & $h(z_i)\le c_3'\log X$ \\
\ref{H:sample}(c) the maps $y_i$ & polynomials of degree $\le1$ in $u,u'$,
  no denominator; coefficients in $L_i\supseteq L(z_i)$,
  $[L_i:L]\le c_2'X$ \\
\ref{H:sample}(d) values & $Y(z_i)=y_i(\alpha)$
  (Lemma~\ref{lem:observation}) \\
\ref{H:sample}(e) and distinctness & $z_i\ne0,1,\infty$ because
  $|z_i-z_0|_p\le r_0<R_0$; the $z_i$ are pairwise distinct \\
$Z$ and $\alpha$ & $Z$ is a point over $L$, of dimension $t=0$, and
  $\alpha$ lies in no proper closed subvariety of $Z$ \\
\bottomrule
\end{tabular}
\end{center}
\smallskip

\noindent
The constants are independent of $X$, and none is required for the heights
of the coefficients of the $y_i$.  Theorem~\ref{thm:interp} gives $0=3t\ge
b=3$, a contradiction.
\end{proof}

The contradiction is the case $t=0$ of Theorem~\ref{thm:interp}, and it
has room to spare: with $t=0$ the final inequality of
Section~\ref{subsec:proofinterp} reads $M\le CX(\log X)^2$, while
Proposition~\ref{prop:sample} gives $M\ge c_0'X^2$, a margin of a factor of
order $X/(\log X)^2$.  For the true value of $\xi$, the Zariski closure of
$(\xi,\xi^{-1})$ is $\mathbb G_m$, $t=1$, and $3t=b$; that equality is not
used, and shows only that the sample of this section, like that of
Remark~\ref{rem:sharp}, attains the bound of Theorem~\ref{thm:interp}.

\subsection{End of the proof}
\label{subsec:endproof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:main}}]
By Proposition~\ref{prop:xitrans}, $\xi$ is transcendental.  By
Proposition~\ref{prop:xigamma}, $\xi$ is a nonzero algebraic multiple of
$\Gp(1/3)^3$ if $N=3$ and of $\Gp(1/4)^2$ if $N=4$ (the factor
$\Gp(1/2)$ is algebraic, since its square is $\pm1$).  Hence $\Gp(1/3)$,
respectively $\Gp(1/4)$, is transcendental.  The last assertion of
Theorem~\ref{thm:main} follows from \eqref{e5:refl}, as explained after
its statement.
\end{proof}

\begin{remark}\label{rem:comp2}
For $(N,p)\in\{(3,2),(3,5),(3,11),(3,17),(4,3),(4,7),(4,11),(4,19)\}$ and
$32$ values of $r$ in all ($r\le9$ for $p=2$), we have checked by exact
$p$-adic arithmetic that $v_p(\mathfrak a_r)=v_p(\mathfrak b_r)=r$, that the
identity of Lemma~\ref{lem:valuations} holds, and that $p\,\mathfrak a_r/
\mathfrak b_r$ agrees with $-pa\Gp(\beta)\Gp(a)/\Gp(1-a)$ modulo
$p^{2r+2}$, within the working precision; this is better than the bound
$r+1-\nu_0$ used above.  In these cases $\varepsilon_3=1$
($p=2,5,11,17$), $\varepsilon_4=-1$ ($p=3,11,19$), $\varepsilon_4=1$
($p=7$) and $\Gp(1/2)^2=1$, modulo the working precision.  These
computations check the arithmetic of Lemma~\ref{lem:valuations} and
Proposition~\ref{prop:xigamma}; they do not check
Lemma~\ref{lem:congruence}, and the proof does not use them.  The script
is among the ancillary files of Remark~\ref{rem:comp1}.
\end{remark}

\begin{remark}\label{rem:andreperiods}
Let $M=\End(h^1(E))$.  Following Andr\'e \cite{And03} and Ancona and
Fr\u{a}\c{t}il\u{a} \cite{AF25}, the $p$-adic periods of $M$ are the
coefficients of the matrices of the endomorphisms of the reduction of $E$,
acting on crystalline cohomology, in a basis of $H^1_{\mathrm{dR}}(E/\Q)$
\cite[Example~2.2.10]{Fra26}.  For a CM elliptic curve over $\Q$
with good supersingular reduction these periods have transcendence
degree at most $1$.  In the case unramified in the CM field the
expectation is equality \cite[Example~5.13]{AF25},
\cite[Example~2.2.10]{Fra26}.  The general conjecture has a
motivic unramifiedness hypothesis
\cite[Definition~2.2.21 and Conjecture~2.2.24]{Fra26}.
For the curves $E$ of this section, $(\omega,\eta)$ is a basis of
$H^1_{\mathrm{dR}}(E/\Q)$, and by Lemmas~\ref{lem:Frob} and~\ref{lem:xi}
these matrices are the matrices \eqref{e5:real}; their coefficients
generate the field $\Qbar(\xi)$ over $\Qbar$ (the matrix of the Frobenius
endomorphism alone already does).  By Proposition~\ref{prop:xitrans} this
field has transcendence degree $1$.  So for $E\colon x^3+y^3=1$ at the
primes $p\equiv2\pmod3$, and for $E\colon y^2=1-x^4$ at the primes
$p\equiv3\pmod4$, the transcendence degree of the $p$-adic periods of $M$
is $1$, as predicted.
\end{remark}

\section{Relative comparison coefficients of CM abelian varieties}
\label{sec:relative}

Throughout this section $K\subset\Qbar$ is a Galois CM field of degree
$2d$, unramified at $p$, with $\Gamma$, $s$, $c$ as in the introduction, and
we assume
\begin{equation}\label{eq:A1}
  s^a=c\quad\text{for some }a\ge1 .
\end{equation}

\subsection{Inputs}
We use the following published results.
\begin{enumerate}[label=(I\arabic*)]
\item\label{I:CM} \emph{Complex multiplication} \cite{ST61,Shi98,Lan83}, \cite[pp.~25--26, Proposition~3.12 and Corollary~7.10]{MilCM}.
  For every CM type $\Phi$ of $K$ there is an abelian variety over a
  number field with $\cO_K\to\End(A)$ of type $\Phi$, carrying a
  polarization of degree prime to $p$ whose Rosati involution induces $c$
  on $K$ \cite[Ch.~1]{Lan83}; it has potentially good reduction everywhere
  \cite[\S5, Theorem~6(a), p.~503]{ST68}.  Two
  abelian varieties of dimension $d$ with complex multiplication by $K$ of
  the same type are isogenous over $\Qbar$ by a $K$-linear isogeny, and if
  the types differ there is no nonzero $K$-linear homomorphism between them
  over $\Qbar$.  The de Rham cohomology $H^1_{\mathrm{dR}}(A/F)\otimes_F
  \Qbar$ is the sum of the lines $\ell_\tau$ on which $K$ acts through
  $\tau\in\Gamma$, and $\ell_\tau\subset\Fil^1$ if and only if
  $\tau\in\Phi$.

Here are the integral and rank-one details of \ref{I:CM}.
Use the lattice $\cO_K$ in the complex torus for $\Phi$ and the
Riemann form $\operatorname{Tr}_{K/\Q}(\eta x\bar y)$, with
$\bar\eta=-\eta$ and the signs prescribed by positivity
\cite[(24), p.~26]{MilCM}. Choose $\eta$ to be a unit
above $p$. Locally at a split place one can use $(1,-1)$, and in an
unramified quadratic extension one can take the difference of an
element and its conjugate with distinct residues, also at $2$.
Weak approximation in the anti-invariant line over $K^+$ gives the
signs and these unit conditions simultaneously. Clearing denominators
by a positive integer prime to $p$ makes the form integral. Unramified
trace duality makes it perfect at $p$. The CM classification and
descent in \cite[Propositions~3.12, 3.17 and Corollary~7.10]{MilCM}
give a model over $\Qbar$, and the finite data descend to a number
field. The rational homology has rank one over $K$, so a nonzero
$K$-linear map is invertible and can be a Hodge map only for equal
types with the embeddings fixed. For equal types a $K$-linear
identification preserves the Hodge structures and, after clearing
denominators, gives an isogeny. Pulling a polarization back along such
an isogeny also supplies a polarization inducing $c$ on any original
lift, without a degree assertion for that pullback.
\item\label{I:PEL} \emph{Unitary and modular curves.}
For $d\ge2$ fix an integral PEL datum
$(\cO_K,c,\Lambda,\psi,h_0)$ as in
\cite[Definition~1.2.1.3]{LanRev}. Here $\Lambda$ is a full
$\cO_K$-lattice in a two-dimensional $K$-space,
$\psi$ is an integral nondegenerate alternating form valued in
$\Z(1)$ with
$\psi(ax,y)=\psi(x,\bar a y)$, and $h_0$ is a compatible polarized
Hodge structure of abelian type on homology. Write $\Lambda^\#$
for the dual lattice for $\psi$. Require $p\nmid[\Lambda^\#:\Lambda]$.
The multiplicities $m_\tau$ on the complex tangent space of the datum
satisfy $m_\tau+m_{c\tau}=2$, with $(1,1)$ at one pair and $(2,0)$
or $(0,2)$ at every other pair.

Fix $n\ge3$ prime to $p$. We use the fine moduli problem
\cite[Definitions~1.3.4.1, 1.3.6.1--2 and 1.4.1.2]{LanRev}
of abelian schemes of dimension $2d$ with $\cO_K$-action, a
prime-to-$p$ polarization inducing $c$ by Rosati, and integral
principal level $n$ of this datum. We impose the determinant condition
on the Lie algebra. In a splitting ring the characteristic polynomial
of the universal element $a$ of $\cO_K$ is
$\prod_\tau(T-\tau(a))^{m_\tau}$, as a polynomial identity in
the coordinates of $a$. The level consists of an $\cO_K$-linear
identification $\alpha_n\colon\Lambda/n\Lambda\to A[n]$ and an
identification $\nu_n$ of the pairing targets carrying $\psi$ to the
Weil pairing. It must be symplectic-liftable in the sense of the
cited definition. Over a locally noetherian base this can be tested
at each geometric point by lifting the pair to an integral
prime-to-$p$ Tate-module isomorphism with its identification of
pairing targets \cite[Lemmas~1.3.6.5--6]{LanRev}. This fixes the
geometric polarization type, of degree $[\Lambda^\#:\Lambda]$
\cite[Remark~1.3.6.3]{LanRev}.

The representing scheme is a smooth projective relative curve, possibly
disconnected, over the ring of integers of the reflex field localized
at the primes over $p$. It carries the universal abelian scheme and
its Hodge line is ample. The reflex field is contained in $K$.
Each complex component is an arithmetic quotient of the upper half
plane for the unitary group of its own polarized rational homology.
On first homology the monodromy is the lattice action, and on first
cohomology it is the dual action.

Indeed, the multiplicities are indexed by embeddings into the Galois
field $K$, so the determinant data and hence the reflex field are
defined over a subfield of $K$ \cite[Definition~1.2.5.4]{LanRev}.
The order is maximal, giving Condition~1.4.3.10 there. The datum is
unitary with no factor of type~D, so $I_{\rm bad}=1$. Since
$p\nmid n\,|\operatorname{disc}K|\,[\Lambda^\#:\Lambda]$, it is a
good prime, also when $p=2$
\cite[Definitions~1.2.1.18 and 1.4.1.1]{LanRev}.
The level is neat. By \cite[Remark~1.4.1.9, Theorem~1.4.1.11,
Corollaries~1.4.1.12 and 7.2.3.10]{LanRev} we have a smooth
quasi-projective fine scheme. Its minimal compactification is
projective over the same base and carries an ample extension of a
positive power of the Hodge line
\cite[Theorem~7.2.4.1(1),(2),(4)]{LanRev}.

The strata of this compactification over the integral base are
indexed by cusp labels. With full stabilizer at $p$, any nontrivial
label lifts to a full label whose nonzero weight $-2$ piece comes
from a totally isotropic $K$-subspace of $\Lambda\otimes\Q$
\cite[\S A.2, Lemma~A.4.7 and Proposition~A.5.8]{LanWan}.
Here the no-type-D hypothesis of Assumption~A.2.1 holds.
Identify the target of $\psi$ with $\Z$ and fix
$\eta\in K^\times$ with $\bar\eta=-\eta$. Trace duality defines $h$ by
$\psi(ax,y)=\operatorname{Tr}_{K/\Q}(a\eta h(x,y))$ for all $a\in K$.
The adjoint identity and alternation make $h$ hermitian, linear
in the first argument. On this subspace $\psi(ax,y)=0$ for all $a$.
Nondegeneracy of trace gives $h(x,y)=0$. At each unmixed real
place the complex structure is multiplication by $i$ or $-i$
on the whole local plane, so positivity of the Riemann form
makes $h$ definite there. Such a place exists since $d\ge2$,
excluding every such nonzero subspace.
Thus the open stratum is the entire compactification.

For the complex components use \cite[(A.4.17), (A.5.2), (A.5.14)
and the paragraph following it]{LanWan}. Allow the polarized lattice
belonging to each component, which has the specified real type even
if the rational spaces differ. Only the $(1,1)$ place contributes a
domain of positive dimension, the upper half plane. Thus the generic
fibre is a curve, and smoothness gives the same relative dimension
everywhere. In a marking on the domain the lattice of the universal
complex torus is constant. The group changing this marking preserves
the lattice, action, polarization and level. Its positive rational
similitude multiplier is a unit at every finite place, hence one.
Descending the marked family gives the stated homology representation
and its contragredient on cohomology.

For $d=1$ we use the fine modular curve $Y(n)$ with fixed primitive
Weil pairing over the cyclotomic base containing $\zeta_n$, and its
smooth proper compactification $X(n)$ at $p\nmid n$. The universal
elliptic scheme is used only over $Y(n)$. The complex uniformization
has group $\Gamma(n)$ \cite[Lemma~8.7 and Theorem~8.8]{MilMF}.
For the integral full-level compactification see
\cite[\S4.3.1, Proposition~4.3.2, Theorem~4.3.5 and the proof of
Proposition~4.3.6]{Ces17}. Over $\Z[1/n]$ the full level kills
automorphisms for $n\ge3$, also on the $n$-gons. After adjoining
$\zeta_n$, unramified at $p$, the chosen pairing selects an open and
closed part of the interior. Its closure is open and closed in the
compactification by regularity and density of the interior.
\item\label{I:AH} \emph{Heights.}
For an isogeny $A\to A'$ of degree $\delta$ over $\Qbar$ the stable
Faltings heights satisfy
\[
 |h_F(A')-h_F(A)|\le\tfrac12\log\delta
\]
\cite[\S4, Lemma~5]{Fal83}, \cite[Proposition~5.7]{Kie21}.
On a fine moduli space of polarized abelian varieties of fixed
dimension and type with fixed finite level, including the additional
actions in \ref{I:PEL}, a fixed projective coordinate height is
$O(1+\max(0,h_F(A)))$. In particular this bounds a height for the
Hodge line and, on each curve used here, $h(z(P))$ for every fixed
rational function $z$ at its nonpoles. We give the argument.

Over the geometric generic point of an irreducible component, take a
maximal isotropic subgroup of the polarization kernel for its perfect
alternating pairing. It has order $e=\sqrt{\deg\lambda}$, since it
equals its annihilator. By \cite[Proposition~13.8 and Remark~13.9]{MilAV}
the quotient $q\colon A\to D$ of degree $e$ carries a principal
polarization $\mu$ with $q^*\mu=\lambda$. Use $q=1$ in the principal
case. Choose a symmetric ample bundle defining $\mu$ and rigidify
it at zero. Such a representative exists since a discrepancy under
$[-1]^*$ lies in $\operatorname{Pic}^0$ and can be removed using
divisibility by two there. Fix the even integer $r=4$, trivialize
$D[r^2]$, and choose the translation isomorphisms and theta basis
of \cite[\S\S2.3.1--2.3.3, Proposition~2.5]{Paz12}. The choices
and their identities involve finite data, hence descend to a finite
extension of the function field. On the normalization in this
extension, after shrinking the base to a nonempty open, they spread
out, including the basis of sections by cohomology and base change.
We have a finite surjective cover $\pi$ of this open and a morphism
$\theta$ on the cover given by the theta coordinates of zero.

The fibres of $\theta$ are finite. Indeed, by
\cite[\S2.3.3, last paragraph, p.~29]{Paz12}, those coordinates
determine $(D,\mu)$ up to finite ambiguity. For each such target,
$[e]_A$ factors through $q$ as $q'q$, with $qq'=[e]_D$.
Hence $\ker q'\subset D[e]$ has finitely many possibilities,
determining $A$ and $q'$ up to isomorphism. Surjectivity of $q'$
then determines $q$, and $\lambda=q^*\mu$. The level allows only
finitely many choices. In the unitary case there are also finitely
many compatible actions. For each member $a$ of an integral basis
of $\cO_K$, its image $u$ in $\End(A)$ satisfies
\[
  \tr_{H_1}(u u^\dagger)=2\operatorname{Tr}_{K/\Q}(a\bar a).
\]
Indeed $H_1$ has $K$-rank two and Rosati induces $c$. On a complex
fibre this trace is a positive definite quadratic form in $u$,
since the adjoint for the polarization is the adjoint for the
positive metric obtained using the complex structure, which $u$
commutes with. Integral endomorphisms lie in the lattice of integral
endomorphisms of $H_1$. Thus there are finitely many choices for
each $u$. Fineness and finiteness of $\pi$ now prove the assertion.
In particular $\theta$ is nonconstant on a covering curve.

For $Q$ over $P$ put $H_F=\max(1,h_F(D_Q))$ and
$H_\Theta=\max(1,h_\Theta(D_Q))$, using the above theta data.
By \cite[Definition~2.6 and Corollary~1.3(2)]{Paz12},
\[
 h(\theta(Q))\le H_\Theta
 \le \tfrac12 H_F+C\log\bigl(\min(H_F,H_\Theta)+2\bigr)
 \ll 1+\max(0,h_F(A_P)).
\]
The first inequality uses the maximum norm in place of the
archimedean Euclidean norm. The last uses the fixed degree $e$.

For clarity, take an affine chart of the theta image. The function
field of the cover is finite over that of the image, by finiteness
of the fibres. Thus each fixed coordinate pulled back from the
base satisfies a nonzero polynomial with coefficients polynomial
in the affine theta coordinates, after clearing denominators.
Off the zero set of the leading coefficient, the height of a root
is at most the projective height of the coefficient tuple plus a
constant, by the local root bounds and the product formula. The
latter height is at most $C'(1+h(\theta(Q)))$ by homogenizing the
fixed polynomials. Summing these bounds over affine ratios bounds
the projective height. On a curve apply the same argument directly
to $z\circ\pi$. The finitely many omitted points where $z$ is defined
are absorbed in the constant.

In arbitrary dimension take the common dense open on the base by
removing also the images of the proper exceptional sets under the
finite cover. Repeat on the irreducible components of the complement,
whose dimensions strictly decrease, with the same universal family
restricted to them. Dimension zero is finite. This gives the bound
on the whole moduli space. A fixed line-bundle height, in particular
for the Hodge line, is bounded above the same way by writing the
bundle on a projective model as a difference of very ample bundles
and using the height machine \cite{BG06}. On an open space one may
use the closure of the graph of the chosen projective maps to extend
the bundles after writing them as a difference on the open.
\item\label{I:SS} \emph{Supersingular abelian varieties}
  \cite{Tat66,Oor74,Man63}.  An abelian variety over a finite field is
  supersingular if all slopes of its crystalline Frobenius equal $1/2$; it
  is then isogenous over $\overline{\mathbb F}_p$ to a power $E^g$ of a
  supersingular elliptic curve \cite[Definition~4.1 and Theorem~4.2]{Oor74}, \cite[Example~2.2 and proof of Theorem~2.9]{FL20}, its endomorphism
  algebra over $\overline{\mathbb F}_p$ is a central simple $\Q$-algebra of
  degree $2g$, and some power of its Frobenius endomorphism over its field
  of definition is a rational integer \cite[Theorem~2(a),(d), pp.~140--141, and p.~142 after (7)]{Tat66}.
\item\label{I:NOS} \emph{Good reduction} \cite{ST68}.  If $A$ has good
  reduction at $v$, then for every prime $\ell\ne p$ the inertia group at
  $v$ acts trivially on $A[\ell]$ \cite[\S1, Theorem~1]{ST68}, and a
  Frobenius element acts as the Frobenius endomorphism of $\bar A$.
\item\label{I:CR} \emph{Horizontal transport on residue discs}
  \cite{Kat73,BO83,Stacks}.  Let $\mathcal C$ be a smooth curve over
  $W=W(k)$, $k$ finite, let $x$ be a $k$-rational point of its special
  fibre, and let $\mathcal A$ be an abelian scheme over an open
  neighbourhood of $x$ (for $d=1$, the universal elliptic curve away from
  the cusps).  (i)~The Gauss--Manin connection on $H^1_{\mathrm{dR}}$ has a
  full set of horizontal sections on the residue disc of $x$: by
  \cite[\S7]{Kat73} it underlies an $F$-crystal, and by
  \cite[Proposition~3.1, part~(3.1.2), p.~175]{Kat73} the horizontal sections of an
  $F$-crystal on $W[[t]]$ converge on the open unit disc.  (ii)~For a
  finite extension $k'$ of $k$ and $P,P'\in\mathcal C(W(k'))$ reducing to
  $x$, the horizontal transport from $P$ to $P'$ is the map induced,
  through Berthelot's comparison isomorphisms for $\mathcal A_P$ and
  $\mathcal A_{P'}$ over $W(k')$, by the identification of both reductions
  with the fibre at $x$; for algebraic points these are the isomorphisms
  \ref{F:BO}, the fields being unramified \cite[Corollary~2.5, Remark~2.6(ii), (2.6.1)]{BO83}.
  The proof of~(ii) is the proof of part~(c) of the theorem quoted in
  Section~\ref{subsec:xi}, with $\lambda$ replaced by an \'etale coordinate
  $t$ at $x$ and the elliptic scheme by $\mathcal A$: $t(P')-t(P)\in
  pW(k')$, the frame of horizontal sections used there exists on the
  whole residue disc by~(i), and the Taylor series converges termwise,
  because $\theta^js\to0$ $p$-adically, with $\theta=\nabla_{\partial_t}$,
  by the topological quasi-nilpotence of the connection
  \cite[(1.2)]{Kat73}, \cite[Tag~07JG]{Stacks}, while
  $(t(P')-t(P))^j/j!$ is integral.  We
  apply (ii) only to points that Lemma~\ref{lem:unram} shows to be defined
  over an unramified extension of $\Q_p$.
\item\label{I:SP} \emph{Chebotarev} \cite[Theorem~1.3, (1.6)--(1.7)]{LO77}.
  For a number field $K'$ and a fixed congruence class, the number of
  primes $\ell\in[X/2,X]$ in that class that split completely in $K'$ is
  at least $cX/\log X$ for large $X$, if the class is compatible with
  splitting.
\end{enumerate}

\subsection{Supersingular reduction and the special isogeny}

\begin{lemma}\label{lem:supersingular}
Under \eqref{eq:A1}, every abelian variety with complex multiplication by
$K$ and good reduction at $v$ has supersingular reduction.
\end{lemma}

\begin{proof}
Let $A$ be such a variety, over $F\supseteq K$ with the $K$-action defined
over $F$.  Since $K$ is unramified at $p$ we may, after a finite extension
of $F$ unramified at the chosen place $v$, choose a basis
$(e'_\tau)_{\tau\in\Gamma}$ of
$H_{\mathrm{cris}}(\bar A)$ over $K_0$ with $K$ acting on $e'_\tau$
through $\tau$.  As $\phi$ commutes with $K$ and is semilinear,
$\phi e'_\tau=f'_\tau e'_{s\tau}$ with $f'_\tau\in K_0^\times$.  Let $o$
be the order of $s$.  On the span of the $e'_\tau$, $\tau\in\langle
s\rangle\tau_1$, we have $\phi^oe'_\tau=\lambda'_\tau e'_\tau$, and
$\lambda'_{s\tau}=\phi(\lambda'_\tau)f'_\tau/\phi^o(f'_\tau)$ has the same
valuation as $\lambda'_\tau$; this span is an isocrystal of rank $o$ that is
isoclinic of slope $v_p(\lambda'_\tau)/o$.  Let $\lambda$ be a polarization
whose Rosati involution induces $c$ on $K$.  Then $\langle
xe,e''\rangle_\lambda=\langle e,\bar xe''\rangle_\lambda$ for $x\in K$, so
$\langle e'_\tau,e'_{\tau'}\rangle_\lambda=0$ unless $\tau'=c\tau$, and
$\langle e'_\tau,e'_{c\tau}\rangle_\lambda\ne0$ by perfectness.  Applying
\ref{F:func} $o$ times,
\[
  \lambda'_\tau\lambda'_{c\tau}\langle e'_\tau,e'_{c\tau}\rangle_\lambda
  =p^o\phi^o\bigl(\langle e'_\tau,e'_{c\tau}\rangle_\lambda\bigr),
\]
so $v_p(\lambda'_\tau)+v_p(\lambda'_{c\tau})=o$.  By \eqref{eq:A1},
$c\tau=s^a\tau$ lies in the same orbit as $\tau$, so
$v_p(\lambda'_\tau)=v_p(\lambda'_{c\tau})=o/2$ and every slope is $1/2$.
\end{proof}

\begin{lemma}\label{lem:J}
Assume \eqref{eq:A1}.  Let $A_1,A_2$ be abelian varieties over a number
field $F\supseteq K$, with complex multiplication by $K$ defined over $F$,
good reduction at $v$, and polarizations $\lambda_1,\lambda_2$ whose Rosati
involutions induce $c$ on $K$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item After a finite extension of $F$ unramified at the chosen place $v$,
  there is a $K$-linear
  quasi-isogeny $J\colon\bar A_1\to\bar A_2$; moreover
  $\End^0_K(\bar A_i)=K$ and $\Hom^0_K(\bar A_1,\bar A_2)=J\cdot K$.
\item For algebraic generators $e_{i,\tau}$ of the eigenlines of $K$ in
  $\mathbf H(A_i)$, write $J^*e_{2,\tau}=r_\tau e_{1,\tau}$.  Then
  $r_\tau\in\Qpbar^\times$ and $r_\tau r_{c\tau}\in\Qbar^\times$ for every
  $\tau\in\Gamma$.  Changing the $e_{i,\tau}$, replacing $J$ by $Jx$ with
  $x\in K^\times$, or replacing $A_i$ by an abelian variety isogenous to it
  by a $K$-linear isogeny over $\Qbar$, changes each $r_\tau$ by a factor in
  $\Qbar^\times$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Lemma~\ref{lem:supersingular} and \ref{I:SS}, $\bar A_1$ and $\bar
A_2$ are isogenous over a finite extension of $k_v$, by some $\theta$, and
$D=\End^0(\bar A_{1})$ over $\overline{\mathbb F}_p$ is a central simple
$\Q$-algebra of degree $2d$ in which $K$ is a maximal commutative subfield.
The two embeddings $x\mapsto x$ and $x\mapsto\theta^{-1}x\theta$ of $K$ in
$D$ are conjugate by Skolem--Noether, by some $u\in D^\times$; then
$J=\theta u$ is $K$-linear.  By the double centralizer theorem the
centralizer of $K$ in $D$ is $K$, so $\End^0_K(\bar A_1)=K$, and likewise
for $\bar A_2$; for a $K$-linear $u'$ we have $J^{-1}u'\in K$.  All these
maps are defined over a finite residue extension. To realize it
one can lift a monic irreducible separable polynomial for a residue
generator to a monic polynomial over the integers of $F$ and adjoin
a root. The extension at the chosen place is unramified with the
specified residue degree.

(b) $J^*$ is $K$-linear and bijective, so it maps the $\tau$-line of $\bar
A_2$ onto the $\tau$-line of $\bar A_1$, and $r_\tau\ne0$.  Put
$J^\dagger=\lambda_1^{-1}J^\vee\lambda_2$.  As the Rosati involutions
induce $c$, $J^\dagger$ is $K$-linear, so $JJ^\dagger\in\End^0_K(\bar
A_2)=K$, say $JJ^\dagger=y\ne0$.  By \ref{F:func} and \ref{F:BO},
\[
  r_\tau r_{c\tau}\langle e_{1,\tau},e_{1,c\tau}\rangle_{\lambda_1}
  =\langle J^*e_{2,\tau},J^*e_{2,c\tau}\rangle_{\lambda_1}
  =\langle e_{2,\tau},(JJ^\dagger)^*e_{2,c\tau}\rangle_{\lambda_2}
  =(c\tau)(y)\,\langle e_{2,\tau},e_{2,c\tau}\rangle_{\lambda_2},
\]
and both pairings of algebraic vectors are algebraic and nonzero, as in the
proof of Lemma~\ref{lem:supersingular}.  A change of generators multiplies
$r_\tau$ by an algebraic number.  Replacing $J$ by $Jx$ multiplies $r_\tau$
by $\tau(x)$.  Let $\psi\colon A_i\to A_i'$ be $K$-linear over $\Qbar$, and enlarge
$F$ so that $\psi$ and $A_i'$ are defined over it.  Then $A_i'$ has good
reduction at $v$ by \cite[\S1, Theorem~1 and Corollary~2]{ST68}, since
$\psi$ is an isogeny, the pullback of $\psi$ maps algebraic eigenlines to algebraic eigenlines, and the
quasi-isogeny $\bar\psi_2J\bar\psi_1^{-1}$ has coefficients that differ
from the $r_\tau$ by algebraic factors.
\end{proof}

\subsection{The theorem}

\begin{theorem}\label{thm:relative}
Assume \eqref{eq:A1}.  Let $\Phi_1,\Phi_2$ be CM types of $K$ that differ
at exactly one pair $\{\tau_0,c\tau_0\}$, and let $A_1,A_2$, $J$ and
$r_\tau$ be as in Lemma~\textup{\ref{lem:J}}, with $A_i$ of type $\Phi_i$.
Let $\tau_1,\dots,\tau_d\in\Gamma$ represent the $d$ pairs $\{\tau,c\tau\}$.
Then
\[
  \trdeg_{\Qbar}\Qbar(r_{\tau_1},\dots,r_{\tau_d})=d .
\]
\end{theorem}

By Lemma~\ref{lem:J}(b) the field $\Qbar(r_{\tau_1},\dots,r_{\tau_d})$
contains all $r_\tau$ up to algebraic factors and does not change, up to
algebraic extension, under the changes listed there.  By \ref{I:CM} we may
therefore assume that $\cO_K$ acts on $A_1$ and $A_2$ and that $\lambda_1,
\lambda_2$ have degree prime to $p$.

\subsection{\texorpdfstring{Proof for $d\ge2$}{Proof for d >= 2}}
\label{subsec:dge2}

\emph{(a) The curve and its monodromy.}
Take $B=A_1\times A_2$ with diagonal $\cO_K$-action,
$\lambda=\lambda_1\times\lambda_2$,
$\Lambda=H_1(B(\C),\Z)$, the alternating form of $\lambda$ and the
Hodge datum of $B$. Then $[\Lambda^\#:\Lambda]=\deg\lambda$ is
prime to $p$ by our choice of lifts. On $\Lie B$ the multiplicity of
$\tau$ is $\#\{i:\tau\in\Phi_i\}$, as one sees on invariant
differentials by transposition. Thus the unique mixed pair is
$\{\tau_0,c\tau_0\}$. Fix $n\ge3$ prime to $p$ and let $\mathcal C$
be the curve of \ref{I:PEL} for these integral data. Its level at
$B$ can be obtained by reducing the Betti marking and its pairing
identification, which lift by Betti--Tate comparison. Retain the
integral model over the unramified reflex completion. For the
generic fibre enlarge $L\supseteq F$ once to define the level at
$B$ and split the geometric components. Since $L$ contains $K$,
the horizontal idempotents of $K\otimes_\Q L$ decompose the
Gauss--Manin bundle on each component as
$\bigoplus_{\tau\in\Gamma}\mathbf H_\tau$, with $\mathbf H_\tau$
of rank two and action through $\tau$.  On a component $C$ and an open
subset where $\mathbf H_{\tau_1},\dots,\mathbf H_{\tau_d}$ are free, choose
algebraic frames; the adjoint representations give a connection of the
form \eqref{eq:conn} with
\[
  G=\prod_{j=1}^d\PGL_2\subset\prod_{j=1}^d\GL(\mathfrak{sl}_2)
  \subset\GL_{3d},\qquad b=3d .
\]

\begin{lemma}\label{lem:monodromy}
On every geometric component of $\mathcal C$ the Zariski closure of the
monodromy group of this connection is $G_\C$.
\end{lemma}

\begin{proof}
Write $V_C$ for the rational Betti homology of a marked fibre on
this component. In a $K$-basis let $\Gamma_1$ be its arithmetic
monodromy group. On the $\tau_j$-part of cohomology the matrices
are $\tau_j(\gamma)^{-\mathsf t}$. For two by two matrices the
contragredient is conjugate by a fixed alternating matrix to the
original representation times the inverse determinant. Thus we
may compute the adjoint image as $(\Ad\tau_j(\gamma))_j$ in Betti
bases, changing to de Rham frames only after the computation, by
comparison. Deleting finitely many further points does not change
the image since loops can avoid them.

Let $H$ be the Zariski closure of that image, $H^\circ$ its identity
component, $\Gamma_2$ the inverse image of $H^\circ$ in $\Gamma_1$,
and $j_0$ the index of $\{\tau_0,c\tau_0\}$. The projection of
$\Gamma_2$ to $\mathrm{PU}(1,1)$ is discrete since the omitted
factors and the kernel at the noncompact place are compact.
It is cocompact by the compact curve uniformization and finite
index. Its inverse image in $\SL_2(\mathbb R)$ is a lattice.
This connected ambient group has no compact factor, so Borel
density \cite[Corollary~4.5.6]{Morris} gives Zariski density there,
and hence in $\PGL_{2,\C}$ after complexification and projection.
For each $j$ choose $\kappa_j\in\Aut(\C)$ with $\kappa_j\circ\tau_{j_0}=\tau_j$ on $K$;
then the image in the factor $j$ is $\kappa_j$ applied to the image in
the factor $j_0$, and $\kappa_j$ preserves Zariski density in the
$\Q$-group $\PGL_2$.  So $H^\circ$ projects onto every factor.

If $H^\circ\ne G$, then by Goursat's lemma for the Lie algebra of
$H^\circ$ in $\bigoplus_j\mathfrak{sl}_2$ \textup{(}the factors being
simple\textup{)} there are $i\ne j$ such that the projection of $H^\circ$ to
the factors $i,j$ is the graph of an automorphism of $\PGL_2$, which is
inner.  Then $\tr\Ad\tau_i(\gamma)=\tr\Ad\tau_j(\gamma)$ for
$\gamma\in\Gamma_2$.  For $\gamma$ unitary, $\tr(\gamma^{-1})=c(\tr\gamma)$,
so $t(\gamma)=\tr(\gamma)\tr(\gamma^{-1})-1$ lies in $K^+$ and
$\tr\Ad\tau_j(\gamma)=\tau_j(t(\gamma))$.  Choose $\kappa\in\Aut(\C)$ with
$\kappa\circ\tau_i=\tau_{j_0}$ on $K^+$; then $\kappa\circ\tau_j$ is a real
place $\tau_{j'}$ of $K^+$ with $j'\ne j_0$, and
$\tau_{j_0}(t(\gamma))=\tau_{j'}(t(\gamma))$ for all $\gamma\in\Gamma_2$.
The right side is the trace of the adjoint of an element of the compact
group $\mathrm{PU}(2)$, so it is bounded by $3$ in absolute value, while
the left side is unbounded on $\Gamma_2$, which contains hyperbolic
elements of $\mathrm{PSL}_2(\mathbb R)$ and their powers.  This
contradiction shows $H^\circ=G_\C$, and $H=G_\C$.
\end{proof}

\emph{(b) The Hecke sample.}
Use the fixed level $(\alpha_n,\nu_n)$ at $B$. Take $X$ large
enough that every prime $\ell\in[X/2,X]$ avoids $pn\deg\lambda$.
Use those splitting completely in $K(\zeta_n)$, equivalently
splitting completely in $K$ and satisfying $\ell\equiv1\pmod n$
\ref{I:SP}.  Then $\cO_K/\ell\cong\prod_{\tau\in\Gamma}\mathbb F_\ell$ and
$B[\ell]=\bigoplus_\tau B[\ell]_\tau$ with $B[\ell]_\tau=A_1[\ell]_\tau
\oplus A_2[\ell]_\tau$ of dimension $2$.  The Weil pairing of $\lambda$
pairs $B[\ell]_\tau$ perfectly with $B[\ell]_{c\tau}$ and is zero on
$B[\ell]_\tau\times B[\ell]_{\tau'}$ for $\tau'\ne c\tau$.  For each pair
$j\ne j_0$ fix one member $\tau'_j$.  For a line $U\subset B[\ell]_{\tau_0}$
different from the two axes $A_1[\ell]_{\tau_0}$, $A_2[\ell]_{\tau_0}$ put
\[
  H_U=U\oplus U^\perp\oplus\bigoplus_{j\ne j_0}B[\ell]_{\tau'_j},
\]
where $U^\perp$ is its annihilator in $B[\ell]_{c\tau_0}$.
The subgroup $H_U$ is $\cO_K$-stable and isotropic of dimension
$1+1+2(d-1)=2d$ over $\mathbb F_\ell$. On $B[\ell]$ the kernel
pairing for $\ell\lambda$ is the Weil pairing for $\lambda$
at $\ell$ (in lattice coordinates both use the alternating form
modulo $\ell$). Hence $H_U\subset\ker(\ell\lambda)$ is isotropic
for polarization descent. For $q_U\colon B\to B_U=B/H_U$ we obtain
\[
 q_U^*\lambda_U=\ell\lambda,\qquad
 \deg\lambda_U=\ell^{4d}\deg\lambda/(\ell^{2d})^2=\deg\lambda
\]
by \cite[Proposition~13.8 and Remark~13.9]{MilAV}.
The pullback equality implies the Rosati condition by conjugating
through $q_U$ in rational endomorphisms. The differential of $q_U$
is an isomorphism in characteristic zero, giving the determinant
condition.

Take $(q_U\alpha_n,\nu_n)$ at level $n$. The multiplier $\ell$
is one modulo $n$. To check liftability take a geometric
prime-to-$p$ lift at $B$. At each prime $v'\ne p,\ell$ compose its
lattice map with $T_{v'}q_U$ and multiply the identification of
pairing targets by $\ell$, a $v'$-adic unit. At $\ell$ use instead
an $\cO_K\otimes\Z_\ell$-linear isometry from $T_\ell B$ to
$T_\ell B_U$. Indeed both split into rank-two summands, perfectly
paired in conjugate pairs since $\ell$ divides neither degree.
On each side take bases on one member of every pair and the dual
bases on the other, with the same generator of $\Z_\ell(1)$.
Matching these bases gives the isometry. Together the local maps
give a geometric lift, with relative multiplier $1$ at $\ell$
and $\ell$ elsewhere away from $p$. Its reduction is the specified
pair since $\ell\nmid n$. By \ref{I:PEL} this gives
$P_U\in\mathcal C(\Qbar)$.

\begin{lemma}\label{lem:sample}
\begin{enumerate}[label=\textup{(\roman*)}]
\item There are $\ell-1$ lines $U$ for each $\ell$, and at least
  $c\,X^2/\log X$ pairs $(\ell,U)$ in total.
\item $P_U$ is defined over an extension $L_U$ of $L$ of degree at most
  $\ell-1\le X$.
\item $h(z(P_U))\le C(1+\log X)$ for any fixed $z\in L(C)$ and $P_U\in C$
  not a pole of $z$.
\item Each point of $\mathcal C(\Qbar)$ equals $P_U$ for at most
  $|\mu(K)|^2$ pairs $(\ell,U)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) A plane over $\mathbb F_\ell$ has $\ell+1$ lines, two of which are
axes. Now apply \ref{I:SP} to the identity class of $K(\zeta_n)$.
(ii) Over $L$ the two axes carry characters, so the slope of $U$
is multiplied by their ratio and has at most $\ell-1$ conjugates.
The annihilator is equivariant and the other summands are stable.
Over the fixed field $L_U$ of the stabilizer of $U$ the subgroup,
the quotient map, the induced action, the unique descended
polarization and the transported finite level are therefore defined.
The auxiliary adelic lift is needed only geometrically. Thus
$[L_U:L]\le\ell-1$.
(iii) Since $\deg q_U=\ell^{2d}$, \ref{I:AH} gives
$h_F(B_U)\le h_F(B)+d\log\ell$. Its coordinate bound on $C$ gives
$h(z(P_U))\ll_{C,z,B}1+\log X$ away from the poles.
(iv) An isomorphism
$P_U\cong P_{U'}$ of polarized $\cO_K$-abelian varieties gives a $K$-linear
quasi-isogeny of $B$, which lies in $\End^0_K(B)=K\times K$ by
\ref{I:CM}, since the types differ; write it $(a_1,a_2)$.  In terms of the
lattice $\Lambda=\Lambda_1\oplus\Lambda_2$ of $B$ and the superlattices
$\Lambda_U\supset\Lambda$ with $\Lambda_U/\Lambda=H_U$, we have
$(a_1,a_2)\Lambda_U=\Lambda_{U'}$.  At a prime $\ell''$ the lattice
$\Lambda_U\otimes\Z_{\ell''}$ is the direct sum of its intersections with
the two factors unless $\ell''=\ell$, and a diagonal map preserves this
property; hence $U$ and $U'$ belong to the same prime $\ell$.  At $\ell$,
the $\tau_0$- and $c\tau_0$-components of $\Lambda_U$ and $\Lambda_{U'}$
meet each axis in the corresponding component of $\Lambda$, and the other
components of $\Lambda_U$ and $\Lambda_{U'}$ coincide; so the components of
$a_1,a_2$ in $\cO_K\otimes\Z_\ell$ are units, and at every other prime
$a_i$ preserves $\Lambda_i$.  Hence $a_i\in\cO_K^\times$, and preservation
of the polarizations gives $a_i\bar a_i=1$, so $a_i\in\mu(K)$.
\end{proof}

\emph{(c) One residue disc.}

\begin{lemma}\label{lem:disc}
There is a finite extension $F_1$ of $L_v$ such that every $P_U$ lies in
$\mathcal C(F_1)$, under $\Qbar\subset\Qpbar$, and reduces to a point of
the special fibre of the integral model over the residue field of $F_1$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:supersingular} applied to both factors and
\ref{I:SS}, choose the unramified extension of $L_v$ of residue
degree making the actual arithmetic Frobenius on $\bar B$ an
integer scalar. This scalar is prime to $n$ since its square is
the residue cardinality. Pass to a multiple of this degree so the
new scalar $m_0$ is $1$ modulo $n$, and call the resulting field
$F_1$. On the good model $B[m]$ is finite \'etale for every integer
$m\ge1$ prime to $p$. Specialization identifies the torsion with
that on the special fibre, compatibly with Frobenius. Thus inertia
acts trivially and the remaining image is topologically generated
by that scalar. Every $H_U$ is stable and the level is fixed.
Thus all quotient tuples are defined over $F_1$. Properness in
\ref{I:PEL} extends each point to $\cO_{F_1}$. Their reductions
belong to the finite set of points over the residue field.
\end{proof}

\begin{lemma}\label{lem:unram}
Let $F_1^{\mathrm{ur}}$ be the maximal unramified subextension of $F_1/\Q_p$.
Every point $P_U$ that reduces to a closed point $x$ of the special fibre of
a geometric component $C$ lies in $C(F_1^{\mathrm{ur}})$.  The same holds for
the points $E_U$ of the proof for $d=1$.
\end{lemma}

\begin{proof}
Let $k_1$ be the residue field of $F_1$, put $\bar k=\overline{k_1}$
and $W_1=W(k_1)$. Use the smooth proper model of \ref{I:PEL}
over the unramified base, with $X(n)$ in the modular case.
Its component scheme is finite \'etale by Stein factorization
\cite[Tag~0BUN]{Stacks}, since the morphism is proper and smooth.
The label of $C$ is fixed over $F_1$ by the point
on it. Since labels are unramified and $F_1$ and $W_1[1/p]$ have
the same residue field, the label is fixed over $W_1[1/p]$ and
extends over $W_1$. This gives the smooth proper component model
there and $x\in C(k_1)$ on its special fibre. In the modular case
we work near an interior point, as justified below.

Take an \'etale coordinate $t$ over $W_1$ at $x$ and a lift
$\tilde x$ over $W_1$. Put $T=t-t(\tilde x)$ and
$\cR=W(\bar k)[[T]]$. This completed local ring represents the
formal deformations of the marked special fibre $\bar B_x$ with
the specified moduli data, by fineness. In the modular case these
data are the elliptic curve and level, with no prescribed CM action.

Fix one quotient. For $d\ge2$ put
\[
 \cO''=\{u\in\cO_K\times\cO_K:u(H_U)\subseteq H_U\}.
\]
It acts on $B_U$ and contains $\ell(\cO_K\times\cO_K)$.
For the modular quotient use $\cO''=\Z+\ell\cO_K$ acting on $E_U$.
Thus at $p$ the order is the full product of two copies of
$\cO_K\otimes\Z_p$, or one copy in the elliptic case.
The endomorphisms extend over the good model. Indeed, for
abelian schemes over a discrete valuation ring, a homomorphism
of generic fibres extends by properness at the generic point of
the special fibre of the smooth source $\mathcal B$, hence on an
open $V$ dense in both fibres. Subtraction
$V\times V\to\mathcal B$ is smooth and surjective, since two
translates of a dense open in a geometric fibre meet. The difference
of the two images descends along this map. The descent equality
holds generically, hence everywhere by flatness of the double
overlap over the valuation ring and separatedness of the target.
The group law extends by the same density argument.
Use the marked reduction at $x$ to regard their
specializations as endomorphisms of $\bar B_x$, with the same
notation for the elliptic fibre.

Here is the closed formal locus on which the specializations of a
finite set of additive generators lift. Write $\mathfrak m=(p,T)$,
$R_j=\cR/\mathfrak m^j$ for $j\ge1$, and $G_j$ for the $p$-divisible
group of the universal deformation over $R_j$. For one generator
let $u_0$ be its specialization and $v_0=u_0[p^\infty]$. Use the
automorphism
\[
 b_0=\begin{pmatrix}1&v_0\\0&1\end{pmatrix}
 \quad\text{of }G_1^2 .
\]
By rigidity of quasi-isogenies \cite[(2.1), p.~52]{RZ96} it lifts
uniquely as a quasi-isogeny $b_j$ of $G_j^2$, since $p$ and the
ideal of the special point are nilpotent on $R_j$. For this existing
quasi-isogeny, \cite[Proposition~2.9]{RZ96} represents the locus on
which it is an isogeny by a closed subscheme of $\operatorname{Spec}R_j$.

On any local Artin test over $R_j$ with residue field $\bar k$, a
lift of $v_0$ gives a block automorphism, necessarily representing
$b_j$ after base change. Conversely, if $b_j$ becomes an isogeny,
compose with the second inclusion and first projection to obtain an
integral lift of $v_0$. Its special value agrees integrally since
homomorphisms of $p$-divisible groups have no $p$-torsion
\cite[p.~51]{RZ96}. By full faithfulness in Serre--Tate
\cite[Theorem~1.2.1]{Kat81}, such a lift together with $u_0$ is
equivalent to a lift of $u_0$ on the abelian scheme. This argument
does not require $u_0$ to be invertible even up to isogeny.

Intersect these finitely many closed subschemes, writing $I_j$
for the sum of their ideals. Uniqueness of the quasi-isogenies and
base change of the represented loci give $I_{j+1}R_j=I_j$.
Thus $I=\varprojlim I_j\subset\cR$ maps onto each $I_j$ by
successive lifting, and $\operatorname{Spf}(\cR/I)$ represents the
simultaneous lifting condition on Artin tests. Let $\cO'$ be the
ring of integers of the completed compositum of $F_1$ and
$W(\bar k)[1/p]$, with maximal ideal $\mathfrak m'$. The given
section $\cR\to\cO'$ factors modulo $(\mathfrak m')^j$ through
$R_j$ and kills $I_j$ there, by the extended endomorphisms above.
Separatedness gives $I\mapsto0$ in $\cO'$.

We claim that the relative tangent space of this locus is zero.
Over $R_\varepsilon=\bar k[\varepsilon]/(\varepsilon^2)$ the
ideal $(\varepsilon)$ has nilpotent divided powers with all higher
divided powers zero, compatible with those on the image of $(p)$
also at $2$. The special group has the constant lift. By
Grothendieck--Messing \cite[Ch.~V, (1.4)--(1.6), pp.~150--151]{Mes72}, the
marked deformation of the group is determined by the lift of the
Hodge filtration in its Dieudonn\'e crystal evaluated on
$R_\varepsilon$. A lift of the generators forces this filtration
to be stable under $\cO''$ and hence under $\cO''\otimes\Z_p$.

The prime-to-$p$ quotient identifies the special $p$-divisible
group with that of the starting product, or of $E$. Under this
identification the full local order acts factor by factor.
Since $K$ is unramified at $p$, its integral idempotents over
$W(\bar k)$ split the evaluated crystal of each factor into
lines indexed by $\tau$. To check the ranks it suffices to reduce
modulo $\varepsilon$. In the covariant convention the Hodge
sequence has terms $\omega_{G^\vee}$ and $\Lie G$ for the
corresponding special group $G$. The $\tau$-rank of $\Lie G$
is the multiplicity on the original CM lift, because the integral
idempotents split its Lie algebra already over the good model.
The prime-to-$p$ polarization identifies $G^\vee$ with $G$ with
action conjugated by $c$, so the $\tau$-rank of $\omega_{G^\vee}$
is the complementary multiplicity. Their sum is one.
On each line a stable filtration summand is a direct summand with
locally free quotient. It must be zero or the whole line as
prescribed by reduction. Thus the filtration is the constant one.
Serre--Tate identifies the underlying marked deformation with the
constant deformation. Homomorphisms, including the action and
polarization, lift uniquely when they lift, by rigidity over a
nilpotent thickening \cite[\S1.1 and Theorem~1.2.1]{Kat81}.
The prime-to-$p$ level is finite \'etale and lifts uniquely too.
There is therefore only the zero tangent vector.

Since $I\subset\mathfrak m$, vanishing of this relative tangent
space implies $T\in I+(p,T^2)$. An element of $I$ with this linear
term is a unit times $T-\alpha$ for some $\alpha\in pW(\bar k)$
by Weierstrass preparation. Hence
\[
 t(P_U)=t(\tilde x)+\alpha\in W(\bar k)\cap F_1=W_1 .
\]
For the intersection, the finite extension of local fields
$F_1/W_1[1/p]$ is totally ramified whereas every finite
subextension of $W(\bar k)[1/p]$ over $W_1[1/p]$ is unramified,
as its value group is still $\Z$. The unique lift in this residue
disc with the indicated coordinate is defined over $W_1$ by
\'etaleness and Hensel's lemma. This proves the assertion in both
cases.
\end{proof}

By Lemma~\ref{lem:sample}(i) and~(iv), for every large $X$ there are at
least $(c/|\mu(K)|^2)X^2/\log X$ pairwise distinct points $P_U$ with
$\ell\in[X/2,X]$.  By Lemma~\ref{lem:disc} each of them lies on one of the
finitely many geometric components of $\mathcal C$ and reduces to one of
the finitely many closed points, rational over the residue field of $F_1$,
of the special fibre of that component; the number $\mathfrak n_0$ of these
pairs (component, closed point) does not depend on $X$.  By the pigeonhole
principle there is, for every large $X$, one such pair to which at least
$c'X^2/\log X$ of these points belong, with $c'=c/(|\mu(K)|^2\mathfrak n_0)$.
As there are only $\mathfrak n_0$ pairs, one pair occurs for all $X$ in an
unbounded set $\mathcal X\subset[2,\infty)$.  We fix this pair, a geometric
component $C$ and a closed point $x$ of its special fibre, and the set
$\mathcal X$; from now on $X\in\mathcal X$, and the sample at $X$ consists
of at least $c'X^2/\log X$ pairwise distinct points $P_U$ of $C$, with
$\ell\in[X/2,X]$, that reduce to $x$.  Choose $z\in L(C)$ and frames of the $\mathbf H_{\tau_j}$ regular
on an integral neighbourhood of the selected residue point, with
$dz$ a generator of relative differentials there after shrinking.
Indeed, at the image of $x$ on the model over the localization
of $\cO_L$ the morphism is smooth and the residue extension is
separable. Lift a uniformizer of the smooth special fibre and
choose local bases of the summands, which exist integrally since
$p\nmid\operatorname{disc}K$ and $K\subseteq L$.
Here we take the model over the localization of $\cO_L$ by base
change from the localized reflex ring, or the cyclotomic ring in
the modular case. Its completion is the base change of the
unramified model.

In the parameter $t$ of Lemma~\ref{lem:unram}, $z$ has integral
expansion with unit linear term, so is isometric and analytically
invertible on the open residue disc. The connection has no pole
there. The $t$-coordinates of our points differ by elements of
$pW(k_1)$ by that lemma. Thus their $z$-coordinates have pairwise
distance at most $r_0=p^{-1}$, even if the coefficients of the
chart lie in a ramified extension. Fix $S$ as in
Proposition~\ref{prop:TG}, including the excluded points of
Section~\ref{subsec:setting} and any additional punctures of our
frames. Discard these finitely many points. Fix once and for all
one surviving point $P_0$ from the union of the samples, together
with one quotient $q_0\colon B\to B_0$ giving it. Set $z_*=z(P_0)$,
choose $r_0<R_0<1$ in $|\Cp^\times|$, and take $\cD$ to be the
inverse image in the residue disc of $D(z_*,R_0)$. The $f_k$ of
Lemma~\ref{lem:basis} have no poles there. By \ref{I:CR}(i) the
horizontal transports from $P_0$ are analytic on $\cD$.
Their adjoints give the solution $Y$ of \eqref{eq:conn} with
$Y(P_0)=1$. The anchor need not recur in later samples.

\emph{(d) The parametrization.}
Put $\alpha=(r_{\tau_1},\ldots,r_{\tau_d})$. The kernel of evaluation
at $\alpha$ in $\Qbar[u_1,\ldots,u_d]$ is prime. Its zero set $Z$
has dimension $t=\trdeg_{\Qbar}\Qbar(\alpha)$, and $\alpha$ lies
in no proper $\Qbar$-closed subvariety of $Z$. Finitely many
generators of the ideal give a number field of definition over
which $Z$ is geometrically integral.

Fix one finite extension $L'/L$ containing this field, fields
of definition for all the selected algebraic eigenvectors of $B$,
and the field $L_{U_0}$ of the fixed anchor quotient.
For each remaining $P_i=P_{U_i}$ use
\[
 M_i=L_{U_i}L'\supseteq L'(P_i),\qquad
 [M_i:L']\le [L_{U_i}:L]\le X .
\]
In Theorem~\ref{thm:interp} take $L'$ as ground field and $M_i$
as the field in \ref{H:sample}(c). Base extension preserves
geometric monodromy, absolute heights and the Taylor estimates.
The set $S$ remains Galois stable.

Let $\mathcal T_{i,\tau}$ be the matrix of $q_i^*$ from the chosen frame on
the $\tau$-summand at $P_i$ to $(e_{1,\tau},e_{2,\tau})$ on $B$.
It belongs to $\GL_2(M_i)$ since the finite-level quotient tuple
and its map are defined over $L_{U_i}$ and the moduli problem is
fine. Likewise $\mathcal T_{0,\tau}\in\GL_2(L')$. These coefficient fields
need not be unramified. On the original model, $P_i$ and $P_0$
are sections over $W(k_1)$ by Lemma~\ref{lem:unram}. Apply
\ref{I:CR}(ii) there to the universal fibres, then extend scalars
by \ref{F:BO} to compare with the quotient maps and frames.
Write $\iota_i\colon\bar B_i\to\bar B_0$ for the identification
through the common fibre at $x$, and put
\[
 \xi_i=\bar q_0^{-1}\iota_i\bar q_i\in\End_K^0(\bar B).
\]
Then $\iota_i^*$ transports from $P_0$ to $P_i$, and
$\xi_i^*=q_i^*\iota_i^*(q_0^*)^{-1}$ under comparison.
Thus for $\tau=\tau_j$ the rank-two transport and its adjoint are
\begin{equation}\label{eq:transport-param}
 U_{i,\tau}=\mathcal T_{i,\tau}^{-1}[\xi_i^*]_\tau \mathcal T_{0,\tau},
 \qquad Y_\tau(P_i)=\Ad(U_{i,\tau}).
\end{equation}
With endomorphisms acting on columns, Lemma~\ref{lem:J}(a) gives
\[
 \xi_i=\begin{pmatrix}x_{11}&x_{12}J^{-1}\\x_{21}J&x_{22}\end{pmatrix},
 \qquad
 [\xi_i^*]_\tau=
 \begin{pmatrix}
 \tau(x_{11})&\tau(x_{21})r_\tau\\
 \tau(x_{12})r_\tau^{-1}&\tau(x_{22})
 \end{pmatrix},\qquad x_{kl}\in K .
\]
Indeed the pullback on the second generator uses the second row
of $\xi_i$, and $(J^{-1})^*$ has reciprocal coefficient.
The constant middle matrix in the diagonal conjugation is therefore
$(\tau(x_{kl}))^{\mathsf t}$.

Substitute $u_j$ for $r_{\tau_j}$ in the rank-two formula and
multiply that block by $u_j$, obtaining a polynomial matrix
$D_{i,j}$ of degree at most two over $M_i$. This scalar multiplication
does not change the adjoint where $u_j\ne0$. Each determinant is
nonzero at $\alpha$ since $\xi_i$ is a quasi-isogeny and all
$r_{\tau_j}$ are nonzero. Conjugation on traceless matrices is
\[
 H\longmapsto
 D_{i,j}H\operatorname{adj}(D_{i,j})/\det D_{i,j}.
\]
Thus the product of the $d$ adjoints gives $y_i\colon Z\dashrightarrow G$
over $M_i$ with common denominator $\prod_j\det D_{i,j}$, regular
at $\alpha$. Each block numerator and denominator has degree at most
four before taking the common denominator. After doing so the total
degrees are at most $4d$, also for the zero off-block entries.
We have $y_i(\alpha)=Y(P_i)$. No coefficient height bound is used.

\emph{(e) Conclusion.}  \ref{H:mon} is Lemma~\ref{lem:monodromy};
\ref{H:disc} holds by (c); \ref{H:TG} holds by the theorem quoted in
Section~\ref{subsec:TG}, Lemma~\ref{lem:TGalg} and
Proposition~\ref{prop:TG}, since the adjoint representation of
$\mathbf H_{\tau_j}$ is a direct summand of $\mathbf H_{\tau_j}\otimes
\mathbf H_{\tau_j}^\vee$, a summand of a tensor construction of the
Gauss--Manin connection; and
\ref{H:sample}
holds by (b)--(d), with the unbounded set $\mathcal X$ of (c), with
$\frac12c'X^2/\log X\le M\le X^2$ for large $X\in\mathcal X$ (there are
fewer than $X^2$ pairs $(\ell,U)$ with $\ell\le X$), degrees $O(X)$ and
heights $O(\log X)$.  Theorem~\ref{thm:interp} gives $3t\ge3d$,
so $t=d$.

\subsection{\texorpdfstring{Proof for $d=1$}{Proof for d = 1}}
Now $K$ is imaginary quadratic, $s=c$ means that $p$ is inert in $K$, and
$\Phi_1=\{\tau_0\}$, $\Phi_2=\{c\tau_0\}$.  By Lemma~\ref{lem:J}(b) we may
take $A_1=(E,\iota)$ with $\End(E)=\cO_K$ and $A_2=(E,\iota\circ c)$; then
$J\in\End^0(\bar E)$ satisfies $J\iota(x)=\iota(\bar x)J$, the algebra
$\End^0(\bar E)$ is the quaternion algebra $K+KJ$, and $J^*$ maps the
$c\tau_0$-line of $E$ to the $\tau_0$-line with coefficient $r_{\tau_0}$.
Use $C=X(n)$ and its interior $Y(n)$ from \ref{I:PEL}, choosing
the primitive pairing of a fixed full level on $E$. Take $L$
containing $F$ and defining $E$, its action and the level.
The finite-index lattice $\Gamma(n)$ is Zariski dense in $\SL_2$
by the same density theorem as in Lemma~\ref{lem:monodromy}.
Its adjoint system has Zariski closure $G=\PGL_2$, $b=3$.
Include the cusps in $S$. Since $\ell\equiv1\bmod n$ for our
primes, the quotient transports the level with its chosen pairing.
As in part~(b), for a prime $\ell\in[X/2,X]$ splitting completely
in $K(\zeta_n)$, $\ell\nmid pn$, the $\ell+1$
lines of $E[\ell]$ include the two $\cO_K$-stable lines; for each of the
$\ell-1$ others, $U$, let $E_U=E/U$.  If $\Lambda\subset K$ is a lattice
of $E$ and $\Lambda_U$ the superlattice with $\Lambda_U/\Lambda=U$, the
multiplier ring of $\Lambda_U$ contains $\Z+\ell\cO_K$ and is not $\cO_K$,
so it equals $\Z+\ell\cO_K$, and different primes give non-isomorphic
curves.  If $E_U\cong E_{U'}$ with $U,U'$ at the same $\ell$, then
$\Lambda_{U'}=\beta\Lambda_U$ with $\beta\in K^\times$, $|\beta|=1$ and
$\ell\beta,\ell\beta^{-1}\in\cO_K$; there are at most $3|\cO_K^\times|$
such $\beta$, as the ideal $(\ell\beta)$ has norm $\ell^2$.  The point of
the modular curve given by $E_U$ and the transported level structure is
defined over an extension of $L$ of degree at most $\ell-1$, as in
Lemma~\ref{lem:sample}(ii), with the quotient map defined over
that extension as well. Now $h_F(E_U)\le h_F(E)+\tfrac12\log\ell$,
so \ref{I:AH} on $Y(n)$ gives $h(z(P_U))\ll 1+\log X$
for each fixed $z$ away from its poles. As in
Lemma~\ref{lem:disc}, choose a fixed extension $F_1/L_v$ whose
residue Frobenius acts by an integer scalar on all $E[\ell]$,
$\ell\ne p$, and trivially on the level. Every $U$ is stable.
The good model of $E$ has finite \'etale $\ell$-torsion, so $U$
extends to a finite \'etale subgroup and the quotient has good
reduction \cite[Theorem~2.2.4(i),(iii),(iv)]{Ces17}.
The prime-to-$p$ level extends too, with the same
pairing. Thus each $P_U$ reduces in $Y(n)$, away from the cusps,
and Lemma~\ref{lem:unram} puts it over $F_1^{\mathrm{ur}}$.
As in (c) fix one component, one residue point $x$ and an unbounded
set $\mathcal X$ of values of $X$.

Choose the chart, frame, excluded set and single surviving anchor
as in (c), using the rank-two Gauss--Manin bundle of the universal
elliptic scheme on $Y(n)$ and retaining its unramified model.
Use generators $e_{\tau_0},e_{c\tau_0}$ on the fixed $E$
for the first action and the same generators with labels exchanged
for the conjugate action. Put $u=r_{\tau_0}$ and
$\rho=r_{\tau_0}r_{c\tau_0}\in\Qbar^\times$ by
Lemma~\ref{lem:J}(b). Now $\xi_i=x_i+b_iJ$ with $x_i,b_i\in K$,
where $\xi_i$ is defined as in (d) without imposing $K$-linearity.
Since $(b_iJ)^*=J^*b_i^*$, in the indicated basis we have
\[
 [\xi_i^*]=
 \begin{pmatrix}
 \tau_0(x_i)&(c\tau_0)(b_i)\,u\\
 \tau_0(b_i)\,\rho/u&(c\tau_0)(x_i)
 \end{pmatrix}.
\]
Take $Z$ to be the closure over $\Qbar$ of $u$. In the fixed field
$L'$ of (d) include $\rho$ as well as the field of definition
of $Z$, the basis and the anchor quotient. With $M_i=L_{U_i}L'$
we again have $[M_i:L']\le X$. Formula \eqref{eq:transport-param}
for the single block, with $u$ replaced by the variable, gives
the adjoint observations of degree at most four, with denominator
nonzero at $u$, by the same calculation. As in (e), the traceless
summand of the endomorphisms of the Gauss--Manin bundle satisfies
\ref{H:TG}. The count and bounded multiplicity above give
\ref{H:sample}(a) after finite exclusions, and the height,
disc and transport arguments give the remaining conditions.
Theorem~\ref{thm:interp} yields $3\dim Z\ge3$, so $\dim Z=1$.
\qed

\begin{remark}\label{rem:sharp}
For $d=1$ the data of the preceding proof satisfy
\ref{H:mon}--\ref{H:sample} with $b=3$, and Theorem~\ref{thm:relative}
gives $t=1$.  Thus $3t=b$ in this case, and Theorem~\ref{thm:interp} does
not hold with $3$ replaced by any smaller constant.
\end{remark}

\section{\texorpdfstring{The crystalline CM period symbol and Theorem~\ref{thm:Aintro}}{The crystalline CM period symbol and Theorem 5}}
\label{sec:symbol}

In this section $K\subset\Qbar$ is a Galois CM field of degree $2d$,
unramified at $p$, and $\Gamma$, $s$, $c$, $\cW_K$, $\sP$, $\sigma$ and
$F_\sigma$ are as in the introduction and Section~\ref{subsec:cris}.

\subsection{CM lines}

\begin{definition}\label{def:cmline}
A \emph{$K$-CM line} is a triple $(A,E,\chi)$ where $A$ is an abelian
variety over a number field $F\subset\Qbar$ with good reduction at the place
$v$ induced by $\Qbar\subset\Qpbar$, $E\subset\End^0(A)$ is a commutative
semisimple $\Q$-algebra of endomorphisms defined over $F$, and
$\chi\colon E\to K$ is a ring homomorphism such that the eigenspace
\[
  \ell_\chi=\{x\in H^1_{\mathrm{dR}}(A/F)\otimes_F\Qbar:\ u^*x=\chi(u)x
  \text{ for all }u\in E\}
\]
is a line.  For $g\in\Gamma$ we write $g\chi=g\circ\chi$, and $h(g\chi)=1$
if $\ell_{g\chi}\subset\Fil^1$ and $h(g\chi)=0$ otherwise.  The
\emph{Hodge vector} of $(A,E,\chi)$ is
$v_{A,E,\chi}(g)=h(g\chi)-\frac12$.
\end{definition}

For example, if $A$ has complex multiplication by $K$ of type $\Phi$,
defined over $F$, then $(A,K,\tau)$ is a $K$-CM line for every
$\tau\in\Gamma$, and $v_{A,K,\tau}(g)=\mathbf 1_\Phi(g\tau)-\frac12$ is the
vector $v_{A,\tau}$ of the introduction, by \ref{I:CM}.

\begin{lemma}\label{lem:cmline}
Let $(A,E,\chi)$ be a $K$-CM line.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every $g\in\Gamma$ the eigenspace $\ell_{g\chi}$ is a line, and
  $v_{A,E,\chi}\in\cW_K$.
\item $F_\sigma$ maps $\ell_\chi\otimes\Qpbar$ onto
  $\ell_{s\chi}\otimes\Qpbar$.  If $e_\chi$, $e_{s\chi}$ are generators of
  $\ell_\chi$, $\ell_{s\chi}$, then $F_\sigma e_\chi=f_{A,E,\chi}e_{s\chi}$
  with $f_{A,E,\chi}\in\Qpbar^\times$, and the class
  $[f_{A,E,\chi}]\in\sP$ does not depend on the generators or on enlarging
  $F$.
\item The Hodge vectors $v_{A,K,\tau}$ of abelian varieties with complex
  multiplication by $K$ span $\cW_K$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $E$ acts on the rational Betti cohomology of $A$, and the comparison
with de Rham cohomology over $\C$ is $E$-equivariant.  The eigenspaces of
the characters in one $\Gal(\Qbar/\Q)$-orbit of characters of $E$ on a
$\Q$-vector space have equal dimensions, so $\ell_{g\chi}$ is a line.  The
Hodge decomposition is $E$-stable, so each line $\ell_\psi\otimes\C$ lies in
$H^{1,0}$ or in $H^{0,1}$, and complex conjugation of the coefficients of
Betti cohomology maps the $\psi$-line in $H^{1,0}$ to the $c\psi$-line in
$H^{0,1}$, where $c\psi$ is $\psi$ followed by complex conjugation, which is
$c$ on $K$.  Hence $h(cg\chi)=1-h(g\chi)$ and $v(cg)=-v(g)$.

(b) For $u\in E$ and $x\in\ell_\chi\otimes\Qpbar$ we have
$u^*F_\sigma x=F_\sigma u^*x=\sigma(\chi(u))F_\sigma x=(s\chi)(u)F_\sigma
x$, since $u$ is defined over $F$ and $\sigma$ restricts to $s$ on $K$.  So
$F_\sigma$ maps each eigenspace into the eigenspace of the composed
character, and, being bijective, onto it.  Replacing $e_\chi$, $e_{s\chi}$
by $\mu e_\chi$, $\mu'e_{s\chi}$ with $\mu,\mu'\in\Qbar^\times$ multiplies
$f_{A,E,\chi}$ by $\sigma(\mu)/\mu'\in\Qbar^\times$; $F_\sigma$ does not
change when $F$ is enlarged.

(c) By \ref{I:CM} every CM type of $K$ occurs, with good reduction at $v$
after enlarging the field.  If $\Phi_1,\Phi_2$ differ at one pair, with
$\tau_0\in\Phi_1$ and $c\tau_0\in\Phi_2$, then
$v_{A_1,K,\tau}-v_{A_2,K,\tau}$ is the function equal to $1$ at
$\tau_0\tau^{-1}$, to $-1$ at $c\tau_0\tau^{-1}$ and to $0$ elsewhere.  As
$\tau_0$ and $\tau$ vary these functions span $\cW_K$.
\end{proof}

\subsection{Hodge classes and the symbol}

The following theorem is the input that makes the symbol well defined.

\begin{citedthm}[Deligne and Blasius, tensor form]
Let $T$ be a tensor product of first cohomologies of abelian varieties
and their duals, over a number field $F$, with all varieties of good
reduction at $v$. Write $w=2m$ for its weight and take a rational
$t\in T_B$ of type $(m,m)$. Put
$\widetilde t=t\otimes(2\pi i)^m\in T_B(m)$, using
$\Q(1)_B=2\pi i\Q$. There is a finite extension $F'/F$ in $\Qbar$
such that
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\widetilde t_{\mathrm{dR}}\in T_{\mathrm{dR}}(m)(F')$
  and $\widetilde t_{\mathrm{et}}\in T_{\mathrm{et}}(m)$ is fixed by
  $\Gal(\Qbar/F')$,
\item these two realizations correspond under the $p$-adic de Rham
  comparison, and $\widetilde t_{\mathrm{dR}}$ belongs to the
  crystalline subspace over $K'_0$, the maximal unramified subfield
  of $F'_v$, with twisted Frobenius equal to the identity on this class.
\end{enumerate}
Write $\widetilde t_{\mathrm{dR}}=u_t\otimes 1_m$ in the standard
de Rham Tate basis. Thus $u_t$ is algebraic in the untwisted tensor
space. Under \ref{F:BO} it lies in
$T_{\mathrm{cris}}\otimes_{K_0}K'_0$ and
\[
  \phi u_t=p^m u_t,\qquad F_\sigma u_t=p^m u_t .
\]
Here $\phi$ includes Witt Frobenius on the extended coefficient field.
Under ordinary Betti-to-de Rham comparison the image of $t$ is
$(2\pi i)^{-m}u_t$. Its untwisted \'etale realization transforms
over $F'$ by the inverse $m$-th power of the cyclotomic character.
\end{citedthm}

To see the reduction to cohomology, let $r$ factors be ordinary and
$b$ dual. Choose polarizations over a common finite extension.
The pairing with values in $\Q(-1)$ identifies
$H^1{}^\vee$ with $H^1(1)$ compatibly with the realizations.
Thus $w=r-b$ and $j=m+b=(r+b)/2$. By K\"unneth, $T(m)$ identifies
with the summand of $H^{2j}(D)(j)$ having degree one on each factor
of the product $D$ of the $r+b$ varieties, with repetitions.
The empty tensor is the unit. This also treats $m<0$.

Over $\C$ the Betti class with its comparison images is Hodge for the
given embedding. It is absolute by \cite[Main Theorem~2.11]{Del82}.
By \cite[Proposition~2.9(a) and the definitions after Remark~2.10]{Del82}
it descends as an absolute class to $\Qbar$, since $D$ has a model
there. Proposition~2.9(b) gives finite Galois image on the absolute
classes. We can therefore take one finite field of definition $F'$
for the data and any finite list of such classes. This proves (a).
Apply Blasius's preprint
\cite[MPI/92-59, (0.2)--(0.3), pp.~1--2, and \S\S5.1--5.3, pp.~13--14]{Bla92}
to $D/F'$ and the class in $H^{2j}(D)(j)$.  Theorem~5.3 of that
preprint, with the convention of \S5.2, gives the crystalline
assertion of (b) at every good place, including those over $2$.
Good reduction persists under extension and products.  The theorem
does not require $F'_v$ to be unramified.

In the notation of crystalline comparison the invariant is
\[
 \widetilde t_{\mathrm{et}}\otimes1\ \in\
 D_{\mathrm{cris}}(T_{\mathrm{et}}(m))
 =\bigl(T_{\mathrm{et}}(m)\otimes_{\Q_p}B_{\mathrm{cris}}\bigr)^{
       \Gal(\Qpbar/F'_v)} .
\]
It is fixed by the Frobenius on the period ring. In the coordinates
of $T$ the crystalline Frobenius of $T(m)$ is $p^{-m}\phi$.
This gives the formula for $u_t$, since $\sigma$ restricts to Witt
Frobenius on $K'_0$. The two untwisted comparison rules follow from
the realizations of $\Q(m)$. For the general crystalline comparison
at all primes see also \cite[Theorem~1.1(i)]{BMS18}.

\begin{lemma}\label{lem:symbol}
Let $(A_i,E_i,\chi_i)$, $1\le i\le n$, be $K$-CM lines with Hodge vectors
$v_i$ and coefficients $f_i=f_{A_i,E_i,\chi_i}$.  If $n_i\in\Z$ and
$\sum_in_iv_i=0$, then $\prod_if_i^{n_i}\in\Qbar^\times$.  Consequently
there is a unique $\Q$-linear map
\[
  \sF\colon\cW_K\to\sP\qquad\text{with}\qquad
  \sF(v_{A,E,\chi})=[f_{A,E,\chi}]
\]
for every $K$-CM line $(A,E,\chi)$.
\end{lemma}

\begin{proof}
Put $w=\sum_i n_i$. The relation gives
$\sum_i n_i h(g\chi_i)=w/2$ for every $g\in\Gamma$, so already at
$g=1$ we obtain $m=w/2\in\Z$. Work over a common number field
containing $K$ and defining the data. For a space $M$ write
$M^{[a]}=M^{\otimes a}$ for $a\ge0$ and
$M^{[a]}=(M^\vee)^{\otimes(-a)}$ for $a<0$, with the unit at zero.
Use the same convention for generators of lines, taking the dual
generator of value one. Set
\[
 T=\bigotimes_i H^1(A_i)^{[n_i]},\qquad
 E'=\bigotimes_i E_i^{\otimes |n_i|},\qquad
 \chi'=\bigotimes_i\chi_i^{\otimes |n_i|}.
\]
On a dual factor use the transpose action, an action because $E_i$
is commutative. By the character decompositions for the semisimple
algebras, the line for $g\chi'$ is
$L^g=\bigotimes_i\ell_{g\chi_i}^{[n_i]}$ in de Rham cohomology,
with the dual of each line realized by annihilating the other
eigenspaces. Its first Hodge index is $\sum_i n_i h(g\chi_i)=m$,
since duality negates that index. Its type is therefore $(m,m)$.

Let $\Omega$ be the set of distinct $g\chi'$. This is the full orbit
on coefficients since $K/\Q$ is Galois. The direct sum of the Betti
lines over $\Omega$ descends by Galois descent to a rational subspace
$V\subset T_B$. Every vector of $V(m)$ has type $(0,0)$.
Apply the cited theorem to a rational basis of $V$ with its Tate
twists, over one common extension, and let $V_{\mathrm{dR}}$ be the
$\Qbar$-span of the resulting $u_t$. Betti--de Rham comparison respects
the character spaces and the common factor $(2\pi i)^m$ does not
change their complex span. Hence, first over $\C$ and then by faithful
scalar extension over $\Qbar$,
\[
  V_{\mathrm{dR}}=\bigoplus_{\psi\in\Omega} L_{\mathrm{dR},\psi},
  \qquad L_{\mathrm{dR},g\chi'}=L^g .
\]
In particular it contains $L^1$. Since $F_\sigma u_t=p^m u_t$ and
$\sigma(\Qbar)=\Qbar$, the space $V_{\mathrm{dR}}$ is stable under
$F_\sigma$.

Take $e=\bigotimes_i e_{\chi_i}^{[n_i]}$ and
$e'=\bigotimes_i e_{s\chi_i}^{[n_i]}$. Evaluation on a generator
and its dual is $1$, so transport on the dual line has coefficient
$f_i^{-1}$. Consequently
\[
 F_\sigma e=\left(\prod_i f_i^{n_i}\right)e'.
\]
Both sides are nonzero and $F_\sigma e$ and $e'$ have algebraic
coordinates. Dividing at a nonzero coordinate of $e'$ proves
$\prod_i f_i^{n_i}\in\Qbar^\times$.

For the last assertion: by Lemma~\ref{lem:cmline} all Hodge vectors lie in
$\cW_K$ and span it.  The first assertion, together with the fact that
$\sP$ is a $\Q$-vector space, shows that $\sum_iq_iv_i\mapsto
\sum_iq_i[f_i]$ ($q_i\in\Q$) is well defined on rational combinations.
\end{proof}

We call $\sF$ the \emph{crystalline CM period symbol} of $K$.  Its
construction does not use \eqref{eq:A1}.

\begin{lemma}\label{lem:equivariance}
For $v\in\cW_K$ put $(C_sv)(g)=v(s^{-1}gs)$.  Then
$\sigma(\sF(v))=\sF(C_sv)$.
\end{lemma}

\begin{proof}
It suffices to treat a Hodge vector $v=v_{A,E,\chi}$.  The conjugate
$A^\sigma$ over $\sigma(F)$ carries the transported action $u\mapsto
u^\sigma$ of $E$, with good reduction at the place induced by
$\Qbar\subset\Qpbar$.  By Section~\ref{subsec:cris}, $\sigma^*e_\chi$ is
an algebraic vector with $(u^\sigma)^*\sigma^*e_\chi=\sigma(\chi(u))
\sigma^*e_\chi$, so $(A^\sigma,E,s\chi)$ is a $K$-CM line with generator
$\sigma^*e_\chi$, and $\sigma^*$ maps $\ell_\psi$ onto the $s\psi$-line of
$A^\sigma$ and preserves $\Fil^1$.  Hence
$v_{A^\sigma,E,s\chi}(g)=h_{A^\sigma}(s\cdot s^{-1}gs\chi)-\frac12
=h_A(s^{-1}gs\chi)-\frac12=(C_sv)(g)$.  By \eqref{eq:transport},
$F_\sigma\sigma^*e_\chi=\sigma^*(f_{A,E,\chi}e_{s\chi})=\sigma(f_{A,E,\chi})
\sigma^*e_{s\chi}$, so $f_{A^\sigma,E,s\chi}\doteqa\sigma(f_{A,E,\chi})$.
\end{proof}

\begin{lemma}\label{lem:iterate}
Let $(A,E,\chi)$ be a $K$-CM line with Hodge vector $v$, and $e\ge1$.
Then $F_\sigma^ee_\chi=f^{[e]}e_{s^e\chi}$ with
$[f^{[e]}]=\sF(v^{[e]})$, where
\[
  v^{[e]}(g)=\sum_{j=0}^{e-1}v\bigl(s^{j+1-e}gs^{e-1}\bigr).
\]
\end{lemma}

\begin{proof}
By induction, $f^{[e]}=\prod_{j=0}^{e-1}\sigma^{e-1-j}(f_{A,E,s^j\chi})$.
The Hodge vector of $(A,E,s^j\chi)$ is $g\mapsto v(gs^j)$, and by
Lemma~\ref{lem:equivariance} the class of
$\sigma^{e-1-j}(f_{A,E,s^j\chi})$ is $\sF$ of the function
$g\mapsto v(s^{-(e-1-j)}gs^{e-1-j}s^j)=v(s^{j+1-e}gs^{e-1})$.
\end{proof}

\subsection{\texorpdfstring{Proof of Theorem~\ref{thm:Aintro}}{Proof of Theorem 5}}

\begin{theorem}\label{thm:A}
Theorem~\ref{thm:Aintro} holds: assume \eqref{eq:A1}; then for all
$v_1,\dots,v_n\in\cW_K$ and all $a_i\in\Qpbar^\times$ with
$[a_i]=\sF(v_i)$,
\[
  \trdeg_{\Qbar}\Qbar(a_1,\dots,a_n)=\dim_\Q\spn(v_1,\dots,v_n),
\]
and the coefficients $f_{A,E,\chi}$ of all $K$-CM lines generate a field of
transcendence degree $d$ over $\Qbar$.
\end{theorem}

\begin{proof}
\emph{Step 1.}  Fix CM types $\Phi_1,\Phi_2$ of $K$ that differ at exactly
one pair $\{\tau_0,c\tau_0\}$, and $A_1,A_2$, $J$, $r_\tau$ as in
Lemma~\ref{lem:J} and Theorem~\ref{thm:relative}; we use the generators
$e_{i,\tau}$ of the eigenlines.

\emph{Step 2.}  By \eqref{eq:A1} and Lemma~\ref{lem:iterate},
$F_\sigma^ae_{i,\tau}=f^{(a)}_{i,\tau}e_{i,c\tau}$ with
$[f^{(a)}_{i,\tau}]=\sF(v^{[a]}_{A_i,K,\tau})$.  A nonzero integral multiple of $J$ is a homomorphism of special
fibres, so $J^*$ commutes with $F_\sigma$ by \ref{F:func} and rational
linearity. Applying $F_\sigma^a$ to $J^*e_{2,\tau}=r_\tau e_{1,\tau}$ gives
\begin{equation}\label{eq:76}
  \sigma^a(r_\tau)\,f^{(a)}_{1,\tau}=f^{(a)}_{2,\tau}\,r_{c\tau}.
\end{equation}

\emph{Step 3: $\sigma^a(r_\tau)\doteqa r_\tau$.}  The conjugate
$A_i^{\sigma^a}$ with the transported action $\iota_i^{\sigma^a}$ has type
$s^a\Phi_i=c\Phi_i$.  Twisting the action by $c$, the pair
$(A_i^{\sigma^a},\iota_i^{\sigma^a}\circ c)$ has type $(c\Phi_i)c=\Phi_i$,
because $c$ is central.  By \ref{I:CM} there is a $K$-linear isogeny
$\psi_i\colon(A_i,\iota_i)\to(A_i^{\sigma^a},\iota_i^{\sigma^a}\circ c)$ over
$\Qbar$.  The $\tau$-line of $(A_i^{\sigma^a},\iota_i^{\sigma^a}\circ c)$
is the $c\tau$-line of $(A_i^{\sigma^a},\iota_i^{\sigma^a})$, which is
spanned by $(\sigma^a)^*e_{i,\tau}$; so $\psi_i^*(\sigma^a)^*e_{i,\tau}=
\lambda_{i,\tau}e_{i,\tau}$ with $\lambda_{i,\tau}\in\Qbar^\times$.  The
transported quasi-isogeny $J^{\sigma^a}$ is $K$-linear for the transported
actions, hence also for the actions twisted by $c$, so
$J'=\bar\psi_2^{-1}\circ J^{\sigma^a}\circ\bar\psi_1$ is a $K$-linear
quasi-isogeny $\bar A_1\to\bar A_2$, and $J'=Jx$ with $x\in K^\times$ by
Lemma~\ref{lem:J}(a).  Using $(J^{\sigma^a})^*(\sigma^a)^*=(\sigma^a)^*J^*$
(Section~\ref{subsec:cris}),
\[
  J'^*e_{2,\tau}=\bar\psi_1^*(J^{\sigma^a})^*\lambda_{2,\tau}^{-1}
  (\sigma^a)^*e_{2,\tau}=\lambda_{2,\tau}^{-1}\lambda_{1,\tau}\,
  \sigma^a(r_\tau)\,e_{1,\tau},
\]
while $(Jx)^*e_{2,\tau}=x^*J^*e_{2,\tau}=\tau(x)\,r_\tau e_{1,\tau}$.  Hence
$\sigma^a(r_\tau)=\tau(x)\lambda_{2,\tau}\lambda_{1,\tau}^{-1}r_\tau\doteqa
r_\tau$.

\emph{Step 4.}  By Lemma~\ref{lem:J}(b), $r_{c\tau}\doteqa r_\tau^{-1}$.
With \eqref{eq:76} and Step~3,
\[
  r_\tau^2\doteqa f^{(a)}_{2,\tau}/f^{(a)}_{1,\tau},\qquad\text{so}\qquad
  2[r_\tau]=\sF\bigl(v^{[a]}_{A_2,K,\tau}-v^{[a]}_{A_1,K,\tau}\bigr)\in
  \sF(\cW_K).
\]

\emph{Step 5.}  Let $w_1,\dots,w_d$ be a basis of $\cW_K$ and
$b_k\in\Qpbar^\times$ with $[b_k]=\sF(w_k)$.  By Step~4, for each $j$ some
power $r_{\tau_j}^{2M}$ with $M\ge1$ is an algebraic number times a
monomial in the $b_k$; so $r_{\tau_j}$ is algebraic over
$\Qbar(b_1,\dots,b_d)$.  Theorem~\ref{thm:relative} gives
$d\le\trdeg_{\Qbar}\Qbar(b_1,\dots,b_d)\le d$, so $b_1,\dots,b_d$ are
algebraically independent, for every basis of $\cW_K$.  Now let
$v_1,\dots,v_n$ span a space of dimension $r$, and choose among them a
basis $v_{i_1},\dots,v_{i_r}$ of the span; extending it to a basis of
$\cW_K$ shows that $a_{i_1},\dots,a_{i_r}$ are algebraically independent,
and each $a_i$ is algebraic over $\Qbar(a_{i_1},\dots,a_{i_r})$ because
some power of $a_i$ is an algebraic number times a monomial in them.  This
proves the formula.  For the last assertion, every finite set of
coefficients $f_{A,E,\chi}$ generates a field of transcendence degree at
most $d$, by the formula and Lemma~\ref{lem:symbol}, and the coefficients of
CM lines whose Hodge vectors span $\cW_K$ (Lemma~\ref{lem:cmline}(c))
generate a field of transcendence degree $d$.
\end{proof}

\subsection{Iterates of Frobenius}

\begin{corollary}\label{cor:iterate}
Assume \eqref{eq:A1}.  Let $(A_i,E_i,\chi_i)$, $1\le i\le n$, be $K$-CM
lines with Hodge vectors $v_i$, let $V=\spn(v_1,\dots,v_n)$, let $e\ge1$,
and let $f^{[e]}_i$ be the coefficients of $F_\sigma^e$ as in
Lemma~\textup{\ref{lem:iterate}}.  Put $(L_sv)(g)=v(s^{-1}g)$.  Then
\[
  \trdeg_{\Qbar}\Qbar\bigl(f^{[e]}_1,\dots,f^{[e]}_n\bigr)
  =\dim V-\dim\bigl(V\cap\ker(1-L_s^e)\bigr).
\]
\end{corollary}

\begin{proof}
Let $(R v)(g)=v(gs^{e-1})$ and $S_e=\sum_{i=0}^{e-1}L_s^i$; both preserve
$\cW_K$ because $c$ is central, $R$ is invertible, and $L_s$ and $R$
commute.  By Lemma~\ref{lem:iterate}, $v_i^{[e]}=S_eRv_i$, so by
Theorem~\ref{thm:Aintro} the transcendence degree is $\dim S_eR(V)=\dim RS_e(V)=\dim
S_e(V)=\dim V-\dim(V\cap\ker S_e)$.  By \eqref{eq:A1},
$L_s^a=L_c=-1$ on $\cW_K$, so $L_s$ has no eigenvalue $1$ there, and
$(1-L_s)S_e=1-L_s^e$ with $1-L_s$ invertible gives $\ker S_e=\ker(1-L_s^e)$
on $\cW_K$.
\end{proof}

\section{\texorpdfstring{Morita gamma values: proof of Theorem~\ref{thm:B}}{Morita gamma values: proof of Theorem 2}}
\label{sec:gamma}

Let $N\ge3$, $p\nmid N$, $K=\Q(\zeta_N)\subset\Qbar$ and
$\Gamma=\Gal(K/\Q)=(\Z/N\Z)^\times$, where $g$ acts by $\zeta_N\mapsto
\zeta_N^g$.  Then $K$ is a Galois CM field of degree $2d=\varphi(N)$,
unramified at $p$, the Frobenius $s$ is the class of $p$, and $c$ is the
class of $-1$; so hypothesis \eqref{eq:A1} is the hypothesis
$p^a\equiv-1\pmod N$ of Theorem~\ref{thm:B}.  For an integer $m$ let $\langle
m\rangle\in\{0,\dots,N-1\}$ be its residue, and for $m\not\equiv0$ put
\[
  \beta_m(g)=\Bigl\{\frac{gm}{N}\Bigr\}-\frac12\qquad(g\in\Gamma),
  \qquad\beta_m=0\ \text{ if }m\equiv0 .
\]
Then $\beta_m(-g)=-\beta_m(g)$, so $\beta_m\in\cW_K$, and
$\beta_{-m}=-\beta_m$.

\subsection{Fermat curves}

Let $X_N$ be the smooth projective Fermat curve $X^N+Y^N=Z^N$ over $\Q$,
with affine chart $x^N+y^N=1$. It has good reduction at every prime not
dividing $N$. The group $\mu_N\times\mu_N$ acts on $X_N$ over $K$ by
$(\zeta,\zeta')\cdot(x,y)=(\zeta x,\zeta'y)$.  Let $E$ be the image of the
group algebra in $\End^0(J_N)$, $J_N$ the Jacobian, chosen so that the
element $(\zeta,\zeta')$ acts on $H^1_{\mathrm{dR}}(J_N)=
H^1_{\mathrm{dR}}(X_N)$ by pullback along the automorphism; for integers
$a,b$ let $\chi_{a,b}$ be the character $(\zeta,\zeta')\mapsto\zeta^a\zeta'^b$.
We use \cite[\S2, p.~198, Lemma~1 and preceding discussion]{Gro78}
with $r=a$, $s=b$ and $t=\langle-a-b\rangle$.

\begin{citedthm}[Fermat cohomology]
For integers $0<a,b<N$ with $a+b\ne N$ the differentials
$\omega_{a,b}=x^{a-1}y^{b-N}\,dx$ define classes in
$H^1_{\mathrm{dR}}(X_N/\Q)$ that form a basis, $(\zeta,\zeta')$ acts on
$\omega_{a,b}$ by $\zeta^a\zeta'^b$, and $\omega_{a,b}\in\Fil^1$ if and only
if $a+b<N$.
\end{citedthm}

In particular, for $a,b,a+b\not\equiv0\pmod N$ the eigenspace of
$\chi_{a,b}$ is the line spanned by the $\Q$-rational form
$\omega_{\langle a\rangle,\langle b\rangle}$, and $(J_N,E,\chi_{a,b})$, over
$F=K$, is a $K$-CM line in the sense of Definition~\ref{def:cmline}.

\begin{lemma}\label{lem:fermatvector}
For $a,b,a+b\not\equiv0\pmod N$ the Hodge vector of $(J_N,E,\chi_{a,b})$
is $v_{a,b}=-\beta_a-\beta_b+\beta_{a+b}$.
\end{lemma}

\begin{proof}
Since $g\chi_{a,b}=\chi_{ga,gb}$, we have $v_{a,b}(g)=\frac12$ if
$\{ga/N\}+\{gb/N\}<1$ and $-\frac12$ otherwise.  If $\{x\}+\{y\}<1$ then
$\{x+y\}=\{x\}+\{y\}$, and otherwise $\{x+y\}=\{x\}+\{y\}-1$; so
$-\beta_a(g)-\beta_b(g)+\beta_{a+b}(g)=\{x+y\}-\{x\}-\{y\}+\frac12$, with
$x=ga/N$, $y=gb/N$, takes the same values.
\end{proof}

\begin{lemma}\label{lem:span}
The vectors $\beta_m$, $m\not\equiv0\pmod N$, span $\cW_K$; in
particular their span has dimension $\varphi(N)/2$.
\end{lemma}

\begin{proof}
The span $\Sigma$ is stable under the translations $v\mapsto v(\cdot\,h)$,
since $\beta_m(gh)=\beta_{hm}(g)$.  So $\Sigma\otimes\C$ is a sum of lines
spanned by characters of $\Gamma$, all odd, and it suffices to show that
every odd character $\chi$ has a nonzero inner product with some
$\beta_m$.  Let $\chi$ be induced by the primitive character $\chi_f$ of
conductor $f\mid N$; then $f\ge3$.  For $m=N/f$ the function $\beta_m(g)=
\{g/f\}-\frac12$ depends only on $g$ modulo $f$, and since
$(\Z/N\Z)^\times\to(\Z/f\Z)^\times$ is surjective with fibres of size
$\varphi(N)/\varphi(f)$,
\[
  \sum_{g\in\Gamma}\beta_m(g)\overline{\chi(g)}
  =\frac{\varphi(N)}{\varphi(f)}\sum_{h\in(\Z/f\Z)^\times}
  \Bigl(\frac hf-\frac12\Bigr)\overline{\chi_f}(h)
  =\frac{\varphi(N)}{\varphi(f)}\,B_{1,\overline{\chi_f}}
\]
with $h$ running over $1\le h<f$, $(h,f)=1$.
It remains to see that $B_{1,\psi}:=f^{-1}\sum_{h=1}^{f}\psi(h)h\ne0$ for a
primitive odd character $\psi$ of conductor $f\ge3$; the display above is
$B_{1,\overline{\chi_f}}$, since $\sum_h\overline{\chi_f}(h)=0$.  Put
$\mathbf e(x)=e^{2\pi ix}$,
$\mathfrak g(\bar\psi)=\sum_{a=1}^f\bar\psi(a)\mathbf e(a/f)$ and
$S(n)=\sum_{a=1}^f\bar\psi(a)\mathbf e(an/f)$.  If $(n,f)=1$, then
$S(n)=\psi(n)\mathfrak g(\bar\psi)$ by $a\mapsto an^{-1}$.  If $d=(n,f)>1$,
primitivity gives $c\equiv1\bmod f/d$, prime to $f$, with $\psi(c)\ne1$;
then $a\mapsto ca$ gives $S(n)=\bar\psi(c)S(n)$, so
$S(n)=0=\psi(n)\mathfrak g(\bar\psi)$.  Orthogonality gives
$\sum_{n=1}^f|S(n)|^2=f\varphi(f)$, whence $|\mathfrak g(\bar\psi)|^2=f$.
For $0<\theta<2\pi$,
$s_R(\theta)=\sum_{n\le R}\sin(n\theta)/n=\frac{\pi-\theta}2+\int_\pi^\theta
\frac{\sin((R+\frac12)t)}{2\sin(t/2)}\,dt\to\frac{\pi-\theta}2$ as
$R\to\infty$, the integral being $O_\theta(1/R)$ after one integration by
parts.  As $\psi$ is odd, $\bar\psi(f-a)=-\bar\psi(a)$, so the cosine terms
cancel and $\sum_{n\le R}\psi(n)/n=i\,\mathfrak g(\bar\psi)^{-1}
\sum_{a=1}^{f-1}\bar\psi(a)s_R(2\pi a/f)$.  Letting $R\to\infty$, and using
\cite[Lecture~19, Lemma~19.9, p.~8]{Sut18} for $L(1,\psi)=\sum_n\psi(n)/n$,
\[
  L(1,\psi)=\frac{\pi i}{\mathfrak g(\bar\psi)}\sum_{a=1}^{f-1}\bar\psi(a)
  \Bigl(\frac12-\frac af\Bigr)=-\frac{\pi i}{\mathfrak g(\bar\psi)}\,
  B_{1,\bar\psi}.
\]
Since $L(1,\psi)\ne0$ \cite[Lecture~19, Theorem~19.16, p.~11]{Sut18},
$B_{1,\bar\psi}\ne0$; applied to $\bar\psi$, this gives $B_{1,\psi}\ne0$.
Since each odd character occurs once in $\cW_K\otimes\C$, $\Sigma=\cW_K$.
\end{proof}

\subsection{The gamma formula}

For an integer $m$ put $G_m=[\Gp(m/N)]\in\sP$.  Since
$\Gp(x+1)/\Gp(x)\in\{-x,-1\}$ for $x\in\Z_p$ by \eqref{e5:fe}, $G_m$ depends only on $m$ modulo $N$, and
$G_0=[\Gp(0)]=0$.  The reflection formula $\Gp(x)\Gp(1-x)=\pm1$
\eqref{e5:refl} gives $G_m+G_{-m}=0$.

For odd $p\nmid N$ compare Coleman's good-reduction formula in
Kashio \cite[arXiv:1502.04397v2, \S3, Definition~1, (22)--(23) and
Theorem~1(i)]{Kas15}.  Take $(m,i,j)=(N,a,b)$ and a Weil element
of degree one.  The differential $\eta_{a/N,b/N}$ is $\omega_{a,b}$,
and the target indices are $(a',b')=(\langle pa\rangle,\langle pb\rangle)$.
Up to algebraic factors the coefficient is the reciprocal of the
bracket beta function at $(a'/N,b'/N)$.  Its gamma arguments are
$p$-integral, so Definition~1 gives the Morita quotient
\eqref{eq:coleman}.  We prove the formula in our basis by the method
of Section~\ref{subsec:xigamma} for every $p\nmid N$, including $2$.
For $N=3$, $(a,b)=(1,1)$ and $p\equiv-1\pmod3$, this is
Proposition~\ref{prop:xigamma}.

\begin{proposition}\label{prop:coleman}
Let $p\nmid N$, let $0<a,b<N$ with $a+b\ne N$, and let $a'=\langle pa\rangle$,
$b'=\langle pb\rangle$.  The crystalline Frobenius $F_p$ of $X_N$ over
$\Z_p$, which is $\Q_p$-linear on $H^1_{\mathrm{dR}}(X_N/\Q_p)$, satisfies
$F_p\,\omega_{a,b}=c_{a,b}\,\omega_{a',b'}$ with $c_{a,b}\in\Q_p^\times$ and
\begin{equation}\label{eq:coleman}
  c_{a,b}\doteqa\frac{\Gp\bigl(\langle a'+b'\rangle/N\bigr)}
  {\Gp(a'/N)\,\Gp(b'/N)} .
\end{equation}
More precisely, put $\epsilon_{a,b}=1$ if $\lfloor pa/N\rfloor>
p-1-\lfloor pb/N\rfloor$ and $\epsilon_{a,b}=0$ otherwise.  If
$\langle ga\rangle+\langle gb\rangle<N$ for some $g$ in the subgroup of
$(\Z/N\Z)^\times$ generated by $p$, then
\begin{equation}\label{eq:colemanexact}
  c_{a,b}=p^{1-\epsilon_{a,b}}\Bigl(1-\frac{a+b}N\Bigr)^{-\epsilon_{a,b}}
  \frac{\Gp(1-a'/N)\,\Gp(1-b'/N)}{\Gp\bigl(1-(a'+b')/N\bigr)\,\Gp(1)} .
\end{equation}
\end{proposition}

\begin{proof}
\emph{The coefficient.}  For $u\in\mu_N\times\mu_N$, which is defined over
$K$, $u^*F_\sigma=F_\sigma u^*$ (Section~\ref{subsec:cris}), so, as
$\sigma(\zeta)=\zeta^p$ for $\zeta\in\mu_N$, $F_\sigma$ maps the
$\chi_{a,b}$-line onto the $\chi_{pa,pb}$-line, spanned by
$\omega_{a',b'}$ ($a'+b'\not\equiv0$ as $p\nmid N$).  As $F_\sigma=F_p$ on
the $\Q$-rational class $\omega_{a,b}$, $c_{a,b}\in\Q_p$, and $c_{a,b}\ne0$
since $F_p$ is bijective after inverting~$p$.

\emph{The congruence.}  Let $\cR=\Z_p[x,y,y^{-1}]/(x^N+y^N-1)$, the ring of
the affine open of the smooth model of $X_N$ where $y$ is invertible.  Since
$(1-x^N)^p\equiv1-x^{Np}\pmod p$, also for $p=2$, we have
$(1-x^{Np})/y^{Np}=1+pw$ with $w\in\cR$, and $\Fr(x)=x^p$,
$\Fr(y)=y^p(1+pw)^{1/N}$ define, modulo every $p^s$, a lift of Frobenius
(the binomial coefficients of $1/N$ lie in $\Z_p$).  At $(0,1)$, $x$ is a
parameter, $y=(1-x^N)^{1/N}$ and $\Fr(y)=(1-x^{Np})^{1/N}$ in $\Z_p[[x]]$, so,
with $\alpha=1-b/N$ and $\alpha'=1-b'/N$,
\[
  \Fr^*\omega_{a,b}=p\sum_{l\ge0}\frac{(\alpha)_l}{l!}x^{pa-1+pNl}dx,\qquad
  \omega_{a',b'}=\sum_{k\ge0}\frac{(\alpha')_k}{k!}x^{a'-1+Nk}dx .
\]
The proof of Lemma~\ref{lem:congruence} applies with two changes.  The
class of $\omega_{a,b}$ need not be integral: let $h=p^{\nu_1}[\omega_{a,b}]$
be integral, and let $\theta_0,\theta\in\Omega^1_\cR$ represent the
restrictions of $h$ and of $F_ph$ to this affine open.  Both $\omega_{a,b}$
and $\omega_{a',b'}$ are regular there, so $\theta_0-p^{\nu_1}\omega_{a,b}
=dg_0$ and $\theta-p^{\nu_1}c_{a,b}\omega_{a',b'}=dg$ with
$g_0,g\in\cR[1/p]$.  Modulo $p^s$, $\theta$ and $\Fr^*\theta_0$ have the
same class by parts~(a) and~(b) of the theorem quoted in
Section~\ref{subsec:xi}; clearing the denominators of $g_0$, $g$ and
$c_{a,b}$ gives $\nu_0$ with
$v_p\bigl([x^{m-1}dx](\Fr^*\omega_{a,b}-c_{a,b}\omega_{a',b'})\bigr)\ge
v_p(m)-\nu_0$ for all $m\ge1$.

\emph{Extraction.}  Let $\delta=\lfloor pa/N\rfloor$ and $j_0=p-1-
\lfloor pb/N\rfloor$, so $pa=a'+N\delta$ and $p\alpha=\alpha'+j_0$.  For
$n\ge1$ let $l_n\in[0,p^n)$ with $l_n\equiv-a/N\pmod{p^n}$, $k_n=\delta+pl_n$
and $m_n=p(a+Nl_n)=a'+Nk_n$, so $v_p(m_n)\ge n+1$.  The coefficients of
$x^{m_n-1}dx$ are $p\mathfrak a_n$ and $\mathfrak b_n$, with
$\mathfrak a_n=(\alpha)_{l_n}/l_n!$ and $\mathfrak b_n=(\alpha')_{k_n}/k_n!$,
so $v_p(p\mathfrak a_n-c_{a,b}\mathfrak b_n)\ge n+1-\nu_0$.  A factor
$\alpha'+i$ of $(\alpha')_{k_n}$ is divisible by $p$ exactly when
$i=j_0+pt$, and then $\alpha'+i=p(\alpha+t)$; these are the $t\le l_n-1$,
and also $t=l_n$ when $\epsilon_{a,b}=1$.  The multiples of $p$ in
$\{1,\dots,k_n\}$ are $p,\dots,pl_n$.  Removing these factors and applying
\eqref{e5:shift} to the others, as in Lemma~\ref{lem:valuations},
\[
  \mathfrak b_n=U_n\,p^{\epsilon_{a,b}}(\alpha+l_n)^{\epsilon_{a,b}}\,
  \mathfrak a_n,\qquad
  U_n=\frac{\Gp(\alpha'+k_n)\,\Gp(1)}{\Gp(\alpha')\,\Gp(1+k_n)}\in\Z_p^\times .
\]
Counting multiples of $p^j$ as in Lemma~\ref{lem:valuations}, $p^j$
contributes $1$ to $v_p(\mathfrak a_n)$ for $j\le n$ with $p^j\ge N$ exactly
when $\langle ap^{-j}\rangle+\langle bp^{-j}\rangle>N$ (compare the residues
$(p^j\langle ap^{-j}\rangle-a)/N$ of $l_n$ and
$(p^j(N-\langle bp^{-j}\rangle)-(N-b))/N$ of $-\alpha$ modulo $p^j$), and the
other $j$ contribute $O(1)$ in total (those with $p^j<N$, and those with
$j>n$, which contribute only if $p^j<N(l_n+1)\le Np^n$); as
$\alpha+l_n\to1-(a+b)/N\ne0$, also
$v_p(\mathfrak b_n)=v_p(\mathfrak a_n)+O(1)$.  The condition is periodic in
$j$, and fails for some $j$ in each period by hypothesis, so
$n-v_p(\mathfrak b_n)\to\infty$.  Dividing by $\mathfrak b_n$,
$c_{a,b}=\lim_np\mathfrak a_n/\mathfrak b_n$.  As $n\to\infty$,
$l_n\to-a/N$, $k_n\to-a'/N$ and $\alpha'+k_n\to1-(a'+b')/N$, and continuity
of $\Gp$ gives \eqref{eq:colemanexact}.

\emph{The class.}  By \eqref{e5:fe} and \eqref{e5:refl},
\eqref{eq:colemanexact} gives \eqref{eq:coleman}; if $a'+b'>N$, use
$\Gp(x-1)\doteqa\Gp(x)$.  If no $\langle ga\rangle+\langle gb\rangle$ is
less than $N$, then all $\langle-ga\rangle+\langle-gb\rangle$ are, so
\eqref{eq:coleman} holds for $(N-a,N-b)$.  The pairing \ref{F:func} of the
principal polarization of $J_N$ pairs the $\chi_{a,b}$-line with the
$\chi_{-a,-b}$-line, with a nonzero rational value on $\omega_{a,b}$,
$\omega_{N-a,N-b}$, and $F_p$ multiplies it by $p$; so $c_{a,b}c_{N-a,N-b}
\in p\Q^\times$, and \eqref{eq:coleman} for $(a,b)$ follows by the
reflection formula.
\end{proof}

Since $\omega_{a,b}$ is defined over $\Q$, the semilinear map $F_\sigma$
of Section~\ref{subsec:cris} agrees with $F_p$ on it, so
$f_{J_N,E,\chi_{a,b}}=c_{a,b}$ for the generators $\omega_{a,b}$ and
$\omega_{a',b'}$, which is consistent with Lemma~\ref{lem:cmline}(b) as
$s\chi_{a,b}=\chi_{pa,pb}$. For arbitrary integer labels
$a,b,a+b\not\equiv0\pmod N$, the coefficient $c_{a,b}$ denotes
$c_{\langle a\rangle,\langle b\rangle}$, using representatives in
$\{1,\dots,N-1\}$.

\begin{lemma}\label{lem:FGamma}
$\sF(\beta_m)=G_{pm}$ for every integer $m$.
\end{lemma}

\begin{proof}
For $a,b,a+b\not\equiv0$, Lemmas~\ref{lem:symbol} and~\ref{lem:fermatvector}
and \eqref{eq:coleman} give
\begin{equation}\label{eq:99}
  \sF(-\beta_a-\beta_b+\beta_{a+b})=[c_{a,b}]=-G_{pa}-G_{pb}+G_{p(a+b)} .
\end{equation}
Put $\delta(m)=\sF(\beta_m)-G_{pm}$.  Then $\delta(0)=0$; by \eqref{eq:99},
$\delta(a+b)=\delta(a)+\delta(b)$ when $a,b,a+b\not\equiv0$; and when
$a\not\equiv0$, $\delta(a)+\delta(-a)=\sF(\beta_a+\beta_{-a})-(G_{pa}
+G_{-pa})=0=\delta(0)$.  So $\delta$ is a homomorphism $\Z/N\Z\to\sP$, and
$\delta=0$ because $\sP$ is torsion-free.
\end{proof}

\subsection{\texorpdfstring{Proofs of Theorem~\ref{thm:B} and Corollaries~\ref{cor:examples} and~\ref{cor:twoplaces}}{Proofs of Theorem 2 and Corollaries 3 and 4}}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Let $a_1,\dots,a_l$ be integers not divisible by $N$, and let $p^{-1}$
denote an inverse of $p$ modulo $N$.  By Lemma~\ref{lem:FGamma},
$\Gp(a_i/N)$ represents $G_{a_i}=\sF(\beta_{p^{-1}a_i})$.  By Theorem~\ref{thm:Aintro},
\[
  \trdeg_{\Qbar}\Qbar\bigl(\Gp(a_1/N),\dots,\Gp(a_l/N)\bigr)
  =\dim_\Q\spn\bigl(\beta_{p^{-1}a_1},\dots,\beta_{p^{-1}a_l}\bigr).
\]
Since $\beta_{p^{-1}a}(g)=\beta_a(gp^{-1})$, this is the rank of the matrix
$(\beta_{a_i}(g))_{i,g}$ with its columns permuted, which is
\eqref{eq:rank}.  Taking $a_i=i$ for $1\le i<N$ and using
Lemma~\ref{lem:span} gives \eqref{eq:B2}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:examples}]
(a) Since $\beta_{\ell-j}=-\beta_j$, the $(\ell-1)/2$ vectors $\beta_j$,
$1\le j\le(\ell-1)/2$, span the same space as all $\beta_m$,
$m\not\equiv0$, which has dimension $(\ell-1)/2$ by
Lemma~\ref{lem:span}.  So they are linearly independent, and
\eqref{eq:rank} gives the claim.  (b) For $\ell=3,5,7$ the stated
residues of $p$ are exactly those for which $-1$ lies in the subgroup
generated by $p$ modulo $\ell$, and (a) applies.  For $N=4$ and
$p\equiv3\pmod4$, \eqref{eq:rank} with $l=1$ and $a_1=1$ gives the rank of
$(\{1/4\}-\frac12,\{3/4\}-\frac12)=(-\frac14,\frac14)$, which is $1$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:twoplaces}]
For a field $\Omega\supseteq\Qbar$ put $\sP_\Omega=(\Omega^\times/\Qbar^\times)\otimes\Q$,
written additively.  Two facts are used.  First, an element of $\Omega^\times$
some positive power of which lies in $\Qbar^\times$ is itself in
$\Qbar^\times$, since $\Qbar$ is algebraically closed; so a monomial in
elements of $\Omega^\times$ is algebraic exactly when its class in
$\sP_\Omega$ is $0$.  Second, if the classes of $x_1,\dots,x_l\in\Omega^\times$
span a subspace of dimension $r$ of $\sP_\Omega$, then
$\trdeg_{\Qbar}\Qbar(x_1,\dots,x_l)\le r$: if the classes of
$x_{i_1},\dots,x_{i_r}$ form a basis of that span, every $x_i$ has a
positive power in $\Qbar^\times x_{i_1}^{\Z}\cdots x_{i_r}^{\Z}$, so it is
algebraic over $\Qbar(x_{i_1},\dots,x_{i_r})$.

Let $L\subseteq\Q^{N-1}$ be the space of rational vectors $n$ satisfying
condition~(ii).  The matrix $(\{gj/N\}-\frac12)_{j,g}$ has rank
$\varphi(N)/2$ (Lemma~\ref{lem:span}), so $\dim L=N-1-\varphi(N)/2$.

\emph{(i)$\Leftrightarrow$(ii).}  By Lemma~\ref{lem:FGamma}, the class of
$\Gp(j/N)$ in $\sP$ is $G_j=\sF(\beta_{p^{-1}j})$, so the class of
$\prod_j\Gp(j/N)^{n_j}$ is $\sF\bigl(\sum_jn_j\beta_{p^{-1}j}\bigr)$.  By
Theorem~\ref{thm:Aintro}, as in the proof of Theorem~\ref{thm:B}, the
transcendence degree of $\Qbar(\Gp(j/N):1\le j<N)$ equals the dimension of
the span of the $\beta_{p^{-1}j}$.  By the second fact it is at most the
dimension of the span of the $G_j$, which is at most the dimension of the
span of the $\beta_{p^{-1}j}$ because $\sF$ is linear.  So these
dimensions are equal, and $\sF$ is injective on the span of the
$\beta_{p^{-1}j}$.  By the first fact, (i) holds exactly when
$\sum_jn_j\beta_{p^{-1}j}=0$.  As $\beta_{p^{-1}j}(g)=\beta_j(gp^{-1})$,
this says $\sum_jn_j\beta_j=0$, and since the matrix $(\beta_j(g))_{j,g}$
is, up to the order of its columns, the matrix of centred fractional parts
(proof of Theorem~\ref{thm:B}), this is condition~(ii).

\emph{(ii)$\Rightarrow$(iii).}  If $\sum_jn_j\{gj/N\}$ takes the same value
$w$ for every $g\in(\Z/N\Z)^\times$, then $\prod_j\Gamma(j/N)^{n_j}$ is an
algebraic multiple of $(2\pi i)^w$, by the theorem of Deligne, Koblitz and
Ogus \cite[Appendix by Koblitz and Ogus, theorem on p.~345]{Del79}.  Under~(ii) the value is $w=\frac12\sum_jn_j$; squaring,
$\prod_j\Gamma(j/N)^{2n_j}$ is an algebraic multiple of
$(2\pi i)^{\sum_jn_j}$, hence of $\pi^{\sum_jn_j}$.

\emph{(iii)$\Rightarrow$(ii).}  Let $R\subseteq\Q\times\Q^{N-1}$ be the space
of vectors $(r,n)$ with $r[\pi]+\sum_jn_j[\Gamma(j/N)]=0$ in $\sP_\C$.  By
the implication just proved and the first fact, $R$ contains the space
$\{(-\frac12\sum_jn_j,\,n):n\in L\}$, of dimension $\dim L$.  If an integer
vector $n\notin L$ satisfied~(iii), then $(-\frac12\sum_jn_j,n)\in R$ as
well, so $\dim R\ge\dim L+1$, and the classes of $\pi$ and of the
$\Gamma(j/N)$ would span a subspace of $\sP_\C$ of dimension at most
$N-\dim L-1=\varphi(N)/2$.  By the second fact,
$\Qbar(\pi,\Gamma(j/N):1\le j<N)$ would have transcendence degree at most
$\varphi(N)/2$, contradicting \cite[Theorem~1.2]{Goe26}, which gives
$1+\varphi(N)/2$.  The same argument shows that if
$\prod_j\Gamma(j/N)^{2n_j}$ is an algebraic multiple of $\pi^r$ for some
rational $r$, then $r=\sum_jn_j$ and~(ii) holds.  Indeed
$(-r/2,n)\in R$; if $n\notin L$ this contradicts
\cite[Theorem~1.2]{Goe26} as above, and if $n\in L$ then also
$(-\frac12\sum_jn_j,n)\in R$, so $\frac12(\sum_jn_j-r)[\pi]=0$ in
$\sP_\C$, and $r=\sum_jn_j$ because $\pi$ is transcendental.
\end{proof}

\section{Results used in the proofs}
\label{sec:inputs}

For the reader's convenience we list the results that the proofs quote;
each is cited at the point of use, and the bibliography records which
sources are preprints or lecture notes.  The proof of
Theorem~\ref{thm:main} (Sections~\ref{sec:interp} and~\ref{sec:thm1}) uses
only (C1)--(C9) and the parts of (C10) behind \ref{F:BO}
and~\ref{F:func}.
\begin{enumerate}[label=(C\arabic*)]
\item Grothendieck's splitting theorem on $\mathbb P^1$, the projection
  formula, and Hilbert functions of affine varieties (Lemma~\ref{lem:basis},
  \eqref{eq:dimE}).
\item The Harder--Narasimhan filtration and the vanishing of $H^1$ for
  bundles of large minimal slope \cite{HN75}.
\item Heights: the product formula, the height of the values of
  polynomials and of the roots of polynomials, and the behaviour of the
  height under a rational map of $\mathbb P^1$ \cite{BG06,BSS,Sil07}.
\item The crystalline comparison theorem quoted in
  Section~\ref{subsec:xi} and its compatibility with lifts of absolute
  Frobenius over Witt Frobenius on smooth affine lifts at finite level
  \cite[Tags~07MW and~07N0]{Stacks}, \cite[Remark~8]{Lur18}, with
  \ref{F:BO} and
  \ref{F:func}; and, for the proof of part~(c) there, the crystal property
  of relative crystalline cohomology, the equivalence of crystals with
  modules with integrable quasi-nilpotent connection and the Taylor formula
  for their stratification \cite{Ber74,BO78,Kat73,Stacks},
  \cite[Remark~1.10(iii)]{BO83}, and the local
  freeness and base change of the relative de Rham cohomology of an
  elliptic scheme \cite{KO68}.
\item Elliptic curves: the endomorphism algebra of an elliptic curve over an
  algebraically closed field has dimension at most four \cite[\S1, (1)]{Tat66}, its action on
  Tate modules is faithful with determinant the degree, complex
  uniformization \cite{Sil09}; good reduction and unramified torsion, by
  the criterion of N\'eron, Ogg and Shafarevich \cite{ST68}.
\item Elliptic schemes over local rings: Weierstrass coordinates, quotients
  by finite \'etale subgroups and their base change \cite{MC248,Ces17}, and the
  equivalence of finite \'etale schemes over a complete local ring and over
  its quotients \cite[\S18.3]{EGA4}.
\item The classical modular polynomial and the $q$-expansion of $j$
  \cite{Lan87,MilMF}. At $n=1$ the cyclic-subgroup product at $j(E)$ is
  the single factor $Y-j(E)$.
\item Morita's gamma function: continuity, values in $\Z_p^\times$ and the
  functional equation \eqref{e5:fe} \cite{Mor75,Bar78}.
\item Hensel's lemma, the $p$-adic implicit function theorem, and the
  existence of analytic solutions of linear differential equations at
  nonsingular points.
\item The Berthelot--Ogus isomorphism \cite{BO83} and its
  compatibilities \cite{IIK21}, functoriality of crystalline cohomology and
  its Frobenius \cite{Ber74,Stacks,Sri19}, the polarization pairing
  \cite{Col98,vdGM}, and naturality under automorphisms of $\Qpbar$:
  \ref{F:BO}, \ref{F:func}, \eqref{eq:transport}.
\item The $G$-connection criterion in Section~\ref{subsec:TG},
  deduced from Andr\'e's operator theorem \cite[\S1.2]{And25},
  \cite[pp.~253, 261 and Theorem~6.10]{Riv19} using the properties
  \ref{GM:def}--\ref{GM:pd} of the Gauss--Manin connection
  \cite{Kat70,DelRev}, \cite[Tag~0FMB]{Stacks} and the cyclic vector
  lemma \cite{Kat87}.  Lemma~\ref{lem:TGalg} also uses Noether
  normalization \cite[Tag~00OW]{Stacks} and the lifting property of
  \'etale ring maps \cite[D\'ef.~17.1.1, D\'ef.~17.3.1,
  Prop.~17.6.2]{EGA4}.
\item Complex multiplication \ref{I:CM} \cite{ST61,Shi98,Lan83,MilCM,ST68}.
\item Integral PEL moduli, compactification and complex components
  \ref{I:PEL} \cite{LanRev,LanWan}, and modular curves
  \cite{MilMF,Ces17}.
\item Isogeny and theta height bounds \ref{I:AH}
  \cite{Fal83,Kie21,MilAV,Paz12}, and Weil heights \cite{BG06}.
\item Supersingular abelian varieties \ref{I:SS} \cite{Tat66,Oor74,FL20},
  and the Skolem--Noether and double centralizer theorems.
\item Horizontal transport on residue discs \ref{I:CR}
  \cite{Kat73,Ber74,BO78,BO83,Stacks}.
\item Serre--Tate deformation theory \cite[Theorem~1.2.1]{Kat81},
  rigidity of quasi-isogenies and closedness of their isogeny loci
  \cite[(2.1), Proposition~2.9]{RZ96}, and Grothendieck--Messing
  \cite[Ch.~V, (1.4)--(1.6), pp.~150--151]{Mes72} over the dual numbers.
\item Chebotarev's density theorem, in a natural-density form \ref{I:SP}
  \cite[Theorem~1.3]{LO77}.
\item Borel density \cite[Corollary~4.5.6]{Morris} and Goursat's
  lemma for semisimple Lie algebras.
\item Descent of polarizations along isotropic quotients
  \cite[Proposition~13.8 and Remark~13.9]{MilAV}.
\item Deligne's absolute Hodge theorem and descent
  \cite[Proposition~2.9 and Main Theorem~2.11]{Del82}, the Hodge
  decomposition, K\"unneth and Betti--de Rham comparison, and
  Blasius's de Rham and crystalline theorems for twisted classes
  \cite[(0.2)--(0.3) and \S\S5.1--5.3]{Bla92}.
  See also \cite[Theorem~1.1(i)]{BMS18} for crystalline comparison.
\item Fermat cohomology \cite[\S2, p.~198]{Gro78}.
  Proposition~\ref{prop:coleman} proves \eqref{eq:coleman} for every
  $p\nmid N$.  Compare \cite[Theorem~1(i)]{Kas15} for odd $p\nmid N$.
\item The reflection formula \eqref{e5:refl}, deduced from
  \eqref{e5:fe}, and the Gross--Koblitz relations \eqref{eq:GK}
  \cite[Theorem~4]{Rob01}.
\item The nonvanishing of $B_{1,\psi}$ for primitive odd characters,
  proved in Lemma~\ref{lem:span} from the nonvanishing of $L(1,\psi)$
  \cite[Lecture~19, Theorem~19.16]{Sut18}.
\item For Corollary~\ref{cor:twoplaces} only: the theorem of Deligne,
  Koblitz and Ogus on monomials in gamma values \cite[Appendix by Koblitz
  and Ogus, theorem on p.~345]{Del79}, the theorem of Goel
  \cite[Theorem~1.2]{Goe26} (a preprint; see also \cite{ZY26}), which
  rests on the period orbit bound of \cite{OAI26c}, and the transcendence
  of $\pi$.
\end{enumerate}

\section*{Changes from earlier versions}

\subsection*{Changes from Version 1}

Version~1 of this preprint (December 14, 2026) contained
Theorems~\ref{thm:B} and~\ref{thm:Aintro} and Corollary~\ref{cor:examples},
under the names Theorem~B, Theorem~A and Corollary~1, with the same
statements; Theorem~\ref{thm:main} was contained in it as the first two
cases of Corollary~1(b).  Version~2 gives Theorem~\ref{thm:main} a separate
proof (Section~\ref{sec:thm1}), which uses neither unitary Shimura curves,
nor Andr\'e's theory of $G$-functions, nor the theorems on Hodge classes,
nor Coleman's formula for the Frobenius of Fermat curves.  The statement of
Theorem~\ref{thm:interp} is unchanged; its proof gives some steps in more
detail, and Remark~\ref{rem:generic} is new.  The citation for the Taylor
estimate of Section~\ref{subsec:TG} is now attributed to Andr\'e and
Chudnovsky.  Sections~\ref{sec:related} and~\ref{sec:inputs} and the
bibliography are extended, and the sections from Section~\ref{sec:thm1} on
are renumbered.

\subsection*{Changes from Version 2}

Version~2 of this preprint (December 14, 2026) attributed to the cited
sources, together with the statement that the connections of
Section~\ref{subsec:TG} are $G$-connections, a polynomial bound for their
Taylor coefficients.  Version~2.1 quotes only the first statement,
attributes it to Andr\'e alone, and proves the bound
(Lemma~\ref{lem:TGalg}); the later results of Section~\ref{sec:interp} are
renumbered accordingly.  It also makes three corrections.  The first estimate of
Lemma~\ref{lem:rowheight} (Lemma~4.4 in Version~2) omitted the factors equal to $T_1(u)$; it now
contains the term $\min(D,j)\,H_w(1)$, and the summed estimate is unchanged
up to the value of its constant.  Part~(c) of the theorem quoted in
Section~\ref{subsec:xi} stated the Taylor formula for the transport from
$b$ to $a$ as a formula for the transport from $a$ to $b$; it is now stated
for the transport from $b$ to $a$, and the transport from $a$ to $b$, which
is what the proof uses, is unchanged.  In Section~\ref{subsec:chart} the
condition that $\lambda^3-27$ be a unit, which is needed for $\cS_\lambda$
to be an elliptic scheme at $p=2$, is now stated; the parameter
$\lambda_0=0$ used there satisfies it.  No statement or constant of
Theorems~\ref{thm:main}, \ref{thm:B}, \ref{thm:Aintro} and~\ref{thm:interp}
or of Corollary~\ref{cor:examples} changes.

\subsection*{Changes from Version 2.2}

Version~2.3 adds Corollary~\ref{cor:twoplaces}, which compares the
multiplicative relations among the values $\Gp(j/N)$ with those among the
complex values $\Gamma(j/N)$, and its proof at the end of
Section~\ref{sec:gamma}.  No other statement changes.

\subsection*{Changes from Version 2.3}

Version~2.4 corrects the justification of the bound
$\log\mathfrak l_m=O(m)$ for $\mathfrak l_m=\operatorname{lcm}(1,\dots,m)$
in the proof of Proposition~\ref{prop:TGLeg}: a parenthetical remark there
stated that every prime power in $(n,2n]$ divides $\binom{2n}n$, which is
false (for $n=4$, the prime power $8$ does not divide $70$); the
divisibility $\mathfrak l_{2n}\mid\mathfrak l_n\binom{2n}n$ that the proof
uses is true, and it is now proved.  Section~\ref{subsec:TG} now gives the
deduction of the form of Andr\'e's theorem quoted there from Andr\'e's
statement for differential operators over $K(z)$.  In
Section~\ref{subsec:dge2} the pigeonhole step now yields one component and
one closed point of its special fibre for every $X$ in an unbounded set,
which is what hypothesis~\ref{H:sample} asks, instead of for every large
$X$, and the field over which the isogenies of the sample are defined is
named.  In Section~\ref{sec:related} the results of Goel, of Zhang and Yang,
of OpenAI and of Davidson are stated as theorems; a paragraph on earlier
$p$-adic transcendence methods is added, which cites the theorem of
Barr\'e-Sirieix, Diaz, Gramain and Philibert and the work of Herrero,
Menares and Rivera-Letelier; the work of Mohajer is cited; and the
description of the thesis of Urfels is corrected.  Several steps of the
proofs are written out in more detail: the independence of Galochkin's
condition of the denominator and the definition of an operator of
geometric origin (Section~\ref{subsec:TG}), the Picard--Fuchs identity of
Lemma~\ref{lem:legendre} and the recursion for its second solution, the
transport of the level structure along the Hecke isogenies of
Section~\ref{subsec:dge2}, for which the primes $\ell$ are now taken with
$\ell\equiv1\pmod n$, and the degree, height and residue disc statements
in the case $d=1$.  Chebotarev's theorem is cited in the natural-density
form that the count of primes in $[X/2,X]$ needs \cite{LO77}.  The last
sentence of Theorem~\ref{thm:Aintro} is reworded: the coefficients
$f_{A,\tau}$ are defined for abelian varieties with complex multiplication
by $K$, and the coefficients of abelian varieties with complex
multiplication by CM subfields of $K$ are named as coefficients of
$K$-CM lines, as in Theorem~\ref{thm:A}.  Many citations now carry a
precise locator, the conjecture of Rohrlich and Lang is cited to Lang's
expos\'e \cite{Lan78}, and several bibliography entries are completed.
Part~(c) of the theorem quoted in Section~\ref{subsec:xi} is now proved,
from the crystal property of relative crystalline cohomology and the Taylor
formula for the stratification of a crystal.
Input~\ref{I:CR} of Section~\ref{sec:relative} now uses a smooth curve
over $W(k)$ and an abelian scheme near $x$.  Part~(i) invokes Katz
on the residue disc.  Part~(ii) uses the same Taylor argument as
part~(c) for $W(k')$-points reducing to $x$, with $k'/k$ finite.
The new Lemma~\ref{lem:unram} shows that the sample points of
Section~\ref{subsec:dge2} are defined over an unramified extension of
$\Q_p$, which is all that the proof uses, and the radius of the disc that
contains them is now $p^{-1}$.  Input~\ref{I:PEL} now gives the model
over the localized reflex ring for each integral unitary datum at a good
prime, including $p=2$.  The datum fixes the polarization type and
requires prime-to-$p$ perfection and a liftable level structure.
Lemma~\ref{lem:J}(a) now requires an extension unramified at the chosen
place $v$.  The globally unramified reading of the earlier statement is
false.  The proof uses a finite extension of the residue field at $v$.
The formula \eqref{eq:coleman} for the
Frobenius of Fermat curves, which Version~2.3 quoted, is now proved for
every prime $p\nmid N$, including $p=2$, up to algebraic factors.
Proposition~\ref{prop:coleman} also gives
the exact formula \eqref{eq:colemanexact} when the $\langle p\rangle$-orbit
of the label contains a holomorphic label.
Section~\ref{sec:symbol} now records Blasius's de Rham theorem at every
prime and its crystalline consequence for Tate-twisted Hodge classes
over a field of definition at every good place, including those over $2$.
The crystalline comparison used for that consequence also holds at $p=2$.
Apart from the rewording of Theorem~\ref{thm:Aintro}, no statement
or constant of Theorems~\ref{thm:main}, \ref{thm:B}, \ref{thm:Aintro}
and~\ref{thm:interp} or of Corollaries~\ref{cor:examples}
and~\ref{cor:twoplaces} changes.  The new Lemma~\ref{lem:unram} and
Proposition~\ref{prop:coleman} renumber Remark~6.7 as
Remark~\ref{rem:sharp}, Lemma~8.3 as Lemma~\ref{lem:FGamma} and
equation~(8.2) as~\eqref{eq:99}; no other result is renumbered.  This
account of the changes, which was part of the introduction, now follows
Section~\ref{sec:inputs}.  The title is new in Version~2.4; Versions~1
to~2.3 of this preprint appeared under the title ``Crystalline CM Periods
and the $p$-adic Lang--Rohrlich Question at Supersingular Denominators''.

\subsection*{Changes from Version 2.4}

This version writes out several proofs and gives precise locators for the
citations they use.  The paragraphs after the list in
Section~\ref{subsec:cris} give the sources of \ref{F:BO} and prove
\ref{F:func}: the pairing of a polarization is built from the first Chern
class of the Poincar\'e bundle, and its perfectness, its behaviour under
Frobenius and the adjunction formula are derived from that construction.
In \ref{F:func} the pairing is no longer called alternating; that property
is not used.  The nonvanishing of $B_{1,\psi}$ in Lemma~\ref{lem:span} is
now proved from the nonvanishing of $L(1,\psi)$.  The derivation of
\eqref{eq:GK} from the formula of Gross and Koblitz is written out, and the
multiplication formula is cited, for odd $p$.  The following steps are
also written out: the reduction to $R_0\in|\Cp^\times|$ before
Theorem~\ref{thm:interp}, the functional applied in
Lemma~\ref{lem:rows}, the denominators in the deduction of Andr\'e's
theorem in Section~\ref{subsec:TG}, the reason why no power of the
Frobenius endomorphism of an ordinary elliptic curve is an integer
(Section~\ref{subsec:quotients}), the convergence in \ref{I:CR}(ii) at
$p=2$, and the field of definition of the isogenous varieties in
Lemma~\ref{lem:J}(b).  In Section~\ref{sec:related} the sentence on the
$p$-adic analytic subgroup theorem no longer asserts that those results do
not apply to $\xi$, the descriptions of Yang's product and of Mohajer's
results are made precise, and the quotation of Chang is located in the
first arXiv version of his preprint.  The computations of
Remarks~\ref{rem:comp1} and~\ref{rem:comp2} are provided as ancillary
files.  Two symbols in Section~\ref{subsec:dge2} and one constant in
Section~\ref{subsec:proofinterp} are renamed.  The proof of
Corollary~\ref{cor:twoplaces} now also treats an arbitrary rational power
of $\pi$ in~(iii), which is the form used in the abstract.
Section~\ref{sec:inputs} now lists the results that
Corollary~\ref{cor:twoplaces} uses and two further locators for
Section~\ref{subsec:xi}, and its title no longer says that every source is
published.  Two sentences of the abstract are reworded.
Corollary~\ref{cor:examples}(b) now names its sources, (a) and, for $N=4$,
Theorem~\ref{thm:B}; apart from this, no statement of a theorem,
proposition, lemma or corollary changes, and no result is renumbered.

\section*{Declaration of generative AI assistance}

The author used Claude (Anthropic) and ChatGPT/Codex (OpenAI) as research and
software-assistance tools for exploratory mathematics, drafting, manuscript
organization, citation checking and language editing.  The author reviewed
and approved the final manuscript and accepts full responsibility for its
contents.

\end{document}